%% file: main.tex
\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb}
\usepackage[a4paper,left=28mm,right=28mm,top=25mm,bottom=25mm]{geometry}
\usepackage{microtype}
\DeclareMicrotypeSet[expansion]{prose}{encoding=T1,family={rm*,sf*}}
\UseMicrotypeSet[expansion]{prose}
\usepackage[hidelinks]{hyperref}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfglyphtounicode
  \input{glyphtounicode}
  \begingroup
  \def\mapop#1#2{\pdfglyphtounicode{#1text}{#2}\pdfglyphtounicode{#1display}{#2}}
  \mapop{integral}{222B}\mapop{contintegral}{222E}
  \mapop{summation}{2211}\mapop{product}{220F}\mapop{union}{22C3}
  \def\mapdel#1#2{\pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
    \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}}
  \mapdel{parenleft}{0028}\mapdel{parenright}{0029}
  \mapdel{bracketleft}{005B}\mapdel{bracketright}{005D}
  \mapdel{braceleft}{007B}\mapdel{braceright}{007D}
  \mapdel{radical}{221A}\mapdel{slash}{002F}
  \endgroup
\fi
\hypersetup{bookmarksdepth=2,pdftitle={Critical-scale tangential waves at an exchange of stabilities},
 pdfauthor={Haibo Lu},pdfsubject={Matched planar profiles, nonlinear phase quantization and the Neumann spectrum},
 pdfkeywords={Exchange of stabilities, singular perturbation, Neumann problem, periodic waves, Morse index, oscillation}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\step}[2]{\par\noindent\textbf{Step #1. #2.}\enspace}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\N}{\mathbb N}
\newcommand{\e}{\varepsilon}
\newcommand{\dd}{\partial}
\newcommand{\dif}{\,d}
\newcommand{\ii}{\mathrm i}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\br}[1]{\langle #1\rangle}
\newcommand{\ind}{\operatorname{ind}}
\newcommand{\nul}{\operatorname{nul}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\osc}{\operatorname{osc}}
\newcommand{\av}{\mathop{\mathrm{av}}}
\newcommand{\pa}{\partial_\alpha}
\newcommand{\fl}{O(h^\infty)}
\newcommand{\head}[1]{\par\noindent\textbf{#1.}\enspace}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title[Critical-scale tangential waves]{Critical-scale tangential waves at~an~exchange~of~stabilities}
\author{Haibo Lu}
\address{Shanghai Institute of Technology}
\date{}
\begin{document}
\input{introduction}
\input{cells}
\input{waves}
\input{coercivity}
\input{family}
\input{classification}
\input{period}
\input{indices}
\input{longperiod}
\input{reference}
\input{automatic}
\input{phase}
\input{spectrum}
\input{converse}
\input{selection}
\input{oscillation}
\appendix
\input{crestbounds}
\input{sectionbounds}
\input{periodbounds}
\input{references}

\end{document}

%% file: introduction.tex
\begin{abstract}
We study layers near the maximum of two reaction roots that
cross on a smooth simple closed plane curve. The tangential
wavelength can be of the same order as the layer thickness.
We classify all solutions of $-\Delta U+U^2=s^2$ on the plane
with $U-|s|$ bounded. Up to tangential translation there are
two line states, one pulse localized relative to the upper state
and one wave of each least period above a sharp threshold.
The proof uses three computer-assisted inequalities. For every
sufficiently small diffusion we construct exact Neumann solutions
for a band of winding numbers. A nonlinear phase integral selects
the wave count $n$. The Morse index is $2n-1$ or $2n$.
For layers uniformly close to the maximum, a Gaussian average of
each real mode near zero in the scaled spectrum has exactly
$2\lfloor i/2\rfloor$ simple zeros, counting levels from $i=1$
with multiplicity.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}
Let $\Omega\subset\R^2$ be a bounded connected domain with smooth
boundary and $p,q\in C^\infty(\overline\Omega;\R)$. Assume that
$\Sigma=\{x\in\overline\Omega:q(x)=0\}\Subset\Omega$ is a single
smooth simple closed curve and $\kappa=|\nabla q|>0$ on $\Sigma$.
We consider classical solutions of
\begin{equation}\label{eq:pde}
 -h^3\Delta u+(u-p)^2-q^2=0\quad\text{in }\Omega,\qquad
 \dd_\nu u=0\quad\text{on }\dd\Omega .
\end{equation}
Here $\nu$ is the outward normal and $h=\e^{2/3}>0$ for diffusion
$\e^2$. The roots $p\pm q$ exchange stability across $\Sigma$.
Their maximum $m=p+|q|$ is smooth on either side. How can a
solution smooth the corner if it varies as rapidly along $\Sigma$
as it does across it?

For intersecting roots, Butuzov, Nefedov and Schneider
\cite[abstract]{BNS} used ordered barriers to obtain a solution
following the stable portions of the roots. Karali and Sourdis
\cite[abstract]{plane} obtained layers converging to the maximum
with diverging Morse index along parameters separated
from resonance. In the unit ball they studied radial roots $a=p-q$,
$b=p+q$ of class $C^3$ in the radius, with $q'(R)>0$ at the
unique zero $R\in(0,1)$ and $a'(0)=b'(0)=b'(1)=0$. They constructed the two
radial layers, found the high angular crossings of the lower layer
and proved local nonradial bifurcation, in particular in planar
dihedral symmetry \cite[(1)--(3), Theorems~3.29, 4.5, 5.2 and~5.4]{ball}.

Use arclength $y$ modulo $\ell=|\Sigma|$ and signed distance $r$,
positive where $q>0$. Fix a tube $|r|<r_0$ compactly contained in
a larger such tube in $\Omega$. For $B>0$, $M\ge2$ an integer and
$0\le\theta\le1$, consider
\begin{equation}\label{eq:class}
 \begin{aligned}
 |\dd_y^j(u-m)|&\le B h^{1-\theta j}
                         &&(0\le j\le M,\ |r|<r_0),\\
 |u-m|&\le |q|/2         &&\text{off the tube}.
 \end{aligned}
\end{equation}
We take the derivatives at fixed $r$. For $\theta<1$ the first
tangential derivative of $(u-m)/h$ on length scale $h$ is
$O(h^{1-\theta})$. The limiting profile therefore depends only
on the normal variable. In \cite[Definition~1.1, Proposition~3.2]{slow}
the sign of $u-p$ on the curve selects a line profile. The
corresponding matched approximation has sup error
$O(h^{(1-\theta)M})$ after division by $h$. For fixed $M,\theta$
with $\theta<1$ and sufficiently large $B$, both choices occur
for the Neumann problem \eqref{eq:pde} on $\Omega$ at every
sufficiently small $h$ \cite[Theorem~1.3]{slow}.

At $\theta=1$ the tangential derivative can persist in the limit.
In fact, for some fixed $\epsilon_0>0$, every solution with
$\|u-m\|_\infty\le\epsilon_0$ satisfies \eqref{eq:class} at
$\theta=1$ for all small $h$, with $B$ depending on $M$ and
the data (Theorem~\ref{thm:automatic}). We first identify all
the possible profiles on this scale.

\subsection{Matched profiles on the plane}
At a point of slope $\kappa$, use $h\kappa^{-1/3}$ as the unit
of length in both directions and $h\kappa^{2/3}$ as the unit of
$u-p$. The limit equation and matching condition are
\begin{equation}\label{eq:cell}
 -U_{ss}-U_{zz}+U^2=s^2,\qquad
 \sup_{(s,z)\in\R^2}\big|U(s,z)-|s|\big|<\infty .
\end{equation}
We call a classical solution of \eqref{eq:cell} a matched cell.
The variables $s,z$ are normal and tangential. We also use
$\R\times\T_T$, where $\T_T=\R/(T\Z)$, by periodic extension.

Write $V_-<V_+$ for the two line profiles and put
\[
 A_\pm=-\dd_s^2+2V_\pm,\qquad -a_*=\lambda_1(A_-)<0,\qquad
 k_*=\sqrt{a_*},\qquad L_*=2\pi/k_* .
\]
We prove existence and the spectral gap in Section~\ref{sec:cells}. The natural
unknown is the deficit $W=V_+-U$. Subtraction gives
\begin{equation}\label{eq:W}
                 -\Delta W+2V_+(s)W=W^2 .
\end{equation}
As in \cite[(47)]{ball}, differentiating the square gives $2V_+$,
twice the linear coefficient in the plane equation proposed in
\cite[Remark~5.7]{ball}. Our classification of matched cells leaves
open whether the nonradial branches bifurcating from the lower radial
layer on the disk connect globally.

The Morse index $\ind$ is the maximal dimension of a negative
subspace of the linearized form. For discrete negative spectrum
it counts strictly negative eigenvalues with multiplicity.
We write $\nul$ for kernel dimension. The cell linearization
is $-\Delta+2U$ in $L^2$.
We center a pulse or a wave by placing a crest of the deficit
at $z=0$.
\begin{theorem}\label{thm:planar}
Up to translation in $z$, the complete list of deficits for
\eqref{eq:cell} is
\[
           0,\qquad w_0=V_+-V_-,\qquad Q,\qquad W_L\quad(L>L_*).
\]
Every nonzero deficit is positive, even in $s$ and strictly
decreasing for $s>0$. There is exactly one centered pulse $Q$
tending to zero at infinity. It is even in $z$, with $Q_z<0$
for $z>0$. On $\R^2$ its linearization has index one and
kernel $\R Q_z$.

For each $L>L_*$ there is exactly one centered wave $W_L$ of
least tangential period $L$. It is even in $z$, with
$(W_L)_z<0$ for $0<z<L/2$. On $\R\times\T_T$ the solutions
depending on $z$ correspond precisely to $L=T/n$ with
$n\in\N$, $1\le n<T/L_*$. Their index is $2n-1$ and their
kernel is $\R (W_L)_z$ on this cylinder.
\end{theorem}

We use the flux of a wave to compare different slopes. In terms of
a $2\pi$-periodic function $F$ and $k=2\pi/L$, write
\begin{equation}\label{eq:fluxintro}
 \begin{split}
 W_L(s,z)&=F(s,kz;j),\qquad
 j=\frac{1}{2\pi}\int_{\R\times(0,L)} |(W_L)_z|^2\dif s\dif z,\\
 j_{\max}&=\frac{1}{2\pi}\int_{\R^2}|Q_z|^2\dif s\dif z .
 \end{split}
\end{equation}
As $L$ increases, $j$ increases from zero to $j_{\max}$.
The frequency $k(j)$ is real analytic on $[0,j_{\max})$ and
satisfies $k'(j)\le-c<0$ there by \eqref{eq:jH},
\eqref{eq:twistsign} and \eqref{eq:Hexp}. We have $k(0)=k_*$
and $k(j_{\max})=0$ by continuity.
At $j=0$ we take $F=w_0$. At the other end the centered waves
converge to $Q$ on a growing period. Proposition~\ref{prop:longperiod}
gives the rate at which the second eigenvalue for a nontrivial phase shift
in the boundary conditions tends to zero.

\subsection{Exact waves in the Neumann problem}
For small $h$, \eqref{eq:pde} has a unique semistable solution
$u^+$, that is, one with nonnegative linearization
(Proposition~\ref{prop:reference} and \eqref{eq:trueW}).
We use the scaled deficit and the Neumann operator
\begin{equation}\label{eq:deficit}
 w=(u^+-u)/h,\qquad P_h(w)=-h^2\Delta+2(u-p)/h
                \quad\text{on }L^2(\Omega).
\end{equation}
The physical linearization is $hP_h(w)$. A constant flux $I$
along $\Sigma$ corresponds to $j_y=I/\kappa(y)^{4/3}$. Fix
\[
 0<I_0<I_{\max}=j_{\max}\min_\Sigma\kappa^{4/3}.
\]
On $0\le I\le I_0$ we construct a smooth frequency $K_h(y,I)$
and a reference deficit $w_{\rm ref}$ independent of $I$, with
\begin{equation}\label{eq:leading}
 \begin{split}
 S&=\kappa(y)^{1/3}r/h,\qquad
 w_{\rm ref}=\kappa^{2/3}w_0(S)+O(h)\quad\text{in the tube},\\
 K_h&=K_0+O(h),\qquad K_0=\kappa^{1/3} k(j_y),\\
 D_h(I)&=\int_0^\ell K_h(y,I)\dif y,\qquad
 t_h(y)=h^{-1}\int_0^y K_h(v,I)\dif v .
 \end{split}
\end{equation}
The frequency estimate holds in each fixed $C^m$ norm in $y,I$.
The reference has residual $O(h^\infty)$ in the equation for $w$.
We fix a smooth realization of the expansions of both functions
as in Section~\ref{sec:phase}.

\begin{theorem}\label{thm:curve}
Fix $P_*>0$. For all sufficiently small $h$, $D_h'\le-c<0$
on $[0,I_0]$.
Each positive integer $n$ with
\begin{equation}\label{eq:deficitn}
                 D_h(I_0)\le2\pi nh\le D_h(h^{P_*})
\end{equation}
determines a unique $I\in[h^{P_*},I_0]$ by $D_h(I)=2\pi nh$.
For this pair there is a smooth energy on the phase circle.
Each critical phase $\delta$ gives an exact solution of
\eqref{eq:pde}, with
\begin{equation}\label{eq:mainwave}
 w=w_{\rm ref}+\kappa^{2/3}
       \big(F(S,t_h(y)+\delta;j_y)-w_0(S)\big)+O(h\sqrt I)
\end{equation}
uniformly in the tube. On $|r|\le Ch$ this estimate holds also
after any fixed number of derivatives $h\dd_y,h\dd_r$. These
solutions satisfy \eqref{eq:class} at $\theta=1$ for each fixed
$M$ with uniform constants. On $\Sigma$, $w-w_{\rm ref}$ has
exactly $n$ local maxima. Different pairs $(n,\delta)$ give different
solutions, with phases taken modulo $2\pi$.

For some uniform $c_1>0$ set $\gamma=c_1|D_h'(I)|\min\{I,h^2/I\}$.
Exactly $2n-1$ eigenvalues of $P_h(w)$ are below $-\gamma$.
There is just one level in $[-\gamma,\gamma]$, a simple
eigenvalue $\lambda_{\rm ph}=O(h^\infty)$. Its sign, including
zero, is that of the second derivative of the phase energy.
There are at least two distinct solutions for each such $n$,
which can be chosen with
$\lambda_{\rm ph}\ge0$ and $\lambda_{\rm ph}\le0$, respectively.
\end{theorem}

Put $D=k_*\int_\Sigma\kappa^{1/3}\dif y$. For the radial data
on the disk, $D=2\pi R\kappa^{1/3}k_*$. In this notation the
angular crossings of the radial lower layer occur at
$h_n\sim D/(2\pi n)$ and its full index is asymptotic to
$D/(\pi h)$ \cite[Theorem~4.5 and Corollaries~4.6, 4.8]{ball}.

On a general curve take $D_h(0)-2\pi nh$ in a sufficiently
small fixed interval $[d_1,d_2]$ with $0<d_1<d_2$.
Then $u<p$ everywhere on $\Sigma$, as on the
slow lower layer of \cite[Theorem~1.3 and Proposition~4.1]{slow},
whose index is $D/(\pi h)+O(1)$. These waves have index $2n+O(1)$,
smaller by $(D_h(0)-2\pi nh)/(\pi h)+O(1)$.
In this range $w|_\Sigma$ itself has $n$ local maxima and
$\|\dd_y(u-m)\|_{L^\infty(\Sigma)}\ge c>0$. They violate every
fixed bound \eqref{eq:class} with $\theta<1$. The number of
windings in this interval is $(d_2-d_1)/(2\pi h)+O(1)$.
Theorem~\ref{thm:converse} gives a converse for solutions at
distance between $h^\mu$ and a small constant from $w_{\rm ref}$
in the sup norm, for any fixed $\mu>0$.

\subsection{Oscillation near zero}
A single average on a normal section suffices to count oscillations
even for layers without a global phase. Fix a smooth nonnegative
cutoff $\xi$ supported in $(-2,2)$ and equal to one near zero.
Set $v_0=2V_+(0)$, $b(y)=\sqrt{v_0}\,\kappa(y)^{1/3}$ and
\begin{equation}\label{eq:Gauss}
 G_h v(y)=\int_\R\xi(\sqrt h\,s)e^{-3b(y)^2s^2/5}v(y,hs)\dif s ,
 \qquad \mathcal G_h v=(G_h v,h\dd_y G_h v).
\end{equation}
Order the eigenvalues $\lambda_i$ of $P_h(w)$ from $i=1$ with
multiplicity.

\begin{theorem}\label{thm:osc}
For each $B>0$ there are $\delta,C,h_0>0$ such that for
$0<h<h_0$ and any solution with $\|w\|_\infty\le B$, every
nonzero real eigenfunction $v$ with $|\lambda_i|\le\delta$ satisfies
\begin{equation}\label{eq:ordinal}
 \mathcal G_h v(y)\ne0\quad(y\in\Sigma),\qquad
 \#\{y\in\Sigma:G_h v(y)=0\}=2\lfloor i/2\rfloor,\qquad
 \lambda_{i+2}-\lambda_i\ge e^{-C/h}.
\end{equation}
Thus the zeros are simple and the multiplicity is at most two.
If $w\ne0$, the window contains an eigenvalue. Moreover, for
any two such solutions at the same $h$ and any $y\in\Sigma$,
\begin{equation}\label{eq:databound}
 \|w_1-w_2\|_{L^2(\Omega)}
       \le e^{C/h}|\mathcal G_h(w_1-w_2)(y)|.
\end{equation}
\end{theorem}

The count concerns zeros of $G_h v$ along the curve. A mode
number of order $h^{-1}$ is allowed. For comparison,
Freitas and Krej\v{c}i\v{r}\'ik \cite[Theorem~2.3]{FK} locate
nodal sets of low modes in thin Dirichlet tubes for a fixed
range of mode numbers.

\head{Organization}
In Section~\ref{sec:cells} we find the local periodic branch.
To continue it by a conserved integral, the stress, we need a
constraint estimate for the quadratic reaction and growing
potential. In Sections~\ref{sec:coercive} and~\ref{sec:family}
we adapt the crest comparison of Wei and Yang
\cite[\S\S4--6]{WY} for the planar cubic Schr\"odinger equation.
In Section~\ref{sec:classify} we identify arbitrary cells by a
Gaussian average and its derivative. Section~\ref{sec:period}
constructs a smooth graph over frequency. Its stress covers the
whole family, so differentiation gives the strict period
inequality and excludes an extra periodic zero mode. Appendices~\ref{app:signs}--\ref{app:period} give
the finite arithmetic for these three steps.

After the scale estimate in Section~\ref{sec:reference}, we
solve for the profile and frequency together in
Section~\ref{sec:phase}. Two coordinates on each section give
a spectral gap off the phase direction in Section~\ref{sec:spectrum}
and the converse in Section~\ref{sec:converse}. The limiting
stress and index law in Section~\ref{sec:selection} allow us to
follow the ordered levels through a deformation to a scalar
periodic problem in Section~\ref{sec:osc}.

\head{Conventions and notation}
We use $\T=\T_{2\pi}$ and ordinary volume unless an average
is specified. Inner products are linear in the first argument.
A twist $\beta$ means the multiplier $e^{2\pi\ii\beta}$ on
translation by one period. We complexify forms for counting
twists. We write $\br{s}=(1+s^2)^{1/2}$ and $\fl$ for a bound
$C_m h^m$ for every fixed $m>0$.

%% file: cells.tex
\section{From normal profiles to small periodic waves}\label{sec:cells}
We begin with the matching condition in \eqref{eq:cell}.
It implies decay of the deficit on both normal tails, even
without a tangential period. The lower line profile then
supplies the negative normal eigenvalue from which the
periodic family bifurcates.

\subsection{Normal symmetry}
We construct the upper solution $V_+$ on the line between the
weak subsolution $|s|$ and the supersolution $2\br{s}$. Indeed, on
$(-L,L)$ with end values $L$ one may iterate down from $2\br{s}$
using $-\dd_s^2+4\br{s}$ on the left and
$s^2+4\br{s}V-V^2$ on the right. An even limit on the line satisfies
$V_+\ge |s|$. On either tail $v=V_+-|s|$ solves
$-v''+(V_++|s|)v=0$. Given $b>0$, comparison on $T<|s|<L$ with
a multiple of
\[
 e^{-b(|s|-T)}+(1+L)e^{-b(L-|s|)}
\]
for $2T>b^2$, then passage to $L=\infty$, gives decay of every
exponential order. The same holds for the derivatives by the
equation. On each open half-line $V_+>|s|$ by the strong maximum principle.
Smoothness implies $V_+(0)>0$, and
$(-\dd_s^2+2V_+)V_+'=2s$ gives $V_+'>0$ on $(0,\infty)$.

The following reduction applies on the plane and on cylinders by lifting. We use the positive constant
$v_0=\min 2V_+$.
\begin{lemma}\label{lem:reduce}
Every solution of \eqref{eq:cell} is $V_+-W$, where $W=0$ or
$W$ is a bounded positive solution of \eqref{eq:W}.
Conversely every such $W$ gives a matched cell. Each positive $W$
is even in $s$, with $W_s<0$ on $s>0$. For $\|W\|_\infty\le B$,
$W$ and its derivatives of every fixed order are bounded by
$C_{b,B}e^{-b|s|}$ for every $b>0$, uniformly in the periods.
\end{lemma}

\begin{proof}
On the tails $U-|s|$ satisfies the same linear equation as
$V_+-|s|$, with $-\Delta$ in place of $-\dd_s^2$ and coefficient
$U+|s|$. The preceding comparison applies uniformly in $z$.
On a bounded normal strip, a positive supremum violating comparison
with positive potential can be attained in a limit of tangential
translates by interior compactness. The boundary inequalities on the
two ends of the strip persist in that limit. The same translation
argument at a positive maximum of $U-V_+$ gives a contradiction
since $U+V_+>0$ there. Thus $W\ge0$, and subtraction gives
\eqref{eq:W}. Strict positivity or identical vanishing follows by
the strong maximum principle. For bounded $W$ the tail coefficient
$2V_+-W$ is uniformly confining. Interior estimates cost at most
polynomial factors in $|s|$ at each fixed order, which we absorb by
increasing $b$.

For $\lambda>0$, put $W^\lambda=W(2\lambda-s,z)$ and
$D_\lambda=W^\lambda-W$. In $s>\lambda$,
\begin{equation}\label{eq:reflect}
 (-\Delta+2V_+-W^\lambda-W)D_\lambda
   =2\big(V_+(s)-V_+(2\lambda-s)\big)W^\lambda>0 .
\end{equation}
The potential is positive for $s>S$ independent of $\lambda$.
Consequently $D_\lambda\ge0$ for all $\lambda\ge S$.
Suppose that the infimum $\lambda_0$ of the positions down to which
all comparisons hold is positive. For a sequence
$\lambda_j\uparrow\lambda_0$ with a negative infimum we can
take translated limits attaining that infimum at $(s_j,0)$,
$\lambda_j<s_j\le S$. At this point the coefficient on the left
of \eqref{eq:reflect} is negative, so $W(s_j,0)\ge v_0/2$ in
the translated solution. A further limit as $j\to\infty$ is therefore
nonzero. It satisfies $D_{\lambda_0}\ge0$. By \eqref{eq:reflect}
and the boundary point lemma, $D_{\lambda_0}>0$ in the interior
and $\dd_s D_{\lambda_0}>0$ on the plane. Both an interior limit of
$s_j$ and convergence to the plane are impossible, the latter by
local $C^1$ convergence. Moving from both sides proves evenness.
The boundary point lemma at each $\lambda>0$ gives $-2W_s(\lambda,z)>0$.
\end{proof}

\subsection{The lower line state}
We give the short line argument to specify the matching class and
the spectral normalization used in the bifurcation calculation.
For the profiles and their spectra see
\cite[Propositions~3.2 and~3.6, Lemma~3.5]{ball} and
\cite[Lemmas~2.1--2.2]{slow}. The count of two is also attributed
to \cite{plane} in \cite[Remark~B.5]{GP}.

\begin{lemma}\label{lem:line}
Equation \eqref{eq:W} on the line has exactly one bounded positive
solution $w_0$. The lower profile $V_-=V_+-w_0$ satisfies
$V_-(0)<0$ and $V_-'(s)>0$ on $s>0$. The operators
$A_\pm=-\dd_s^2+2V_\pm$ have simple discrete spectra with
\begin{equation}\label{eq:gap}
 \lambda_1(A_+)>0,\qquad \lambda_1(A_-)=-a_*<0<\lambda_2(A_-) .
\end{equation}
\end{lemma}

\begin{proof}
Minimize the form of $A_+$ under $\int |w|^3=1$. The form controls
the $H^1$ norm and $\int |s||w|^2$, hence gives compactness in
$L^3$ by the one-dimensional sup bound and truncation. Taking the
absolute value and rescaling by the positive multiplier gives a
solution $w_0>0$.

If two such solutions satisfy $w_1(0)>w_2(0)$, the identity
\[
 (w_1'w_2-w_1w_2')'=(w_2-w_1)w_1w_2
\]
and vanishing of the Wronskian at zero and infinity imply a first
crossing. There $w_1'<w_2'<0$ by Lemma~\ref{lem:reduce} and
uniqueness for initial data. The quantity
$E(w)=(w')^2/2-V_+w^2+w^3/3$ satisfies $E'=-V_+'w^2$.
Hence $E(w_1)-E(w_2)>0$ at the crossing and increases while
$w_1<w_2$. It would be negative at the next crossing or tend to
zero if there were none. Equal central data give identical solutions.

The confining potentials give compact resolvents. Since
$A_-w_0=-w_0^2$ there is a negative level. On $s>0$,
$A_-(-w_0')=2V_+'w_0>0$. Testing against the first Dirichlet
eigenfunction on this half-line gives a positive first odd level.
Sturm oscillation gives \eqref{eq:gap} and simplicity. Now
$V_-'>0$ on $s>0$ and the negative level implies $V_-(0)<0$.
\end{proof}

\subsection{Uniform bounds and a Dirichlet gap}
We need an amplitude bound independent of the period for continuation
and a normal form estimate on zero-trace functions for the
classification. Write $P(W)=-\Delta+2V_+-2W$ on the plane or
a cylinder. We call a solution semistable if its linearized form
is nonnegative on compactly supported tests.

\begin{proposition}\label{prop:bound}
The only semistable cell is $V_+$. There is a constant $B_2$
such that every nonzero deficit satisfies
\begin{equation}\label{eq:B}
                    v_0\le\|W\|_\infty\le B_2 .
\end{equation}
If $(2\pi/T)^2>2B_2-v_0$, all cells on $\R\times\T_T$
are independent of $z$.
\end{proposition}

\begin{proof}
For a compactly supported cutoff $\chi$, testing \eqref{eq:W}
with $\chi^2W$ gives
\begin{equation}\label{eq:cutW}
 \int\big(|\nabla(\chi W)|^2+2V_+(\chi W)^2\big)
  =\int\chi^2 W^3+\int|\nabla\chi|^2 W^2 .
\end{equation}
If $P(W)\ge0$, this implies
$v_0\int\chi^2W^2\le2\int|\nabla\chi|^2W^2$. For cutoffs equal
to one on a ball of radius $R$ and supported in the double ball
with $|\nabla\chi|\le C/R$, we obtain
$\int_{B_R}W^2\le C R^{-2}\int_{B_{2R}}W^2$.
Iteration and polynomial volume growth give $W=0$.
This argument also applies with a constant positive potential
in place of $2V_+$.

By normal monotonicity, a tangential translate or a limit of
translates attains $M=\sup W$ at the origin. Thus $M\ge v_0$.
If $M$ were unbounded, division by $M$ on length scale $M^{-1/2}$
in the lifted plane would give a locally smooth limit
$0\le v\le1$, $v(0)=1$, $-\Delta v=v^2$ on $\R^2$.
The circular mean of $v$ has derivative at most
$-(2\pi R)^{-1}\int_{B_1}v^2$ at radius $R\ge1$. Integration
contradicts nonnegativity. Finally $W_z$ is in the form domain on
the cylinder, has zero tangential mean and solves $P(W)W_z=0$.
Its form is at least $((2\pi/T)^2+v_0-2B_2)\|W_z\|_2^2$,
which proves the last assertion.
\end{proof}

The next estimate is uniform over the same class of profiles.
\begin{proposition}\label{prop:tracegap}
On the plane or any periodic quotient, the form of $P(W)$
on functions of zero trace at $s=0$ is bounded below by
$c>0$ times the squared $L^2$ norm.
\end{proposition}

\begin{proof}
On $s>0$ a nonzero cell deficit satisfies
\[
 P(-W_s)=2V_+'W,\qquad -W_s>0,\qquad
 P=-\Delta+2V_+-2W .
\]
On $0<s<S$, $-W_s\le C_S s W$ uniformly. Indeed use evenness,
Harnack's inequality and the interior second derivative bound
on a slightly larger strip, using the sup bound in the equation.
Also $\inf_{0<s<S}V_+'(s)/s>0$ since $V_+''(0)>0$.
Dividing tests by $-W_s$ and integrating by parts gives
\[
 \ip{Pu}{u}\ge\int_{s>0}\frac{2V_+' W}{-W_s}|u|^2
                         \ge c_S\int_{0<s<S}|u|^2 .
\]
One may first use compact supports in the open half-space
and then approximate in form norm. Choose $S$ large so that
$2V_+-2W\ge1$ beyond $S$. A convex combination with a small
multiple of the original form gives the claimed bound.
Reflection gives the other side. The proof also works on
periodic quotients, and for $W=0$ positivity is immediate.
\end{proof}

%% file: waves.tex
\subsection{The direction of bifurcation}
The first eigenvalue in \eqref{eq:gap} becomes neutral when the
lowest nonconstant tangential frequency is $k_*$. This is the
bifurcation mechanism of Dancer \cite[Theorem~1 and Remark~1]{Dancer}
for a constant linear potential. Here the cubic coefficient of
the reduced equation has a useful explicit lower bound.

Let $\phi>0$ be the $L^2(\R)$-normalized first eigenfunction of $A_-$.
For $t\ge0$, $t\ne1$ put
\begin{equation}\label{eq:J}
 q_0=\int_\R\phi^3,\qquad
 J(t)=\ip{(A_-+t a_*)^{-1}\phi^2}{\phi^2},
 \qquad g=-J(0)-\tfrac12 J(4).
\end{equation}
The estimate of \cite[Lemma~10.2]{slow} gives
\begin{equation}\label{eq:g}
 g\ge\frac{29q_0^2}{48a_*}>0 .
\end{equation}
We give the proof to fix the normalization.

\begin{proof}[Proof of \eqref{eq:g}]
Write $b=-V_-(0)/2$ and let $s(v)$ be the inverse of $V_-$ on
$s>0$. Since $V_-''=V_-^2-s^2$,
\[
 \tfrac12 V_-'(s(v))^2=\int_{-2b}^v (x^2-s(x)^2)\dif x .
\]
At $v=b$ the average of $x^2$ is $b^2$, so the average of $s(x)^2$
is strictly smaller than $b^2$ there and on every shorter initial
interval. The increasing solution
$Y=b-3b\operatorname{sech}^2(\sqrt{b/2}\,s)$ of $Y''=Y^2-b^2$
starts at the same value with zero derivative. Integrating the
reciprocal speeds up to each common height gives $V_->Y$ on $s>0$.
In units of $b/2$ the comparison operator is
$-\dd_x^2+4-12\operatorname{sech}^2x$. Its first two even levels
are $-5,3$, as seen by applying it to
$\operatorname{sech}^3x$ and
$\operatorname{sech}x(5\tanh^2x-1)$ and counting their zeros.
Min--max gives
\begin{equation}\label{eq:egap}
 a_*<5b/2,\qquad
 A_-\big|_{\{\phi\}^\perp\cap L^2_{\rm even}}\ge3b/2>3a_*/5 .
\end{equation}

The logarithmic derivative $v=\phi'/\phi$ satisfies
$v'=2V_-+a_*-v^2$, with $v'(0)<0$. At any zero of $v'$ on
$s>0$, $v''=2V_-'>0$. Thereafter $v$ would increase, eventually
becoming positive since $V_-\to\infty$, contrary to decay.
Thus $\log\phi$ is concave. Set $f_i(x)=\phi(x/i)^i$ and
$I_i=\int f_i$ for $i=2,3,4$. Then
$f_3((x+y)/2)\ge\sqrt{f_2(x)f_4(y)}$.
The increasing transport $y=T(x)$ between the probability densities
$f_2/I_2$ and $f_4/I_4$ has
$f_4(T)T'=I_4 f_2/I_2$. Integration using
$(1+T')/2\ge\sqrt{T'}$ yields $I_3^2\ge I_2 I_4$.
Hence $\|\phi^2\|_2^2\le9q_0^2/8$ and
$\|\phi^2-q_0\phi\|_2^2\le q_0^2/8$.
By \eqref{eq:egap} and $A_-+4a_*\ge3a_*$,
\[
 \frac{a_*}{q_0^2}\big(2J(0)+J(4)\big)
 \le -2+\frac{2}{8}\frac53+\frac{9}{8}\frac13=-\frac{29}{24}.
 \qedhere
\]
\end{proof}

\subsection{The local branch}
Write $\alpha=kz$ and take the mean in $\alpha$ in inner products
on $\R\times\T$. In these coordinates a positive solution of
\eqref{eq:W} solves
\begin{equation}\label{eq:F}
 -F_{ss}-k^2 F_{\alpha\alpha}+2V_+F-F^2=0 .
\end{equation}
The negative eigenvalue in \eqref{eq:gap} gives a simple kernel
at $k_*$ in the even subspace in $\alpha$.

\begin{proposition}\label{prop:wave}
For $k<k_*$ sufficiently close to $k_*$ there is a positive
solution $F_k$ of \eqref{eq:F}, even in $\alpha$ and strictly
decreasing for $0<\alpha<\pi$.
Write $j(k)$ for its flux in \eqref{eq:fluxintro}. With $a>0$
the coefficient
of $\phi\cos\alpha$ in $F_k-w_0$,
\begin{equation}\label{eq:small}
 \begin{split}
 F_k&=w_0+a\phi\cos\alpha
       +\frac{a^2}{2}\big(Z_0+Z_4\cos(2\alpha)\big)+O(a^3),\\
 Z_t&=(A_-+ta_*)^{-1}\phi^2,\qquad
 k^2=a_*-g a^2+O(a^4).
 \end{split}
\end{equation}
In a neighborhood of $(w_0,k_*)$ these solutions and their
half-period translates exhaust the nonconstant solutions even in
$\alpha$. The periodic linearization $P=-\dd_s^2-k^2\dd_\alpha^2+2V_+-2F_k$
has index one and kernel $\R\pa F_k$. The flux \eqref{eq:fluxintro}
has $j(k_*)=0$ by continuation and $j'(k_*-)=-a_*/g$.
\end{proposition}

\begin{proof}
We work on $\R\times\T$ in the space
$H^2\cap\{v:sv\in L^2\}$ with the sum norm.
This is the operator domain of $-\dd_s^2-k^2\dd_\alpha^2+2V_+$
with a norm equivalent to the graph norm.
Indeed, squaring the operator and integrating by parts bounds the mixed
term from below by $-C\|v\|_2^2$ since $V_+''$ is bounded.
Cutoff and local regularity give the estimate on the full domain.
The embedding $H^2\hookrightarrow L^\infty$ implies analyticity
of the quadratic map into $L^2$. For
$F=w_0+a\phi\cos\alpha+v$, solve the equation perpendicular
to $\phi\cos\alpha$ in the even subspace by the implicit function
theorem. The inverse exists by separation and \eqref{eq:gap}.
The complement starts in degree two. At $k=k_*$ its leading
coefficient is the inverse applied to
$\phi^2(1+\cos(2\alpha))/2$, as in \eqref{eq:small}.
The coefficient of $\phi\cos\alpha$ in the remaining residual is
\[
 a\big(k^2-a_*+g a^2+
    O(a^4+|k^2-a_*|a^2)\big).
\]
Indeed the cubic comes from $-2a\phi\cos\alpha\,v$.
Translation by $\pi$ changes $a$ to $-a$, so this residual is odd.
After division by $a$ the equation is regular in $k^2$.
The two signs of $a$ give the two centerings. We obtain
\eqref{eq:small} and $j(k)=ka^2/2+O(a^4)$,
with differentiated expansions by analyticity. The solution is
positive by \eqref{eq:F} and the positive inverse of the linear
part at zero.

On the even complement the index stays one. At the nontrivial
solution the derivative of the scalar residual at fixed $k$ is
$2g a^2+O(a^4)>0$. Differentiating the complementary equation gives
the corresponding direction orthogonal to the complement in the
quadratic form, so the even index is one with zero nullity.
In the odd subspace the only eigenvalue near zero has eigenfunction
$\pa F_k$. All others are positive by continuity from $k_*$.
Odd reflection identifies this eigenvalue with the first Dirichlet
level on $0<\alpha<\pi$. Its eigenfunction is strictly negative
there by \eqref{eq:small} and simplicity. Thus the period is least,
and the two extrema at each fixed $s$ are nondegenerate by the
boundary point lemma.

On compact parameter intervals all derivatives of $F_k$ decay faster
than any fixed exponential in $s$. This follows for parameter
derivatives by differentiating \eqref{eq:F} and comparing on the
tails with exponential barriers, starting with Lemma~\ref{lem:reduce}.
Local estimates give the spatial derivatives. The same argument
applies at $a=0$ in the parameter $a$.
\end{proof}

%% file: coercivity.tex
\section{The normal quadratic form at a crest}\label{sec:coercive}
To continue the local branch we vary the period and prescribe
a conserved integral. Its first variation at a crest is the pairing
with $W_{zz}$ there. We prove that the normal quadratic form is
strictly positive on the kernel of this pairing.

\begin{definition}\label{def:onecrest}
A \emph{wave} is a bounded positive solution $W$ of \eqref{eq:W}
on $\R^2$, even in $z$, of period $L$ in $z$, with $W_z<0$ for
$0<z<L/2$. A \emph{pulse} is a bounded positive solution on $\R^2$
with $\int(|\nabla W|^2+2V_+W^2)<\infty$.
Centering a pulse means translating its maximum to $z=0$.
\end{definition}

Until we prove Theorem~\ref{thm:planar} we assume the
tangential symmetry and monotonicity in the definition of a wave.
They imply that $L$ is its least period.
A pulse tends uniformly to zero at infinity. Indeed
Lemma~\ref{lem:reduce} controls the normal tails and a sequence
of nonvanishing values on a bounded normal strip would contradict
integrability by interior estimates. Comparison with a small-rate
radial exponential gives exponential decay, also of each derivative
by local estimates. Moving planes in $z$ gives evenness and strict
decrease for $z>0$ after a translation. Conversely a positive solution vanishing
at infinity has finite energy by the same comparison and local
estimates. For the symmetry argument we reflect across
$z=t$, comparing the reflection with $W$ on $z>t$.
At a negative minimum of the difference, $2W\ge v_0$, so the
minimum must lie in a fixed compact set. This starts the comparison
at large $t$ and confines all failures to that set. A last plane
exists by decay on the left. Unless equality holds there, strict
comparison and the boundary point lemma allow further motion as in
Lemma~\ref{lem:reduce}. Strict decrease follows from the boundary
point lemma at all earlier positions.

We use the strategy of Wei and Yang
\cite[\S\S4--6]{WY} for the planar cubic equation with constant
linear coefficient. Here the quadratic nonlinearity and the
growing potential change the estimate at the crest. We use a
modified dilation of its trace, and bound the two required
derivatives by moment inequalities. The proof includes a finite
calculation with rational numbers in Appendix~\ref{app:signs}.

\subsection{Monotonicity of the normal derivatives}
In this section, Section~\ref{sec:classify} and
Appendices~\ref{app:signs} and~\ref{app:sections}, rescale both
coordinates by $\sqrt{v_0}$ and divide the wave or pulse and
$2V_+$ by $v_0$. Denote the resulting functions by $w,V$.
With the new coordinates still denoted by $s,z$,
\begin{equation}\label{eq:rescalecrest}
 -\Delta w+Vw=w^2,\qquad V(0)=1,\qquad
 V''=V^2/2-2s^2/v_0^3 .
\end{equation}
In particular $V''>0$, $0<sV'\le V$ for $s>0$, since $V$ is
strictly above its asymptote and $V'$ increases to the slope of
that asymptote. Write $0<z<l$ for the interval of decrease,
where $l=\infty$ for a pulse. Set
\begin{equation}\label{eq:crestnotation}
 \Gamma=-s^{-1}\dd_s,\qquad
 f=w(\cdot,0),\quad k=-w_{zz}(\cdot,0),\quad g=\Gamma f,\quad
 A_f=-\dd_s^2+V-2f .
\end{equation}
Here $g$ and $k$ are local notation, with $k>0$ by the
boundary point lemma applied to $-w_z$ at the crest. We take
Neumann data at $s=0$ for $A_f$. All $\Gamma$ derivatives at
zero are defined by smooth even extension. We call a function
completely monotone in $s^2/2$ if $\Gamma^j$ of it is nonnegative
for every $j\ge0$.

The following properties replace the derivative comparisons for
the constant potential in \cite[Lemmas~4.2--4.4]{WY}.
\begin{lemma}\label{lem:cm}
The functions $-\Gamma V,f,k,g-k$ are completely monotone in
$s^2/2$. The ratios $k/f$ and $q_c=-A_fk/k$ are nonincreasing
on the half-line.
\end{lemma}

\begin{proof}
We first lift the differentiated equations to higher radial
dimensions, then compare pairs of sections.

\step{1}{Radial equations}
Write $\Delta_d=\dd_s^2+(d-1)s^{-1}\dd_s$ and
$P_d=-\Delta_d-\dd_z^2+V-2w$. Since
$\Gamma\Delta_d=\Delta_{d+2}\Gamma$, the equation for
$U_1=-\Gamma V$ is $(-\Delta_3+V)U_1=4/v_0^3$.
For $m\ge2$ the right side for $-\Gamma^m V$ in dimension
$2m+1$ is
$\frac12\sum_{j=1}^{m-1}\binom mj(\Gamma^j V)(\Gamma^{m-j}V)$.
The derivatives tend to zero by the line asymptotics. The maximum
principle on each lifted space therefore gives strict positivity.

Put $G=\Gamma w$. We have $G\ge0$ and $P_3G=U_1w>0$.
Thus $G>0$, including at the axis, by the strong minimum
principle. Division by $G$ in the form of $P_3$ gives
\[
 \int (|\nabla u|^2+(V-2w)u^2)s^2\dif s\dif z
 \ \ge\ \int (U_1w/G)u^2s^2\dif s\dif z .
\]
The condition in $z$ can be Neumann or Dirichlet since $G_z=0$
at finite ends. The same strict positivity holds with $s^{d-1}$
for $d\ge3$. Indeed substituting $s^{(d-3)/2}u$ on the left
gives the $d$-dimensional form minus
$\tfrac14(d-3)(d-1)\int u^2s^{d-3}\dif s\dif z$.
These inequalities extend from compactly supported tests by cutoff
and approximation.

For $m\ge2$,
\[
 P_{2m+1}\Gamma^m w
 =\sum_{j=1}^{m-1}\binom mj(\Gamma^j w)(\Gamma^{m-j}w)
   -\sum_{j=1}^m\binom mj(\Gamma^j V)(\Gamma^{m-j}w).
\]
Induction and testing with the negative part give
$\Gamma^m w>0$ by the strong minimum principle.

\step{2}{The tangential derivative}
Write $v=-w_z$ and $Z=zG-v$. Then
\[
             P_1v=0,\qquad P_3 Z=zU_1 w .
\]
Indeed $G_z=-\Gamma v$. We have $v>0$ in the strip and $Z\ge0$
at finite ends. The same tests give $Z>0$ inside. Applying
$\Gamma^m$ to these two equations gives positive right sides
for $m\ge1$ by the product rule and the signs already proved.
At the ends $\Gamma^m v=0$, $\Gamma^m Z=z\Gamma^m G\ge0$.
All tests are justified by decay, including the factor $z$ for
a pulse. Hence both derivatives are positive inside, and the
boundary point lemma at $z=0$ gives
$\Gamma^m k,\Gamma^m(g-k)>0$ for $m\ge0$.

\step{3}{Comparison of two sections}
For $u=w$ or $v$ we have $(-\Delta+C)u=0$ with $C=V-w$ or
$V-2w$. In both cases $C_{sz}<0$ in the open quadrant of the
strip, since $w_{sz}=s\Gamma v>0$. On
$0<s_1<s_2$, $0<z_1<z_2<l$, put $u_{ij}=u(s_i,z_j)$ and
$D=u_{11}u_{22}-u_{12}u_{21}$. Then
\[
 (-\Delta_{\R^4}+C_{11}+C_{22})D
   =(C_{12}+C_{21}-C_{11}-C_{22})u_{12}u_{21}>0 .
\]
The sign follows by integrating $-C_{sz}$ over
$[s_1,s_2]\times[z_1,z_2]$. The negative part of $D$ extends by zero through the two equality
faces. On the other faces $D$ has the respective Neumann or
Dirichlet conditions of $u$. The form of the displayed operator
on the product strip is nonnegative by division by $u$ in each
factor, first on tests away from any Dirichlet face and then
by density. Testing gives $D\ge0$. Thus $(\log u)_{sz}\ge0$.
At $z=0$ the expansions are
\[
 w=f\big(1-z^2 k/(2f)+O(z^4)\big),\qquad
 v=zk\big(1-z^2 q_c/6+O(z^4)\big).
\]
They hold locally with derivatives by the equations. The two
ratio assertions follow.
\end{proof}

\subsection{A constraint from the second tangential derivative}
Write $\psi>0$ for the first Neumann eigenfunction of $A_f$
and $\lambda_1<\lambda_2$ for its first two levels. Here
$A_f f=-f^2-k$, so $\lambda_1<0$.
The Wronskian $\psi k'-\psi'k$ vanishes at zero and infinity
and its derivative is $(q_c+\lambda_1)\psi k$.
By Lemma~\ref{lem:cm}, $k/\psi$ is nondecreasing and is strictly
increasing unless constant. In particular,
\begin{equation}\label{eq:b0}
       \frac{\Gamma k(0)}{k(0)}\le 2f(0)-1+\lambda_1 .
\end{equation}

For the power three at constant potential, a dilation test at
the radial solution appears in \cite[Proposition~5.5]{WY}.
The constant term in the following test contributes
$(V-2f)/4$ to $-A_f T$. This term is useful where $f$ is small.
\begin{lemma}\label{lem:sign}
For the crest of every wave or pulse in \eqref{eq:rescalecrest},
\[
 T=\tfrac34 f+sf'-\tfrac14
 \quad\text{satisfies}\quad
 \left(\frac{T}{k}\right)'<0,\qquad
 \left(\frac{-A_f T}{k}\right)'>0
                 \quad(s>0).
\]
\end{lemma}

We give the pointwise proof of Lemma~\ref{lem:sign} in
Appendix~\ref{app:signs}. We use it here to exclude an additional
nonpositive direction, adapting the Sturm comparison in
\cite[Lemma~5.2]{WY} to confinement.
\begin{proposition}\label{prop:coercive}
For some $c_f>0$ and every $\eta$ in the form domain on $s>0$,
\begin{equation}\label{eq:coercive}
 \int_0^\infty k\eta\dif s=0
 \quad\Longrightarrow\quad
 \int_0^\infty (|\eta'|^2+(V-2f)|\eta|^2)\dif s
                          \ge c_f\|\eta\|_2^2 .
\end{equation}
\end{proposition}

\begin{proof}
We show first that a constrained minimizer has one sign change,
then test its equation with $T$.

\step{1}{The minimizer}
Let the minimum on the constrained unit sphere be $\lambda$.
It is attained by a real function since the resolvent is compact.
We have $\lambda>\lambda_1$. If $k$ is proportional to $\psi$,
a second eigenfunction $\eta$ can be chosen negative before its
unique zero and positive afterwards. Then $(A_f-\lambda)\eta=0$.

Otherwise $k/\psi$ is strictly increasing. The second eigenfunction
has nonzero pairing with $k$, by subtracting from $k/\psi$ its
value at the node and using orthogonality to $\psi$. A combination
with $\psi$ gives $\lambda<\lambda_2$. The multiplier of the linear
constraint is therefore nonzero and we can normalize the minimizer
by $(A_f-\lambda)\eta=k$. We show that $\eta$ has the same change
of sign as in the proportional case.

Put $\beta=\psi\eta'-\psi'\eta$. Then $\beta(0)=0$ and
\[
 -(\beta'/\psi^2)'-(\lambda-\lambda_1)\beta/\psi^2
                    =(k/\psi)'\ge0 .
\]
For $\zeta$ smooth of compact support in $(0,\infty)$, choose
$\Phi'=\zeta/\psi^2$ and $\int\psi^2\Phi=0$. The variational
bound for $\psi\Phi$ gives
$(\lambda_2-\lambda_1)\int\psi^2\Phi^2\le\int\psi^2|\Phi'|^2$.
Thus $\int\zeta^2/\psi^2=-\int\zeta'\Phi$ and Cauchy--Schwarz give
\[
          (\lambda_2-\lambda_1)\int\zeta^2/\psi^2
                      \le\int|\zeta'|^2/\psi^2 .
\]
This holds also for $\beta^-=\max(-\beta,0)$ by cutoff and
density. Indeed $\beta'/\psi=-(\lambda-\lambda_1)\eta-k$ and
$\beta/\psi\in L^2$, since $|\psi'/\psi|\le C\sqrt{1+s}$ by
Harnack and interior estimates on scale $(1+s)^{-1/2}$.
Testing the differential inequality by the negative part with
cutoffs now gives
$(\lambda_2-\lambda)\int(\beta^-)^2/\psi^2\le0$.
Consequently $\eta/\psi$ is nondecreasing. Orthogonality to $k$
gives the claimed change of sign. An interval of zeros is
impossible since $(A_f-\lambda)\eta=k>0$.

\step{2}{The dilation test}
Since $fk'\le k f'$, integration by parts gives
$-\int k f=\int s(f k'+k f')\le2\int sk f'$. Also
\[
 \frac{\int kf}{\int k}\ge\frac{\int f^2}{\int f}\ge1.
\]
The first inequality is the nonnegative covariance of $k/f$ and
$f$ for the measure $f\dif s$, and the second follows from
$\int f^2=\int(Vf+k)$. Thus $\int kT\ge\frac14\int k(f-1)\ge0$.
If $\lambda\le0$, then $-(A_f-\lambda)T/k$ is strictly increasing
by Lemma~\ref{lem:sign}. Subtracting its value at a zero of $\eta$
and integrating against $k\eta$ gives
\[
 0<\int\eta\,[-(A_f-\lambda)T]
           =-\int T(A_f-\lambda)\eta\le0 .
\]
Although $T$ tends to a constant, integration by parts is valid
by exponential decay of $\eta,\eta'$ from their equation.
This contradiction proves \eqref{eq:coercive}.
\end{proof}

The sign of the form and the orthogonality condition are invariant
under undoing the dilation in \eqref{eq:rescalecrest}. In the
original units the normal potential is $2V_+-2W(\cdot,0)$ and
the constraint is orthogonality to $-W_{zz}(\cdot,0)$.

%% file: family.tex
\section{Continuation by a conserved integral}\label{sec:family}
We return to the original cell variables. Prescribing the stress
across a normal section leaves the period free. This gives a
global parameter for all waves of Definition~\ref{def:onecrest}
and connects them to the pulse. For a constant linear potential,
Alessio and Montecchiari \cite[Theorem~1.1]{AM} construct
positive layered solutions at prescribed energy, periodic for
energies strictly between minus the mountain-pass level and
zero. Their energy has the opposite sign to our stress.

\subsection{The stress and the linearized problem}
For a solution of \eqref{eq:W} with one tangential variable set
\begin{equation}\label{eq:stress}
 \mathcal H(W)=\int_\R
    \left(\tfrac12 W_s^2-\tfrac12 W_z^2+V_+W^2-\tfrac13 W^3\right)
                              \dif s,\qquad H_*=\mathcal H(w_0).
\end{equation}
The integral is independent of $z$ by differentiation and
integration by parts. In particular $H_*=\int w_0^3/6>0$, and
a pulse has stress zero by decay. A wave has positive stress.
Indeed at its trough, $A_+ W-W^2=W_{zz}>0$, so there
$\mathcal H(W)>\int W^3/6$.

For a wave or pulse put $l=L/2$ or $l=\infty$, respectively, and
\[
 A(z)=-\dd_s^2+2V_+-2W(\cdot,z),\qquad
 P=-\dd_z^2+A(z),\qquad v=-W_z .
\]
On the half-strip $0<z<l$, $v$ is the positive first Dirichlet
mode at zero. Put $k_0=v_z(\cdot,0)>0$ and, if $l<\infty$,
$k_l=-v_z(\cdot,l)>0$. The form is strictly positive on odd functions of $s$
by Proposition~\ref{prop:tracegap} (use reflection in $z$
in the Neumann half-strip problem). For a pulse all levels near or below zero are discrete. In fact outside a
large rectangle the potential is bounded below by $v_0/2$,
and Neumann cuts at the rectangle give a finite count below
$v_0/3$.

We use the convexity argument of \cite[Proposition~6.2]{WY}
with the new estimate \eqref{eq:coercive}. Integrals in pairings
of traces are over the full normal line.

\begin{lemma}\label{lem:convex}
Suppose $P\eta=0$ on $0<z<l$, $\eta$ is even in $s$,
$\eta_z(0)=0$, $\ip{k_0}{\eta(0)}=0$ and $\eta$ has finite
form norm. For $l<\infty$ suppose also
$\eta_z(l)\in\R k_l$. Then $\eta=0$.
\end{lemma}

\begin{proof}
The Wronskian $\ip{v_z}{\eta}-\ip{v}{\eta_z}$ is constant
in $z$. It is zero at $z=0$, so $\ip{k_l}{\eta(l)}=0$
when $l<\infty$. For a real solution define
$E=\|\eta_z\|_2^2-\ip{A(z)\eta}{\eta}$ and $N=\|\eta\|_2^2$.
The equation and Proposition~\ref{prop:coercive} give
\begin{equation}\label{eq:convex}
 E(0)\le0,\qquad E'=2\int W_z\eta^2\dif s\le0,\qquad
 N''=4\|\eta_z\|_2^2-2E\ge0 .
\end{equation}
The identities follow also for form solutions by elliptic
regularity and normal cutoffs. The Neumann data are smooth and
rapidly decreasing, and on the tails the equation with confining
potential gives exponential decay by weighted testing.
Here $N'(0)=0$ and either $N'(l)=0$ or $N$ is integrable.
Thus $N$ is constant, and \eqref{eq:convex} and strict positivity
in \eqref{eq:coercive} give $\eta=0$.
\end{proof}

We now vary the wave and its period simultaneously, writing
$F(s,\alpha)=W(s,\alpha/k)$, $k=2\pi/L$.
Let $\mathcal R(F,L)$ denote the left side of \eqref{eq:F}.
The full energy on a period is
\begin{equation}\label{eq:Eperiod}
 \mathcal E(F,L)=L\int_\R\av_\alpha
 \left(\tfrac12 F_s^2+\tfrac12 k^2 F_\alpha^2+
                               V_+F^2-\tfrac13 F^3\right)\dif s .
\end{equation}
Thus $\mathcal E_F=L\mathcal R$ in mean measure, and
$\mathcal E_L$ at a solution equals $\mathcal H(W)$.
Averaging avoids any trace requirement in the nonlinear map.

\begin{proposition}\label{prop:stress}
At every wave the derivative of
$(F,L)\mapsto(\mathcal R,\mathcal E_L)$ is an isomorphism on
the even-in-$\alpha$ space of Proposition~\ref{prop:wave}
times $\R$, with target $L^2_{\rm even\ in\ \alpha}\times\R$.
The full kernel at a pulse is $\R W_z$.
\end{proposition}

\begin{proof}
The derivative at a wave is Fredholm of index zero since the
linearization at fixed $L$ is self-adjoint with compact resolvent.
Take a kernel pair $(b,d)$. The odd part in $s$ of $b$ vanishes
by strict positivity. The variation at fixed physical $z$,
\[
              \eta=b(s,kz)-(d/L)z W_z(s,z),
\]
satisfies $P\eta=0$, $\eta_z(0)=0$, $\eta_z(l)=-d k_l/2$.
Its stress variation is constant by the linearized equation,
and equals $-\ip{k_0}{\eta(0)}$. The derivative of the average
$\mathcal E_L$ is that same constant, since the unvaried stress
is independent of $z$. Hence Lemma~\ref{lem:convex} gives
$\eta=0$, and then $d=0$ and $b=0$.

At a pulse the odd-in-$z$ kernel is simple by the positive
Dirichlet mode. For an even-in-$z$ kernel vector the Wronskian
with $v$ vanishes at infinity by integrability, so its pairing
with $k_0$ is zero. The same lemma applies to its even part in
$s$, and the odd part in $s$ vanishes as before.
\end{proof}

\subsection{The entire family and the limit of long periods}
The implicit function theorem now gives a local analytic graph
over $H=\mathcal H(W)$. All nearby solutions in this graph are
waves. Positivity follows from the equation with right side $W^2$,
and the first Dirichlet level stays simple with eigenfunction
$-W_z$. We show that these local graphs exhaust one interval.

\begin{theorem}\label{thm:cellglobal}
For each $0<H<H_*$ there is exactly one wave $W^H$ of stress
$H$ centered at $z=0$. These are all the waves. Their least
period $L(H)$ and their profiles in $\alpha$ are real analytic
on the interval, and
\begin{equation}\label{eq:Lends}
 L(H)\longrightarrow\infty\quad(H\downarrow0),\qquad
 L(H)\longrightarrow L_*\quad(H\uparrow H_*).
\end{equation}
In particular every $L>L_*$ occurs. There is exactly one centered
pulse $Q$. For all sufficiently large $L$ the wave is unique at that
period and
\begin{equation}\label{eq:pulserate}
 \sup_{s\in\R,\ |z|\le L/2}|W^H(s,z)-Q(s,z)|\le C e^{-cL}.
\end{equation}
The derivative $L'$ is negative near both ends.
\end{theorem}

\begin{proof}
We determine all possible limits at finite and infinite period,
then continue in $H$ and prove uniqueness at the pulse end.

\step{1}{Finite periods}
By Proposition~\ref{prop:bound} the heights are bounded above
and away from zero, and $L$ is bounded away from zero.
For $L$ in a compact subset of $(0,\infty)$, elliptic estimates
and Lemma~\ref{lem:reduce} give subsequential convergence in
the graph norm in \eqref{eq:F}. Every limit is a wave or $w_0$,
by the sign of the derivative. In the latter case the limiting
first Dirichlet level is $-a_*+(2\pi/L)^2=0$ by convergence of
the forms in the fixed angle. Thus $L=L_*$. The entire local
family near this point is given by \eqref{eq:small}, with $a>0$
for a crest at zero. At the crest, the first variation of the
normal energy at $w_0$ vanishes and the second variation on
$\phi$ is $-a_*$. Consequently
\begin{equation}\label{eq:Hsmall}
             H=H_*-a_*a^2/2+O(a^4).
\end{equation}
The stress is even and analytic in $a$ by the half-period
translation. Equations \eqref{eq:small} and \eqref{eq:Hsmall}
give $L'<0$ near $H_*$.

\step{2}{Unbounded periods}
For a sequence with $L\to\infty$, extraction at the crest gives
a nonzero limit on the plane. Values at bounded $s$ with both
$z\to\infty$ and $L/2-z\to\infty$ tend uniformly to zero.
Indeed a limit translated to such points has nonnegative
linearization on compactly supported tests, by division by
$-W_z>0$ on the original open half-period. By
Proposition~\ref{prop:bound} this limit is zero. Near the trough
the same conclusion follows from monotonicity and the values at
$L/4$. Together with the normal tails this gives uniform smallness
outside a fixed rectangle in $|z|\le L/2$, with any prescribed
small bound for all sufficiently large $L$.

There is uniform exponential decay in distance from the crest.
Outside the rectangle $2V_+-W\ge c(1+|s|)$. Testing the equation
with $e^{2b(|s|+|z|)}W$, using the periodic distance $|z|$
and truncating the weight first, bounds
\[
 \int_{|z|<L/2} e^{2b(|s|+|z|)}
       (|\nabla W|^2+(1+|s|)W^2)\dif s\dif z\le C
\]
for small $b>0$. Indeed the weight costs at most $2b^2$ in
the potential and the negative part is on a bounded set.
Local estimates give pointwise decay, also for derivatives
after decreasing $b$. Thus the limit is a pulse, with stress zero.

\step{3}{Continuation}
Continue any local graph maximally in both directions of $H$.
The stress is bounded by the uniform normal estimates. At either
finite endpoint of its parameter interval a subsequence converging
to a wave would extend the graph, by the local analytic isomorphism
and uniqueness on overlapping intervals. Each endpoint must therefore have stress $0$ or $H_*$.
The endpoints are distinct, so the maximal interval is $(0,H_*)$ and \eqref{eq:Lends} holds. There is at least one
graph by \eqref{eq:small}. Any two coincide near $H_*$ by the
local reduction and \eqref{eq:Hsmall}, hence everywhere. This
also proves the existence of a pulse by passage to the other end.

\step{4}{Uniqueness of the pulse}
Given any centered pulse $Q$, cut it off smoothly between
$|z|=L/4$ and $L/3$ and extend periodically. The residual is
$O(e^{-cL})$ in both $L^2$ and sup norm. The even-in-$z$
linearization at this approximation has a uniform gap at zero.
Indeed a normalized sequence of eigenfunctions with levels
tending to zero has exponentially small tails by the preceding
weighted test, now with potential $2V_+$ minus twice the
approximation and the level. Local compactness gives a nonzero
even kernel vector at $Q$, contrary to Proposition~\ref{prop:stress}.
The inverse into the graph domain is bounded uniformly, by the
estimate in Proposition~\ref{prop:wave} in physical coordinates.
The embedding into the sup space is uniform by local Sobolev
estimates. Contraction therefore gives an even solution with
graph and sup errors $O(e^{-cL})$, unique in a fixed small
graph ball. It is positive. Its derivative is nonzero and is
a first Dirichlet mode, since two independent nonpositive
Dirichlet modes would give two in the limiting half-plane by
the same compactness. Hence it is a wave with crest at zero.

This solution depends continuously on $L$ by local inversion.
Its positive stress tends to zero and therefore covers an
interval $(0,H_1)$ as $L$ varies. Two distinct pulses would
produce the same waves for a sequence of stresses tending to
zero, contrary to their different limits on compact sets.
Thus the pulse is unique. Every long-period wave is close to
the cutoff of this pulse in the graph norm by the compactness
and tail estimates above. Local uniqueness gives
\eqref{eq:pulserate}. Fixed-period even invertibility on this
end implies $L'\ne0$ there by Proposition~\ref{prop:stress},
and the limit in \eqref{eq:Lends} determines its sign.
\end{proof}

\subsection{Flux and the constraint at the two extrema}
For the wave of stress $H$ define
\begin{equation}\label{eq:globalflux}
 j=\frac1{2\pi}\int_{\R\times(0,L)}|W_z|^2\dif s\dif z,\qquad
 j_{\max}=\frac1{2\pi}\int_{\R^2}|Q_z|^2\dif s\dif z .
\end{equation}
Thus $j=k\|\pa F\|_2^2$ in mean measure. Along the family,
$\mathcal E=LH+2\pi j$ and
$d\mathcal E/dH=HL'$ by stationarity in $F$. Consequently
\begin{equation}\label{eq:jH}
             \frac{dj}{dH}=-\frac{L}{2\pi}=-\frac1k .
\end{equation}
By the endpoint limits and the uniform tails, $j$ runs from
zero to $j_{\max}$ as $H$ decreases. We write $F(s,\alpha;j)$
and $k(j)$ for this parametrization. The frequency is analytic
through $j=0$ by Proposition~\ref{prop:wave}. Near zero it is
the inverse of \eqref{eq:fluxintro}. The profile continues
analytically in $\sqrt j$. On compact subintervals of
$0<j<j_{\max}$ all parameter derivatives decay faster than any
fixed exponential in $s$, by the tail argument in
Proposition~\ref{prop:wave}.

We shall count negative eigenvalues by cutting at a crest and
a trough. The next estimate also controls the modes orthogonal
to the translation direction in Section~\ref{sec:osc}.
Denote the Neumann form on $\R\times(0,l)$ by $\mathfrak q$.
\begin{lemma}\label{lem:trace}
For every wave the restriction of $\mathfrak q$ to
\begin{equation}\label{eq:traces}
              \ip{k_0}{u(0)}=\ip{k_l}{u(l)}=0
\end{equation}
is nonnegative and its kernel is $\R v$.
\end{lemma}

\begin{proof}
The constraints are independent and continuous on the form domain.
The function $v$ belongs to the restricted kernel by Green's formula.
Any kernel vector $\eta$ satisfies $P\eta=0$ inside, with
$\eta_z(0)\in\R k_0$ and $\eta_z(l)\in\R k_l$ by boundary
multipliers. Its odd part in $s$ is zero by positivity. After a
multiple of $v$ has been subtracted to arrange $\eta_z(0)=0$,
Lemma~\ref{lem:convex} gives zero.

It remains to check the sign. In the fixed angle, the levels of
the restricted form are continuous along the family by min--max.
Indeed one can correct the two trace functionals by multiples of two
fixed smooth tests with invertible pairing matrix, locally in $H$.
The resulting identifications differ from the identity by $o(1)$
in form norm as the parameter tends to the reference point.
The same holds at $H_*$ after normalizing $k_0,k_l$ in $L^2$.
Both then tend to $\phi$ by \eqref{eq:small}. In the limit,
the $\phi$ coefficient has Dirichlet data on $(0,\pi)$ and form
operator $-a_*-a_*\dd_\alpha^2$, while the normal complement is
strictly positive by \eqref{eq:gap}. The zero level is simple
and there are no negative levels. Since the restricted kernel
stays simple, the sign persists along the whole interval.
\end{proof}

%% file: classification.tex
\section{Classification on the plane by two scalar data}\label{sec:classify}
Theorem~\ref{thm:cellglobal} applies to profiles with a
prescribed symmetry and one crest per period. To remove both
hypotheses we prove that a Gaussian average and its derivative
on one normal section determine a bounded solution on the plane.

For $-\Delta U+U=U^3$ on the plane, Wei and Yang
\cite[Theorems~1.1--1.2 and \S\S7--8]{WY} classify positive
solutions decaying uniformly in one direction. Their proof uses
the value and gradient at a point of a translated solution. Our potential precludes
normal translation. The broader question of describing all
bounded elliptic solutions by finitely many coordinates occurs
in Mielke's work on an infinite strip \cite[\S1, (1.1)]{Mielke}.
Here we first enclose all normal sections in a convex
set of profiles. This gives a quadratic inequality for differences
of arbitrary bounded solutions.

Throughout this section use the units of \eqref{eq:rescalecrest}.
Thus $w$ is the positive cell deficit divided by $v_0$, and
both coordinates have been multiplied by $\sqrt{v_0}$. Write
$A=-\dd_s^2+V$ and
\[
      \rho_b(s)=\sqrt{b/(2\pi)}\,e^{-b s^2/2},\qquad
      y_b(z)=\int_\R \rho_b(s)w(s,z)\dif s\qquad (b>0).
\]

\subsection{An enclosure of the normal sections}
For later use set $x=s^2$. By the estimates of
Appendix~\ref{app:signs},
\begin{equation}\label{eq:Vbounds}
 \max\{1+x/4-x^2/80,\sqrt{3x/4}\}\le V\le1+x/4 .
\end{equation}
Indeed the Taylor bounds here use only the global signs of
$\Gamma^j V$ for $j\ge1$ and the estimate $d=-\Gamma^2 V(0)<1/10$
in that appendix. The lower bound by a linear function follows
from $4/v_0^3>3/4$ and $V_+\ge |s|$ in the original units.

We shall enclose the sections in the convex hull of zero and
a curve of explicit Gaussians. Define
\begin{equation}\label{eq:budget}
 R(t)=\frac{5/11}{\sqrt{1+10t/9}}+\frac{t-11/5}{125}
                        +4(7/20-t)e^{-6t},\qquad t\ge0 .
\end{equation}

\begin{lemma}\label{lem:mixture}
For every $z$ there is a finite positive measure $\eta_z$ on
$[0,\infty)$ with
\begin{equation}\label{eq:mixture}
 w(s,z)=\int e^{-t s^2/2}\dif\eta_z(t),\qquad
                       \int R(t)\dif\eta_z(t)\le1 .
\end{equation}
\end{lemma}

\begin{proof}
After deriving the representation, we estimate in turn the
three integrals from \eqref{eq:budget}.

\step{1}{Complete monotonicity}
The signs $\Gamma^j w\ge0$ in Lemma~\ref{lem:cm} hold without
any assumption on $z$. Indeed, for the lifted operator $P_3$
in that proof, the change from $u$ to $s u$ identifies the form
in radial measure with the Dirichlet form on $s>0$. This has
a uniform gap by Proposition~\ref{prop:tracegap}. The higher
lifts have the same bound by the conjugation in
Lemma~\ref{lem:cm}. Testing each lifted equation with the negative
part using cutoffs in $z$ therefore gives the signs by induction.
The cutoff error tends to zero since each derivative has
uniformly bounded squared integral in the radial measure at
each $z$, by normal decay and even smoothness.

For completeness, write $f(\sigma)=w(\sqrt{2\sigma},z)$.
For each $\epsilon>0$ the functional $X^j\mapsto f(j\epsilon)$
is positive on polynomials nonnegative on $[0,1]$ by the
finite-difference argument at the start of Appendix~\ref{app:signs}.
Hence it extends to a positive functional on $C[0,1]$, represented
by a measure of mass $f(0)$. Push the measure to $[0,\infty]$
by $t=-\log(X)/\epsilon$, including infinity at $X=0$. Take
a weak limit as $\epsilon\downarrow0$. For $j\epsilon\to\sigma>0$
the functions $e^{-j\epsilon t}$ converge uniformly on the
compactification to $e^{-\sigma t}$, so the limiting integral
equals $f(\sigma)$. Continuity at zero excludes mass at infinity.
This gives \eqref{eq:mixture} for the profile, and by monotone
convergence the moments at zero are $\Gamma^j w(0,z)$.

\step{2}{Averages}
By \eqref{eq:Vbounds} and integration by parts,
\begin{equation}\label{eq:avgdiff}
 \begin{split}
 y_b''&\le\int\rho_b\big((1+b+(1/4-b^2)s^2)w-w^2\big)\dif s\\
      &\le B_b y_b-y_b^2+C_b,\qquad
 B_b=1+\frac1{4b},\qquad C_b=\frac12\left(b-\frac1{4b}\right)^2 .
 \end{split}
\end{equation}
In the second inequality we complete the square in $w-y_b$.
The variance of $s^2$ in the Gaussian is $2/b^2$.
Positivity on the entire line implies
\begin{equation}\label{eq:avgceil}
       y_b\le 3B_b/4+\sqrt{(3B_b/4)^2+3C_b}.
\end{equation}
In fact above this bound $y_b''<0$ and
$y_b^3/3-B_b y_b^2/2-C_b y_b>0$. We follow a direction of decrease, starting with zero
derivative if necessary.
The sum of this polynomial and $(y_b')^2/2$ cannot decrease.
Since the polynomial on the interval down to zero has its
strict maximum at the starting value, the solution would reach
zero in finite distance. For $b=9/10$ we obtain $y_b<11/5$.
This bounds the integral of the first term of \eqref{eq:budget}
by one.

\step{3}{The derivative at the origin}
Put $m_j(z)=\Gamma^j w(0,z)$, $p=m_1/m_0$ and $M=\sup w$.
Then $p_*=\sup p$ is finite by Harnack's inequality and interior
estimates. The equation gives
\[
 m_0''=(1-m_0)m_0+m_1,\qquad
 m_1''=(1-2m_0)m_1+3m_2-m_0/2 .
\]
Since $m_2 m_0\ge m_1^2$, at a maximum of $p$ we have
$0\ge p''\ge 2p^2-Mp-1/2$. The same inequality holds for $p_*$
by translating to a maximizing sequence, dividing $w$ by its
central value there and taking a locally smooth limit by Harnack's
inequality. The unnormalized central values can converge to zero.
Thus
\begin{equation}\label{eq:centralp}
 p_*\le\frac{M+\sqrt{M^2+4}}4,\qquad
          y_b(z)\ge \frac{m_0(z)}{\sqrt{1+p_*/b}} .
\end{equation}
The second inequality follows from Jensen's inequality for
$(1+t/b)^{-1/2}$ and the representation. By normal monotonicity
$M=\sup m_0$, so $M\le(11/5)\sqrt{1+10p_*/9}$. Substitution
in $2p_*^2-Mp_*-1/2\le0$ gives $p_*<11/5$. Indeed
$(2p-1/(2p))/\sqrt{1+10p/9}$ is increasing and exceeds $11/5$
at $p=11/5$. This proves nonpositivity for the second term of
\eqref{eq:budget} after integration.

\step{4}{The derivative at $s=\sqrt{12}$}
Let $A\psi=\lambda\psi$ at its first level, $\psi>0$. Gaussian
testing with $e^{-s^2/4}$ and \eqref{eq:Vbounds} gives
$\lambda\le3/2$. As in the proof of \eqref{eq:g},
$a=-\psi'/\psi$ is positive and increasing on $s>0$, by
$a'=a^2-V+\lambda$. With $P=-\Delta+V-2w$ we obtain
\[
             (P+2a')(-w_s-aw)=a w^2 .
\]
The Dirichlet gap and cutoff argument give $-w_s\ge aw$ on
$s>0$. Here $a$ and $a'$ have at most polynomial growth by
the Riccati equation and local estimates for $\psi$ as in
Proposition~\ref{prop:coercive}. At $s=\sqrt{12}$,
$a^2\ge V-\lambda\ge3/2$. Thus $\Gamma w\ge(7/20)w$ there.
By the representation this proves the last required sign in
\eqref{eq:budget}.
\end{proof}

\subsection{A quadratic inequality for differences}
We work on the full normal line in the even subspace. Let
$E=e^{-3s^2/5}$, $e=E/\|E\|_2$, $k_c=21/10$ and let
$\Pi$ be the orthogonal projection onto $\R e$.
We use the following one-dimensional form estimate, proved
by rational bounds in Appendix~\ref{app:sections}.

\begin{lemma}\label{lem:ranksection}
The function $R$ in \eqref{eq:budget} is positive. For $g=0$
or $g=e^{-ts^2/2}/R(t)$, $0\le t<\infty$, there is a piecewise
constant choice of $\gamma\in[1/20,3/2]$ such that, for
$A_g=A-2g$ and a uniform $\epsilon>0$,
\begin{equation}\label{eq:ranksection}
 \ip{A_g e}{e}\le 2k_c\gamma-k_c^2-\epsilon,\qquad
 A_g-\gamma^2+(\gamma+k_c)^2\Pi\ \ge\ \epsilon .
\end{equation}
Both inequalities hold also for every section $g=w(\cdot,z)$
and every mean of two such sections, with a suitable $\gamma$.
\end{lemma}

Indeed the last assertion follows from the first by
Lemma~\ref{lem:mixture}. The measure $R(t)\dif\eta_z(t)$ has
mass at most one. Assign the remaining mass to $g=0$ and
average the choices of $\gamma$. The operator on the left is
concave in $\gamma$ since its quadratic coefficient is $\Pi-1$.
One may take the measures measurably in $z$. For instance the
pushforward under $t\mapsto e^{-t}$ is unique and weakly
continuous on $[0,1]$, by the moment formula for all nonnegative
integer powers and polynomial approximation.

Here are the consequences for the equation on the whole plane.
We include solutions with small exponential growth for use in
the bounded domain.
\begin{proposition}\label{prop:twodata}
There is $\nu_0>0$ such that for any two bounded nonnegative
solutions $w_1,w_2$ in the present units, any solution of
\begin{equation}\label{eq:difference}
    -D_{zz}+A_g D=0,\qquad g=(w_1+w_2)/2,\qquad
                        |D(s,z)|\le C e^{\nu_0|z|}
\end{equation}
is determined by $\ip{D}{e},\ip{D_z}{e}$ at one value of $z$.
In particular $w$ itself is determined among bounded solutions
by $y_{6/5}$ and its derivative there.
\end{proposition}

\begin{proof}
All solutions in \eqref{eq:difference} have uniform exponential
decay in $|s|$ after division by $e^{\nu_0|z|}$. For example,
on each tail use the barrier
$C\cosh(\nu_0 z)e^{-|s|}$ in the region of large positive
potential. To justify comparison add
$\delta\cosh(2\nu_0 z)e^{|s|}$ and let $\delta\downarrow0$.
Local estimates give the derivative bounds with a smaller
normal exponent. The odd part in $s$ vanishes by
Proposition~\ref{prop:tracegap} applied to the mean form. Indeed
testing with the square of $e^{-2\nu_0\br{z}}$ times this part
would cost at most $4\nu_0^2$ times its weighted squared norm,
less than the uniform gap for $\nu_0$ small.

Take $D$ real, put $q=\ip{D}{e}$, $p=q'$ and $r=D-qe$.
With $k=k_c$ define
\[
       \Phi=\ip{r}{r_z}-\frac{p^2+k^2q^2}{2k},\qquad
       b=r+\tfrac12(q-p/k)e .
\]
Using $D_{zz}=A_g D$ and writing $a=\ip{A_g e}{e}$ gives
\begin{equation}\label{eq:cone}
 \begin{split}
 \Phi'-2\gamma\Phi
  ={}&\|r_z-\gamma r\|_2^2+
      \ip{(A_g-\gamma^2+(\gamma+k)^2\Pi)b}{b}\\
     &+\frac{2k\gamma-k^2-a}{4k^2}(p+kq)^2 .
 \end{split}
\end{equation}
In particular the mixed term involving $r$ and $q,p$ on both
sides is $(q-p/k)\ip{A_g e}{r}$. By Lemma~\ref{lem:ranksection} the right side controls
$\|r\|_2^2$, $(p-kq)^2$, $(p+kq)^2$ and
$\|r_z-\gamma r\|_2^2$, hence $\|D\|_2^2+\|D_z\|_2^2$.
For $\nu_0<1/20$ integrate after multiplication by
$\exp(-2\int_0^z\gamma)$ towards $+\infty$. The endpoint term
there is zero. Hence $\Phi\le0$, strictly unless $D$ vanishes
on a half-plane and so everywhere by unique continuation for the difference equation
with locally bounded potential \cite[pp.~235--236]{Ar}.
We repeat the argument with the $z$ direction reversed. If $p=q=0$
at a section, the two values of $\Phi$ there are opposite.
Thus $D=0$.
The assertion follows by applying this to differences of linear
solutions and then to $D=w_1-w_2$.
\end{proof}

At a wave the solutions of \eqref{eq:difference} with
$w_1=w_2$ are precisely the span of the derivative in $z$
and the derivative in stress at fixed $z$. Indeed the latter
has at most linear growth by differentiation of the period,
and they are independent by stress variation. At the lower
line state the corresponding space in the original units
is spanned by $\phi(s)\cos(k_* z),\phi(s)\sin(k_* z)$.
In neither case can a nonzero member tend to zero at one
end. In the wave case translation by one period adds a
constant multiple of the periodic derivative to the stress
derivative.

\subsection{Exhaustion by the family}
Reflection at any stationary point of $y_{6/5}$ gives a
solution with the same two data. Thus that point is a plane
of symmetry. To identify the solution it remains to show that
the stationary data we need occur on the known family.

\begin{proposition}\label{prop:exhaust}
Every positive bounded solution of \eqref{eq:W} on $\R^2$
is $w_0$, a translate of $Q$ or a translate of some $W^H$,
$0<H<H_*$.
\end{proposition}

\begin{proof}
We continue in the normalized variables and take $b=6/5$. At any minimum of $y_b$ we have
\begin{equation}\label{eq:minupper}
             y_b\le (B_b+\sqrt{B_b^2+4C_b})/2<1.54
\end{equation}
by \eqref{eq:avgdiff}. At the center of the pulse, on the other
hand, $y_b>1.64$. To verify this, $A\ge4/3$ by testing with
a positive supersolution whose negative logarithmic derivative
on the half-line is $\min(s/3,2/3)$. Indeed $V\ge1+s^2/9$
for $s\le2$ and $V\ge V(2)\ge1.8$ thereafter by
\eqref{eq:Vbounds}. For the crest $f$ of the rescaled pulse,
with $M=f(0)$, the zero stress identity gives
\[
  2\int f^2\le\tfrac32\ip{A f}{f}=\int f^3
                           \le\sqrt{2/3}\,M\int f^2 .
\]
The last bound follows by integrating
$f(\sqrt{2/3}\,s)^3\le M f(s)^2$, which holds by logarithmic
convexity in $s^2/2$. Hence $M\ge\sqrt6$, and
\eqref{eq:centralp} gives
\[
          y_b(0)\ge\frac{M}{\sqrt{1+(M+\sqrt{M^2+4})/(4b)}}>1.64 .
\]
The last expression is increasing in $M$.

On the waves the values at the trough vary continuously from
zero to the line value, and those at the crest join the line
value to the central pulse value, by Theorem~\ref{thm:cellglobal}
and its proof. Thus all values required by \eqref{eq:minupper}
occur with zero derivative. By Proposition~\ref{prop:twodata}
this identifies every solution attaining its minimum of $y_b$.
In particular it identifies every periodic solution.

A nonperiodic solution has at most one stationary point of
$y_b$, since two reflections give a period. Hence $y_b$ has
limits at both ends. Every translated limit there has constant
average, so is a line state by Proposition~\ref{prop:twodata}
applied to all its translates. If one limit is the positive
line deficit, the nearby data already occur on the line and
small periodic waves. Indeed the two Cartesian first-harmonic
coefficients in Proposition~\ref{prop:wave} give a smooth map
to $(y_b,y_b')$ with invertible derivative at zero. This follows
by translation and the convergent expansion in the amplitude,
since the first mode has positive Gaussian integral and nonzero
frequency. The inverse function theorem and Proposition~\ref{prop:twodata}
would then imply periodicity. Otherwise the limits
are both zero, so the solution decays uniformly at infinity.
It is the pulse by exponential comparison and
Theorem~\ref{thm:cellglobal}.
\end{proof}

%% file: period.tex
\section{The least period and the Morse index}
\label{sec:period}
We know all waves at prescribed stress. To prove uniqueness
at prescribed period, it suffices to construct \emph{one} smooth
family over frequency from $k_*$ to zero. Its stress must cover
the whole interval of Theorem~\ref{thm:cellglobal}. Thus we need
quantitative estimates only near a family of trial functions.

\begin{theorem}\label{thm:monotone}
The least period is a real analytic diffeomorphism
\[
        L:(0,H_*)\longrightarrow (L_*,\infty),\qquad L'<0 .
\]
Consequently $k'(j)<0$ for $0\le j<j_{\max}$,
with a strictly negative upper bound on each compact subinterval.
\end{theorem}

In \cite[Proposition~6.3]{WY} a continuous selection at prescribed
period enters the analysis for the cubic equation. For the present
potential we construct the family by a contraction on whole
intervals of frequencies. Near the bifurcation we solve also for
the frequency, with the square of an amplitude as parameter.
A single compactly supported approximation suffices for all
large periods. We give the finite arithmetic for the estimates in
Appendix~\ref{app:period}.

\subsection{Inverse bounds and trial functions}
Use the original units of \eqref{eq:F}. Take Neumann conditions
on $s\ge0$, $0\le\alpha\le\pi$, with measure
$\dif s\dif\alpha/\pi$. We extend evenly in both variables.
Write
\[
 K=-\dd_\alpha^2,\qquad D_\lambda=A_++\lambda K,\qquad
                   \lambda=k^2 .
\]
Use the graph domain of Proposition~\ref{prop:wave}. Since
$v_0^3>5$ by the bound $d<1/10$ in Appendix~\ref{app:signs},
\begin{equation}\label{eq:resbounds}
 \|D_\lambda^{-1}\|_{2\to2},\ \
 \|\lambda K D_\lambda^{-1}\|_{2\to2}\le1,\qquad
 \|D_\lambda^{-1}\|_{2\to\infty}\le (1/2+1/k)^{1/2}.
\end{equation}
Indeed the half-line inverse on cosine $j$ is dominated by the
Neumann inverse with constant potential $1+\lambda j^2$, by
comparison. For $b=\sqrt{1+\lambda j^2}$ the latter kernel
$(e^{-b|s-x|}+e^{-b(s+x)})/(2b)$ has squared $L^2(\dif x)$ norm
at most $1/(2b^3)$. Summing with the squared sup norms of the
normalized cosines gives the bound since
$\sum_{j\ge1}(1+k^2 j^2)^{-3/2}\le 1/k$.

We need two sets of bounds. In the first, even and odd refer to
the \emph{indices} of the cosines. All decimals in the bounds are
rational numbers.

\begin{lemma}\label{lem:trials}
For $0\le t\le .2$ there are polynomial families $X,Y,\lambda$
of degree at most six in $t$, with $X,Y$ in the graph domain
and supported in $0\le s\le9$. The cosine indices of $X$ are
even and those of $Y$ odd. At $t=0$, $X_0=X(0)$ is independent
of $\alpha$ and $G=Y(0)$ has only the first harmonic. With
primes here denoting $t$ derivatives,
\begin{equation}\label{eq:smalltrials}
 \begin{gathered}
 2.62<\lambda<2.75,\quad \lambda(0)>2.73,\quad
 |\lambda-\lambda(0)|<.13,\quad -1<\lambda'<-.5,\\
 \lambda(.193)>2.6249,\qquad \lambda(.195)<2.6239,\\
 \|X_0\|_2>2,\qquad .99<\|G\|_2<1.01,\qquad
 \|X-X_0\|_\infty<.13,\\
 \|X\|_\infty<3.4,\quad\|Y\|_\infty<1.81,\quad
 \|KX\|_2<.08,\quad\|KY-G\|_2<.02,\\
 \max\{\|X'\|_\infty,\|Y'\|_\infty,\|KX'\|_2,\|KY'\|_2\}<1 .
 \end{gathered}
\end{equation}
In the maximum of the component $L^2$ norms the pair
\begin{equation}\label{eq:trialR}
 R=(D_\lambda X-X^2-tY^2,\ D_\lambda Y-2XY)
\end{equation}
satisfies $\|R\|<10^{-6}$ and $\|R'\|<10^{-4}$. The first
two Neumann levels of $A_+-2X_0$ on the half-line exceed
$-2.8$ and $3.4$, respectively.

On $[.32,1.62]$ there are 24 successive closed intervals in
decreasing order of $k$, with disjoint interiors. Each carries
a trial function $U$ in the graph domain, cubic in $k$, supported
in $0\le s\le9$. Take $\delta=.1,.2,.4,.6$ on the successive
groups of $4,4,4,12$ intervals. With $\lambda=k^2$,
\begin{equation}\label{eq:midtrials}
 \begin{gathered}
 \|U\|_\infty<5.5,\qquad \|U\|_2>1/2,\qquad
        r=\|D_\lambda U-U^2\|_2<\delta^2/400,\\
             \lambda_2(D_\lambda-2U)>\delta .
 \end{gathered}
\end{equation}
The jumps of the trials at shared endpoints are less than $.001$
in sup norm. At $k=1.62$ the sup distance to
$X(.194)+.44Y(.194)$ is less than $.005$. At $k=.32$ the
trial vanishes at $\alpha=\pi$.
\end{lemma}

\subsection{The graph from the line state to frequency zero}
We first solve the two equations in \eqref{eq:trialR} with
corrections $u,v,\sigma$ to $X,Y,\lambda$. The corrections
$u,v$ have the same parities as $X,Y$, with $v\perp G$.
This last condition fixes the amplitude. Use the norm
\[
     N=\max\{\|D_\lambda u\|_2,\|D_\lambda v\|_2,|\sigma|\}
\]
at the trial value of $\lambda$. We check that the inverse of the
derivative at the trial has norm at most $20$ into this norm.

Put $P=D_\lambda-2X$ and $e=G/\|G\|_2$. At $t=0$ the second
residual in \eqref{eq:trialR} gives
$\|(A_+-2X_0+\lambda(0))e\|_2<10^{-6}/.99$. By the two
level bounds of Lemma~\ref{lem:trials} the first normal level
is less than $-2.7$ and $e$ is within $10^{-6}$ of a normalized
first normal eigenfunction times the normalized first cosine,
with the appropriate sign. Indeed the other levels after the
shift exceed $6$. It follows that
\[
 \|Pu\|_2\ge2.4\|u\|_2,\qquad
 \ip{Pv}{v}\ge5.5\|v\|_2^2,\qquad \|Pe\|_2<.4 .
\]
For the first estimate the unperturbed absolute gap on index
zero exceeds $2.7$ and on indices at least two it exceeds
$4(2.62)-2.8$. The perturbation costs at most $.26$.
For the second, the squared projection onto the first product
mode is at most $10^{-12}\|v\|_2^2$, and on its odd-index
complement the lower bound before perturbation is
$3.4+2.62$. The last estimate follows directly from
\eqref{eq:smalltrials} and the residual at zero.

The derivative in the three unknowns is
\begin{equation}\label{eq:triallin}
 \mathcal L(u,v,\sigma)
    =(Pu-2tYv+\sigma KX,\ Pv-2Yu+\sigma KY).
\end{equation}
It has Fredholm index zero. Indeed the two diagonal elliptic
operators have compact resolvent, the lower-order terms are
compact from the graph domain and the constraint and scalar
unknown cancel in the index. If both
output norms are at most one, then
$U_1=\|u\|_2$, $U_2=\|v\|_2$, $Z=|\sigma|$ satisfy
\[
 \begin{aligned}
 2.4 U_1&\le1+.73 U_2+.08 Z,\\
 5.5 U_2&\le1+3.62 U_1+.02 Z,\\
 Z&\le1.04(1+3.62 U_1+.4 U_2).
 \end{aligned}
\]
For the last two inequalities pair the second component with
$v$ and $e$, using $\ip{KY}{e}>.97$. The vector
$(1,1,5.5)$ strictly reverses all three inequalities.
If $\max\{U_1,U_2,Z/5.5\}>1$, the inequality at a maximizing
component fails by comparison with this vector. Therefore
$U_1,U_2\le1$ and $Z\le5.5$.
Returning to \eqref{eq:triallin} gives $N\le20$. This proves
invertibility and the asserted inverse bound.

The remaining terms are
\[
       \mathcal B=(-u^2-tv^2+\sigma Ku,\ -2uv+\sigma Kv).
\]
By \eqref{eq:resbounds} the symmetric bilinear map defining
$\mathcal B$ has norm at most $3$, since $(1/2+1/k)^{1/2}<1.1$
and $\|K D_\lambda^{-1}\|\le 1/2.62$.
Thus $-\mathcal L^{-1}(R+\mathcal B)$ is a contraction into
$N\le4\cdot10^{-5}$. The derivative in the unknowns of the
corrected equations has inverse norm at most $21$. At fixed
corrections, \eqref{eq:smalltrials} gives
$\|\mathcal L'(u,v,\sigma)\|\le10N$ and
$\|\dd_t\mathcal B\|\le3N^2$. Implicit differentiation therefore
bounds the norm of the derivative of the corrections by
\[
            21(10^{-4}+10N+3N^2)<.02 .
\]
In particular $\lambda+\sigma$ is strictly decreasing.

At zero the contraction preserves the subspace of indices zero
and one in the respective components. Indeed \eqref{eq:triallin}
is triangular there in the two function variables and the other
harmonics solve homogeneous equations for data in that subspace.
Thus $X_0+u(0)=w_0$ by nonvanishing and Lemma~\ref{lem:line}.
Since $G+v(0)\ne0$, $\lambda(0)+\sigma(0)=a_*$ by
\eqref{eq:gap}. For $t>0$ we have a solution
\[
       F=X+u+\sqrt t\,(Y+v),\qquad k=\sqrt{\lambda+\sigma}
\]
of \eqref{eq:F}. Its first harmonic is nonzero since
$\|Y-G\|_2\le\|KY-G\|_2<.02$ and $v\perp G$.
It is smooth in $k$ for $t>0$ and reaches $k=1.62$ at
$.193<t<.195$ by \eqref{eq:smalltrials}.

\head{The other frequencies}
We extend the trial at $.32$ to $0<k<.32$ by retaining its
values in the physical coordinate $z=\alpha/k$ up to
$l_0=\pi/.32$ and setting it to zero for $l_0\le z\le\pi/k$.
Both $U$ and $\dd_z U$ vanish at the join. Use measure
$\dif s\dif z/l_0$ in this case. All bounds in \eqref{eq:midtrials}
continue to hold with $\delta=.6$, by a Neumann cut at $l_0$
for the second level. On the added strip the operator is bounded
below by $v_0$. The last constant in \eqref{eq:resbounds} becomes
$\sqrt{(k/2+1)/.32}$ by the change of measure. It is therefore
less than $2$ throughout this construction, including the
intervals of \eqref{eq:midtrials} in their original measure.

Write $\bar P=D_\lambda-2U$ and $R_0=D_\lambda U-U^2$.
Since
\[
  \ip{\bar P U}{U}=2\ip{R_0}{U}-\ip{D_\lambda U}{U}
                  \le 2r\|U\|_2-v_0\|U\|_2^2<-\delta\|U\|_2^2,
\]
the absolute gap is at least $\delta$ by \eqref{eq:midtrials}.
In the ball $\|\bar P b\|_2\le2r$,
\[
 \|b\|_2\le2r/\delta,\qquad
 \|b\|_\infty\le2\|D_\lambda b\|_2
              \le4r(1+11/\delta)<\delta/8 .
\]
Hence $b\mapsto\bar P^{-1}(-R_0+b^2)$ maps the ball into itself
with Lipschitz constant at most $1/4$ in the indicated norm.
The solution $F=U+b$ has absolute linearized gap at least
$3\delta/4$ in our Neumann space. It varies smoothly with $k$
by local inversion. Indeed in the fixed angle even the extended
trial is continuous in the graph norm by continuity of dilation
in $H^2$ on its zero extension. The fixed points are continuous
by the contraction, using locally equivalent norms.

\head{Joining and identifying the solutions}
Two different solutions at the same $k$ must have sup distance
at least the absolute linearized gap at either one. This follows
by applying the operator there to the difference, obtaining its
square. At shared endpoints the distance is at most
$.001+(\delta_1+\delta_2)/8<3\max(\delta_1,\delta_2)/4$.
At $1.62$ the small-amplitude family differs in sup norm from
$X(.194)+.44Y(.194)$ by less than $.006$. Indeed
$|\sqrt t-.44|<.002$, $|t-.194|<.001$, and the corrections
contribute less than $.00007$. The distance to the corrected
trial on the first interval is thus less than
$.006+.005+.1/8<.075$. The solutions agree at each join,
and local inversion there gives a smooth family on $(0,k_*)$.

It cannot become constant in angle since $0,w_0$ persist at
every frequency and the even linearization is invertible on
the portion constructed using \eqref{eq:midtrials}. Positivity
follows from \eqref{eq:F} with right side $F^2$ for $D_\lambda$.
Near $k_*$ the solutions are waves by \eqref{eq:small}, up to
translation by $\pi$ in angle. This persists throughout. In fact
the angular derivative stays a nonzero Dirichlet eigenfunction
at level zero on $0<\alpha<\pi$, and this level stays first by
continuity and simplicity of the first level. In particular
$2\pi/k$ is always the least period.

\begin{proof}[Proof of Theorem~\ref{thm:monotone}]
Let $H(k)$ be the stress of the graph just constructed. It is
smooth, using the average as in \eqref{eq:Eperiod}. We have
$H(k)\to H_*$ as $k\uparrow k_*$ and $H(k)\to0$ as
$k\downarrow0$ by the long-period limit in
Theorem~\ref{thm:cellglobal}. Since
\[
      L(H(k))=2\pi/k,\qquad L'(H(k))H'(k)=-2\pi/k^2 ,
\]
$L'$ never vanishes on $(0,H_*)$. Its endpoint sign proves
the assertion. By \eqref{eq:jH},
\begin{equation}\label{eq:twistsign}
 k'(j)=4\pi^2L'(H)/L(H)^3<0\quad(0<j<j_{\max}),\qquad
 k'(0)=-g/a_*<0
\end{equation}
where the last identity follows from Proposition~\ref{prop:wave}.
\end{proof}

%% file: indices.tex
\subsection{The spectrum on a period and its repetitions}
The strict derivative excludes an additional periodic kernel.
For nonperiodic boundary conditions we use the two trace
constraints in \eqref{eq:traces}. At twist $\beta$ we impose
the same multiplier $e^{2\pi\ii\beta}$ on the function and its
$z$ derivative across a least period. The form domain imposes
only the value condition.

\begin{proposition}\label{thm:alltwists}
For the linearization at a wave the index and nullity are
$(1,1)$ at zero twist and $(2,0)$ at every nonzero twist
modulo $\Z$. The periodic kernel is generated by $W_z$.
The pulse linearization on the plane has index one.
\end{proposition}

\begin{proof}
In the periodic problem the odd-in-$z$ space has first
eigenvalue zero, simple by the sign of $W_z$ on a half-period.
In the even space let $P$ be the derivative of $\mathcal R$
in $F$ at fixed $L$. By Proposition~\ref{prop:stress} all
solutions of
\[
              P b+d\,\mathcal R_L=0
\]
are multiples of $(b,d)=(\dd_H F,L'(H))$. Indeed imposing
also the derivative of $\mathcal E_L$ specifies the pair
uniquely, and the displayed tangent has stress derivative one.
Since $L'(H)\ne0$, the even kernel at fixed period is trivial.
The even index therefore stays equal to one by
Proposition~\ref{prop:wave} and continuity in the fixed angle.

At a nonzero twist, the restrictions of $W_z$ to the two
half-periods, each extended by zero, span a two-dimensional
space on which the form vanishes. No nonzero vector of this
space belongs to the operator kernel. Matching derivatives at
the trough requires the two coefficients to agree, and matching
at the crest requires their ratio to be the twist multiplier.
These conditions use the strict boundary derivatives on the cuts.
Projection onto the strictly negative eigenspace must be injective
on the two-dimensional space, since a vector of zero form with
zero negative projection belongs to the operator kernel.
Conversely, imposing \eqref{eq:traces} at the two cuts gives
a nonnegative form by Lemma~\ref{lem:trace} applied on both
halves. Equality is possible only in the same two-dimensional
space. A nonpositive spectral subspace of dimension three
would contain a nonzero vector satisfying both constraints,
hence a kernel vector in that space, a contradiction.

At the pulse we have a negative direction by testing with $Q$.
Two negative directions would give two compactly supported
negative directions by approximation in the form norm. By
\eqref{eq:pulserate} these would persist on sufficiently long
periods, contradicting the periodic index just proved.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:planar}]
Lemma~\ref{lem:reduce}, Theorem~\ref{thm:cellglobal} and
Proposition~\ref{prop:exhaust} give the list and the symmetries.
Theorem~\ref{thm:monotone} identifies exactly one wave per least
period $L>L_*$. Proposition~\ref{prop:stress} gives the pulse kernel.
A wave on $\T_T$ has $T=nL$. The discrete Fourier transform
on its $n$ copies gives the twists $j/n$, $0\le j<n$.
Conjugate twists together contribute their full real multiplicity,
so Proposition~\ref{thm:alltwists} gives index $1+2(n-1)$
and nullity one.
\end{proof}

For comparison, $V_+$ has strictly positive linearization.
At $V_-$ on $\R\times\T_T$ the entire nonpositive spectrum
comes from $-a_*+(2\pi j/T)^2$, $j\in\Z$, by \eqref{eq:gap}.
In particular $T=nL_*$ gives two zero modes at $V_-$ and
no wave of least period $T/n$. On the plane the negative
form index at $V_-$ or a periodic wave is infinite. Cutting
off a negative periodic test on successively more periods
gives a negative compactly supported test after normal truncation,
and disjoint translates give arbitrarily many directions.
The tangential translation mode of a wave is periodic and
does not belong to $L^2(\R^2)$.

%% file: longperiod.tex
\subsection{The approach to the pulse}
The second level at a nonzero twist approaches zero as the
period tends to infinity. We compute its leading term, retaining
the dependence on the twist even when the multiplier tends to one.
This will also give the derivative of the frequency at the pulse end.
In the finite-dimensional setting of periodic traveling waves,
Sandstede and Scheel \cite[Theorem~2.1, (19)]{SS} express the
small spectral equation by end pairings. Here we use the Green
kernel of the equation on normal sections.

Let $\mu^2=\lambda_1(A_+)$ with positive unit eigenfunction
$\varphi$ and set
\begin{equation}\label{eq:tailconst}
 M_z=\int_{\R^2} Q_z^2,\qquad
 C_W=\frac1{2\mu}\int_{-l}^l e^{\mu t}
                   \ip{W(\cdot,t)^2}{\varphi}\dif t ,
\end{equation}
where $W$ is a centered wave with $l=L/2$, or $W=Q$ with
$l=\infty$. In particular $C_Q>0$.

\begin{proposition}\label{prop:longperiod}
As $L\to\infty$, the second level on a least period with twist
$\beta\notin\Z$ satisfies, uniformly in $\beta$,
\begin{equation}\label{eq:band}
 \lambda_2(\beta)=-\frac{2\mu^3 C_Q^2}{M_z}
       |1-e^{2\pi\ii\beta}|^2 e^{-\mu L}(1+o(1)).
\end{equation}
As $H\downarrow0$, writing $d_j=j_{\max}-j$, we have
\begin{equation}\label{eq:Hexp}
 \begin{gathered}
 H\sim 2\mu^2 C_Q^2 e^{-\mu L},\qquad
 H L'(H)\longrightarrow-1/\mu,\qquad d_j\sim HL/(2\pi),\\
 k(j)\sim\frac{2\pi\mu}{\log(1/d_j)},\qquad
 k'(j)\sim-\frac{2\pi\mu}{d_j\log^2(1/d_j)} .
 \end{gathered}
\end{equation}
In particular $k'(j)\le-c<0$ on $[0,j_{\max})$.
\end{proposition}

\begin{proof}
We estimate the tails of the wave, compare the twisted mode
with its translation derivative and compute their traces at the
trough. The curvature at zero twist then gives $L'(H)$.

\step{1}{Normal and tangential decay}
Put $F_0=W^2$. For any $0<\nu<\mu$, testing
$(-\dd_z^2+A_+)W=F_0$ with $e^{2\nu |z|}W$ gives a uniform
weighted form bound on a centered period, using periodic distance
to its crest, or on the plane for $Q$. We first truncate the
weight. Its cost is at most $\nu^2$, whereas $A_+\ge\mu^2$
and $W$ is uniformly small outside a fixed tangential interval
by Step~2 in the proof of Theorem~\ref{thm:cellglobal}. On that interval
Lemma~\ref{lem:reduce} bounds the normal tails. Combining the
two weights by H\"older's inequality, then applying local elliptic
estimates at a slightly smaller tangential exponent, gives the
bounds with derivatives. The remaining normal weight absorbs
polynomial factors in $\br{s}$. In particular for some $c>0$
with $\lambda_2(A_+)>(\mu+2c)^2$ we have
\begin{equation}\label{eq:Fweight}
 \|\dd_z^j F_0(\cdot,z)\|_{L^2_s}\le C_j e^{-(\mu+2c)|z|}
                       \qquad (|z|\le l,\ j\ge0),
\end{equation}
also after fixed powers of $A_+$. Thus $C_W\to C_Q<\infty$.

Let $d_-,d_+$ be the distances to the preceding and following
crests, one infinite for a pulse, and $d=\min(d_-,d_+)$.
As $d\to\infty$ we obtain in $L^2_s$
\begin{equation}\label{eq:tails}
 \dd_z^j W=C_W\big((-\mu)^j e^{-\mu d_-}
                     +\mu^j e^{-\mu d_+}\big)\varphi
                         +O(e^{-(\mu+c)d}) .
\end{equation}
Indeed on the line the Green kernel of $-\dd_z^2+A_+$ is
$e^{-|z|\sqrt{A_+}}/(2\sqrt{A_+})$. Convolve it with
$\dd_z^j F_0$, extended periodically for a wave. The bounded
homogeneous solution in each spectral mode is zero.
On $\varphi^\perp$ we get the stated error by \eqref{eq:Fweight}
and summation over periods. For the first mode integrate on the
periods centered at the two nearest crests, using the sign of
the distance from each crest to the evaluation point. Extending
that sign through the point costs $O(e^{-(\mu+c)d})$ by
\eqref{eq:Fweight}. Integration by parts gives the factors
$(\mp\mu)^j$, with endpoint terms of the same error order.
The other periods give geometric tails. The proof applies on
the line for a pulse with just one crest.

\step{2}{Projection at a nonzero twist}
There is one simple level tending to zero uniformly in the twist,
with all other levels separated from zero. Indeed off a fixed
rectangle $2V_+-2W\ge v_0/2$ for large $L$. A Neumann cut
there bounds the number of levels below $v_0/4$ uniformly.
For modes below this threshold the weighted test in Step~1
with small exponent gives uniform exponential tails in both
variables, since the weights preserve the twist. Local compactness
therefore gives orthonormal limits of orthonormal modes. Conversely
compactly supported approximations to the pulse eigenfunctions
give upper bounds by min--max. The pulse has index and nullity
one, so the small level is the second. Its normalized mode
also satisfies the tangential weighted estimate of Step~1
for each $\nu<\mu$ and all sufficiently large $L$.

Write $\theta=2\pi\beta$ modulo $2\pi$, $|\theta|\le\pi$.
Multiply $W_z$ by $e^{\ii\theta b_l(z)}$ with $b_l$ smooth,
zero up to $l-1$ and one near $l$, with bounded derivatives.
This twisted test has squared norm tending to $M_z$ and residual
of norm $O(|\theta|e^{-c_0 L})$ at zero for some $c_0>0$.
Let $v$ be its projection onto the small eigenspace. By the gap,
and since removing the factor costs $O(|\theta|e^{-c_0 L})$,
\[
 |\lambda_2(\beta)|+\|v-W_z\|_2\le C|\theta|e^{-c_0L}.
\]
Thus
\begin{equation}\label{eq:vsource}
 (-\dd_z^2+A_+)v=\dd_z F_0+R,\qquad
 \int_{-l}^l e^{\mu|z|}\|R(\cdot,z)\|_2\dif z=o(|\theta|).
\end{equation}
Indeed $R=2W(v-W_z)+\lambda_2(\beta)v$. Use Cauchy--Schwarz
and the weighted estimates with $\nu<\mu$ so close to $\mu$
that $\sqrt L e^{(\mu-\nu)l-c_0 L}=o(1)$.

\step{3}{The traces}
The twisted Green kernel is
\[
 G_\theta(z,t)=\sum_{m\in\Z} e^{\ii m\theta}
             \frac{e^{-\sqrt{A_+}|z-t-mL|}}{2\sqrt{A_+}} .
\]
At $z=l$ its norm is at most $Ce^{-\mu(l-|t|)}$, so the
contribution of $R$ is $o(|\theta|e^{-\mu l})$.
For $\dd_t F_0$ pair $m=-r$ with $m=1+r$, $r\ge0$,
changing $t$ to $-t$ in the latter. Since $F_0$ is even,
the common distance is $l-t+rL$ and the multiplier is
$e^{-\ii r\theta}-e^{\ii(1+r)\theta}$, of modulus at most
$(1+2r)|1-e^{\ii\theta}|$. Thus the terms with $r\ge1$
are exponentially smaller, as is the contribution on
$\varphi^\perp$ by \eqref{eq:Fweight}. In the first mode the
integral with $r=0$, before the multiplier and $e^{-\mu l}$,
tends to $-\mu C_Q$ by integration by parts. With
\eqref{eq:tails} this gives
\[
 e^{\mu l}v(l)=(1-e^{\ii\theta})(-\mu C_Q\varphi+o(1)),\qquad
 e^{\mu l}W_{zz}(l)=2\mu^2 C_Q\varphi+o(1).
\]
Green's identity and $W_z(\pm l)=0$ give
\[
 \lambda_2(\beta)\int v W_z\dif s\dif z
   =(1-e^{-\ii\theta})\int v(s,l)W_{zz}(s,l)\dif s .
\]
The integral on the left tends to $M_z$. This proves \eqref{eq:band}.

\step{4}{Curvature at zero twist}
By \eqref{eq:stress} at the trough and $A_+W=W_{zz}+W^2$,
\[
 H=\tfrac12\ip{W(l)}{W_{zz}(l)}+\tfrac16\int W(s,l)^3\dif s
                 \sim 2\mu^2 C_Q^2e^{-\mu L}
\]
by \eqref{eq:tails} and uniform decay. For fixed $L$ use periodic
gauge in angle. The twisted operator is
$P-2\ii\beta k^2\pa+k^2\beta^2$, where $P$ is the periodic
linearization. The simple eigenpair at zero is analytic by
resolvent expansion on a small circle. Conjugation gives an even
eigenvalue. Since $P\dd_k F=2k\pa^2 F$, the eigenvector starts
with $\pa F+\ii\beta k\dd_k F$. Projecting at order two gives
\[
 \lim_{\beta\to0}\frac{\lambda_2(\beta)}{\beta^2}
  =k^2+2k^3\frac{\ip{\pa\dd_k F}{\pa F}}{\|\pa F\|_2^2}
  =\frac{k^2\,(\dif j/\dif k)}{\|\pa F\|_2^2}
  =\frac{(2\pi)^2}{L'(H)\int_{\R\times(0,L)} W_z^2},
\]
using \eqref{eq:globalflux} and \eqref{eq:twistsign}.
The last integral tends to $M_z$. The uniform relative error
in \eqref{eq:band} allows passage to this limit and gives
$H L'(H)\to-1/\mu$. Integrating \eqref{eq:jH} with
$L(H)=\mu^{-1}\log(1/H)+O(1)$ gives $d_j\sim HL/(2\pi)$.
Now $k=2\pi/L$ and \eqref{eq:twistsign} give the last two
equivalences of \eqref{eq:Hexp} and the uniform bound.
\end{proof}

%% file: reference.tex
\section{The scale of a Neumann layer}\label{sec:reference}
The classification applies to limits at distance $O(h)$
from the crossing, provided $u-m=O(h)$. We now prove this
size estimate in a fixed uniform neighborhood of $m$. The
first step is to subtract an exact upper solution, so the
deficit equation has no additive error. We include the
boundary correction since there is no compatibility assumption
on $\dd_\nu m$. Compare \cite[Section~3 and Theorem~5.1]{slow}
and, for radial data, \cite[Section~3]{ball}.

\subsection{An exact positive potential}
For a function $u$ put $B=(u-p)/h$. Its equation and the profiles
at slope $\kappa$ are
\begin{equation}\label{eq:Bpde}
 -h^2\Delta B+B^2=q^2/h^2+h\Delta p,\qquad
 \dd_\nu B=-\dd_\nu p/h,\qquad
 B_0^\pm(y,s)=\kappa^{2/3}V_\pm(\kappa^{1/3}s).
\end{equation}
We take $s=r/h$ in a tube, with $r>0$ towards $q>0$.

\begin{proposition}\label{prop:reference}
For small $h$ there is a solution $u^+=p+h B_h$ such that
\begin{equation}\label{eq:Bplus}
 c(1+|q|/h)\le B_h\le C(1+|q|/h),\qquad
 \|u^+-m\|_\infty\le Ch .
\end{equation}
Locally in $(y,s)$, $B_h(y,hs)\to B_0^+(y,s)$, with the expansion
in Lemma~\ref{lem:Bjets} below. In a fixed tube $u^+$ satisfies
\eqref{eq:class} at $\theta=1$ for every fixed $M$.
\end{proposition}

\begin{proof}
We construct a composite approximation, then correct the residual
and control the derivatives in the tube.

\step{1}{The two length scales}
Let $\chi$ be supported in the tube and equal to one on a smaller
tube. In a disjoint collar of $\dd\Omega$ let $\rho$ be the
inward distance to the boundary.
Use a cutoff $\chi_\partial(\rho)$ equal to one near zero.
Extend $\gamma=\sqrt{2|q|}$ and $\dd_\nu m$ from the boundary along
its normals. Set
\begin{equation}\label{eq:Bapp}
 B_{\rm a}=\frac{|q|}{h}
 +\chi\big(B_0^+(y,r/h)-\kappa |r|/h\big)
 -\sqrt h\,\chi_\partial\frac{\dd_\nu m}{\gamma}
                       e^{-\gamma\rho/h^{3/2}} .
\end{equation}
Although
$|q|$ has a corner, $|q|-\kappa|r|$ is $C^{1,1}$ in the tube.
Hence the residual $R$ in \eqref{eq:Bpde}, with the right side
subtracted, has no surface measure. In the tube,
$|q|/h-\kappa |s|=O(hs^2)$. Its product with
$B_0^+-\kappa |s|$ is $O(h)$, and the curvature term is
$O(h)\dd_s B_0^+$. The normal equation cancels the leading terms.
In the collar, $-h^2\dd_\rho^2+\gamma^2/h$ annihilates the exponential
term before cutoff. The change of $2|q|$ from its trace is $O(\rho)$,
and its contribution is $O(h)$, as are the curvature term and the
square of the correction. Differentiating the exponent introduces
only powers of $\rho/h^{3/2}$ times the exponential. Thus the
boundary condition is exact and
\begin{equation}\label{eq:residualB}
 \|R\|_\infty\le Ch .
\end{equation}

\step{2}{Uniform inversion}
Since $B_{\rm a}\ge c(1+|q|/h)$, the operator
$P_{\rm a}=-h^2\Delta+2B_{\rm a}$ with homogeneous Neumann
data has a bounded inverse in the sup norm, uniformly by the
maximum principle and elliptic solvability.
The map $E\mapsto-P_{\rm a}^{-1}(R+E^2)$ is a contraction on a
sup ball of radius $C_1h$ for large fixed $C_1$. The exact solution
$B=B_{\rm a}+E$ is smooth, the inverse bound persists, and the
implicit function theorem gives smooth dependence for $h>0$.

\step{3}{Tangential derivatives}
Scaled interior estimates control all fixed
derivatives on $|s|\le C_0+1$. On each side away from $s=0$
the function $Z=B_h-|q|/h$ solves
\[
 -h^2\Delta Z+2(|q|/h)Z+Z^2=h\Delta m .
\]
It is bounded. On applying a Cartesian derivative of order $j$
scaled by $h^j$, the potential on the left becomes $2B_h$.
The right side is bounded if lower scaled derivatives are bounded,
since $h^i\nabla^i(|q|/h)=O(1)$ there for $i\ge1$. On an outer
edge of the tube, scaled estimates first give polynomial bounds
in $h^{-1}$ by the equation. A multiple of $1+h^{-C}e^{-c d/h}$,
where $d$ is distance from that edge inside the tube, bounds the
differentiated solution by comparison. Shrinking the tube at each
step proves uniform bounds on any fixed smaller tube. Restricting to
tangential derivatives at fixed $r$ proves \eqref{eq:class}.
\end{proof}

The phase construction will use Taylor coefficients of the upper
potential on the scale $r=hs$. We specify a remainder estimate that
also allows differentiation of the resulting wave.

\begin{lemma}\label{lem:Bjets}
There are smooth $B_i(y,s)$, $i\ge0$, with $B_0=B_0^+$,
of at most polynomial growth with each fixed derivative, such that
for every $l\ge0$ and $b>0$,
\begin{equation}\label{eq:Bjet}
 \sup_{|s|\le h^{-1/2}}e^{-b|s|}
 \left|B_h(y,hs)-\sum_{i=0}^l h^i B_i(y,s)\right|\le C_{l,b}h^{l+1}.
\end{equation}
The same estimate holds for any fixed derivatives in $s,y$.
\end{lemma}

\begin{proof}
In normal coordinates $\Delta=\dd_r^2+H(y,r)\dd_r+\Delta_{g_r}$,
where $g_r$ is the induced metric and $H$ the logarithmic derivative
of its volume density. Expanding \eqref{eq:Bpde} at fixed $s$
determines $B_i$ recursively by
$(-\dd_s^2+2B_0)B_i=f_i$. The source is smooth and
$O(\br{s}^{i+2})$, since $q(y,r)^2$ starts in degree two and
the product of the lower coefficients has this bound.
For a source $O(\br{s}^a)$, $a\ge1$, solve on finite intervals
with zero end values. A large multiple of
$C_a+\br{s}^{a-1}$ is a supersolution for both signs, with $C_a$
chosen on a compact interval. Exhaustion and tail comparison give the
unique polynomially bounded solution. In particular $B_i=O(\br{s}^{i+1})$.
The same bounds for $y$ derivatives follow from difference quotients
and the differentiated equations. The $s$ derivatives have polynomial
bounds by the equations. In the induction for $f_i$, normal
derivatives of a lower $B_j$ enter multiplied by at least one power
of $h$ and $\dd_s B_j=O(\br{s}^{j+2})$ by interior estimates.

On $|s|\le 2h^{-1/2}$ the partial sum of order $l$ is positive
and comparable to $\br{s}$, and its residual is bounded by
$C h^{l+1}\br{s}^{C_l}$. The equation for the difference has
potential equal to the sum of the two positive functions.
A multiple of
\[
 h^{l+1}(C+\br{s}^{C_l})+
 h^{-C_l-2}\sum_{\pm} e^{-c(2h^{-1/2}\pm s)}
\]
dominates both signs there for $C$ large and $c$ small. This proves
\eqref{eq:Bjet}. Local estimates on balls in $(s,y/h)$ give the
same assertion for scaled derivatives, increasing the polynomial
weight before applying the exponential. To remove the factors $h$
from $y$ derivatives, first use $l$ increased by the number of
such derivatives, then discard the extra smooth coefficients.
\end{proof}

\subsection{Localization of the deficit}
Write $P_h^+=-h^2\Delta+2B_h$. By subtracting from the upper state
we get an exact equivalence, including the Neumann condition,
\begin{equation}\label{eq:trueW}
 P_h^+w=w^2,\qquad \dd_\nu w=0,\qquad
 P_h(w)=P_h^+-2w .
\end{equation}
Here $P_h(w)$ is the scaled linearization of \eqref{eq:pde}.
In particular $w\ge0$ by positivity of $(P_h^+)^{-1}$. Every nonzero
solution is strictly positive and
$\ip{P_h(w)w}{w}=-\int_\Omega w^3<0$. This also proves uniqueness
of the semistable state.

\begin{lemma}\label{lem:box}
Suppose $\|w\|_\infty\le B$ in \eqref{eq:trueW}. There are constants
$c,C>0$ depending on $B$ and the fixed data such that
\begin{equation}\label{eq:tail}
 w(x)\le C e^{-c\,\dist(x,\Sigma)/h} .
\end{equation}
The corresponding $u$ satisfies \eqref{eq:class} with $\theta=1$
and every fixed $M$, on enlarging the bound there. Every nonzero $w$
satisfies $\|w\|_\infty\ge c_0>0$, with $c_0$ independent of $B$.
Along any sequence with $h\to0$ and bounded deficits,
$\limsup\|w\|_\infty\le B_2\max_\Sigma\kappa^{2/3}$.
\end{lemma}

\begin{proof}
Beyond distance $C_0h$ from $\Sigma$ the potential $2B_h-w$ exceeds
one for large $C_0$. Smoothly truncate the distance to a positive
constant before exiting the tube, keeping it comparable to the
distance on the bounded domain. The exponential of $-c/h$ times this
function is a supersolution there for small $c$, with zero normal
derivative at the wall. Comparison gives \eqref{eq:tail}.
Interior estimates on balls of radius $h$ in a smaller tube cost
only polynomial factors in $\br{s}$ for any fixed scaled derivatives,
by \eqref{eq:Bpde} and \eqref{eq:trueW}. This and
Proposition~\ref{prop:reference} give \eqref{eq:class}.

At a maximum of a positive $w$ one has $2B_h\le w$, also at the
boundary by the Neumann condition. This gives $c_0$, and any maximum for a nonzero
bounded family lies at distance $O_B(h)$ from $\Sigma$.
Along a subsequence realizing the upper limit of the maxima,
take a limit $y_0$ of the nearest points. Scaling about those
points by the units of \eqref{eq:cell} gives a solution of
\eqref{eq:W} on $\R^2$ by local elliptic compactness and
Lemma~\ref{lem:Bjets}. Its maximum is the limiting maximum
divided by $\kappa(y_0)^{2/3}$. Proposition~\ref{prop:bound}
gives the assertion.
\end{proof}

The bounds in \eqref{eq:class} themselves imply a uniform
bound on $w$. Indeed, a positive maximum requires
$u-p\le-hB_h<0$, which excludes the exterior. In the tube
we use \eqref{eq:Bplus} and the bound with $j=0$.

%% file: automatic.tex
\subsection{Exclusion of intermediate amplitudes}
We next remove the assumed bound on the scaled deficit. If a
solution leaves a sufficiently large fixed bound in the scaled
variable, it must differ from $m$ by order one away from $\Sigma$.

\begin{theorem}\label{thm:automatic}
Let $B>B_2\max_\Sigma\kappa^{2/3}$.
There exist $c,C,h_0>0$ such that every solution of
\eqref{eq:pde} for $0<h<h_0$ satisfies either
$\|w\|_\infty<B$ or all of
\begin{equation}\label{eq:far}
 \begin{gathered}
 c\le \|u^+-u\|_\infty\le C,\qquad
 \dist(x_h,\Sigma)\ge c,\qquad u(x_h)\le p(x_h)-c,\\
 h\lambda_1(P_h(w))\le-c,\qquad
 \int_{\dist(x,\Sigma)\ge c}(u^+-u)^3\dif x
                                      \ge c h^3,
 \end{gathered}
\end{equation}
where $x_h$ is any point maximizing the deficit.
In particular, for some $\epsilon_0>0$, $\|u-m\|_\infty\le
\epsilon_0$ implies $\|w\|_\infty<B$ and \eqref{eq:class} at $\theta=1$ for every fixed $M$,
with a suitable constant. The same holds if $u\ge p$ off a
sufficiently small fixed tube. Along a sequence $h\to0$ it
also holds eventually if the first eigenvalue of the original
linearization has nonnegative lower limit.
\end{theorem}

\begin{proof}
We analyze the maximum and then a possible intermediate
distance from the interface. For the latter we use reflection
after a local inversion. For a related use of inversion to
obtain a cap for moving planes at a Dirichlet boundary see
Castro and Pardo \cite[Theorems~2.6--2.8]{CP}. Here the cap
is interior and we must account for nonzero data on its sides.

\step{1}{The maximum}
Take $h\to0$ and suppose $M_h=\max w\ge B$. Then $M_h\to\infty$.
Indeed along any bounded subsequence the argument at a maximum
in Lemma~\ref{lem:box} gives $\limsup M_h\le B_2\max\kappa^{2/3}$.
At $x_h$ use length $h/\sqrt{M_h}$ and divide $w$ by $M_h$.
The rescaled solutions $0<v\le1$ satisfy
\[
                   -\Delta v+(2B_h/M_h)v=v^2 .
\]
Here $2B_h(x_h)/M_h\le1$ and $B_h=|q|/h+O(1)$ by
\eqref{eq:Bapp} and its error estimate. Over any fixed rescaled
ball $2B_h/M_h$ varies by $O(M_h^{-1})$ since $q$ is Lipschitz.
Thus after extraction
the coefficient tends locally uniformly to a constant
$0\le a\le1$. We obtain a limit with value one at the origin
on the entire space, or on a half-space with Neumann data,
by local elliptic estimates including boundary flattening.
Reflect evenly in the latter case. The limit cannot have
$a=0$ by the proof of Proposition~\ref{prop:bound}.
In particular $hM_h$ stays bounded.

\step{2}{An outermost point}
Suppose $hM_h\to0$ along a subsequence. Define
\[
 D=\max\{\dist(x,\Sigma):w(x)\ge B_h(x)\}.
\]
This set contains $x_h$, and $D\to0$ by \eqref{eq:Bplus}.
Since $a>0$, $M_h\le C(1+D/h)$, so $D/h\to\infty$.
At a point $x_*$ realizing $D$ we have $w=B_h$ since the
distance increases in the outward normal direction there.

Use coordinates $x=x_*+DX$, $X=(X',t)$, with last direction
$e$ pointing away from the nearest point on $\Sigma$.
Thus $t$ increases toward the exterior of the distance tube,
on either side of $\Sigma$. Put
$W=(h/D)w$, $A=(h/D)B_h$ in these coordinates, and
$\epsilon=(h/D)^{3/2}$. On $|X'|\le2,\ |t|\le1/2$,
\begin{equation}\label{eq:capscale}
 -\epsilon^2\Delta W+2AW=W^2,\qquad 0<W\le C,\qquad
                   A\longrightarrow\kappa_*(1+t)\quad\text{in } C^1 ,
\end{equation}
where $\kappa_*$ is a limiting slope at the nearest points.
Indeed $\dist(x,\Sigma)/D=1+t+O(D)$ in $C^1$, so the limit
holds for $|q|/D$. The profile correction in \eqref{eq:Bapp}
and its scaled derivatives decay exponentially here. For the
error $E=O(h)$ in that construction, interior estimates on
balls of radius $h/\sqrt{1+D/h}$ give
$h|\nabla E|\le Ch\sqrt{1+D/h}=o(1)$ using \eqref{eq:residualB}.
This proves \eqref{eq:capscale}.

On compact subsets of the open box with $t>0$ we have
$W\le A$ eventually, by the definition of $D$. Hence $W$
tends to zero there together with its first derivatives.
In fact $2A-W$ is bounded below by a positive constant.
Comparison on small cubes with sums of exponentials decreasing
from the faces on scale $\epsilon$ gives exponential smallness,
then interior estimates give the derivative bound.

\step{3}{Reflection}
For a small fixed $\alpha>0$ set
\[
 \rho=(1+2\alpha t+\alpha^2|X|^2)^{-1},\qquad
 F(X)=\rho(X+\alpha e|X|^2),\qquad v=W\circ F .
\]
An inversion, translation by $\alpha e$ and a second inversion
give $F$. The map is conformal with length factor $\rho$, so
\[
 -\epsilon^2\Delta v+a_1v=b_1 v^2,\qquad
 a_1=2\rho^2(A\circ F),\qquad b_1=\rho^2.
\]
On $|X'|\le1,\ -3\alpha\le t\le\alpha$ we have
$a_1,\dd_t a_1\ge c_1>0$ and $\dd_t b_1<0$, by
\eqref{eq:capscale} and smallness of $\alpha$. Since
$F_2=t+\alpha|X'|^2+O(\alpha^2)$ there, $v$ tends to zero
in $C^1$ on a fixed neighborhood of the top and lateral
sides of the smaller box $|X'|\le1,\ -\alpha/4\le t\le\alpha$.

For $-\alpha/4\le\lambda<\alpha$ and $\lambda<t\le\alpha$
denote reflection to $2\lambda-t$ by a superscript $\lambda$.
Write $d=t-\lambda$ and $Z=v^\lambda-v+\eta d$ with a small
fixed $\eta>0$. Direct subtraction gives
\begin{align*}
 &\big(-\epsilon^2\Delta+a_1^\lambda
                  -b_1^\lambda(v^\lambda+v-\eta d)\big) Z\\
 &\qquad=(a_1-a_1^\lambda)v+(b_1^\lambda-b_1)v^2
            +\eta d(a_1^\lambda-2b_1^\lambda v+\eta d b_1^\lambda)>0 .
\end{align*}
Indeed $a_1-a_1^\lambda\ge2c_1d$ and we take
$\eta\sup b_1<c_1$. On the top and sides $Z/d\ge\eta/2$
for all late members, uniformly in $\lambda$. For small $d$
use the derivative bound there, and for $d$ bounded below
use smallness of $v$ and $v^\lambda\ge0$. The same positivity
holds throughout the cap for $\lambda$ close to the top.
As $\lambda$ decreases, a first zero of the continuously
extended quotient $Z/d$ is impossible. At an interior zero
of $Z$ the strict equation contradicts minimality, and at
$t=\lambda$ the boundary point lemma gives $\dd_t Z>0$.
Letting $t\downarrow\lambda$ gives $\dd_t v\le\eta/2$
throughout the smaller open box.

\step{4}{The limiting monotone solution}
The functions $v(\epsilon X)$ have a locally convergent
subsequence with bounded limit $U$ on $\R^2$ satisfying
\[
 -\Delta U+2\kappa_* U=U^2,\qquad U(0)=\kappa_*,
 \qquad U_t\le0,\qquad U\le\kappa_*\quad(t>0).
\]
For the last bound, at fixed $t>0$ the distance divided by
$D$ at $F(\epsilon X)$ is $1+\epsilon t+O(\epsilon^2)$
by $F'(0)=\mathrm{Id}$ and the uniform second derivative bound for the
scaled distance. Thus $W\le A$ there. If $-U_t$ is nonzero,
it is a strictly positive solution of the linearized equation.
Division of tests by this solution gives stability, impossible by
\eqref{eq:cutW} and the cutoff iteration with constant
potential $2\kappa_*$. Otherwise $U\le\kappa_*$ everywhere
with equality at zero, contradicting its equation at a
maximum. This excludes $hM_h\to0$.

\step{5}{Consequences at fixed distance}
We have $0<c_2\le hM_h\le C$. At any maximizing sequence
the constant $a$ in the first rescaling is positive, so the
points stay away from $\Sigma$ and $u-p\le-hM_h/2$ there.
The limit has positive cubic mass on a ball and has a compactly
supported negative test by the same stability argument.
For a half-space one can use a radial cutoff about the
reflected boundary point times the evenly extended solution,
then restrict to the half-space. The cutoff iteration gives
a negative test of this form. Transplanting to the original
scale $h/\sqrt{M_h}\asymp h^{3/2}$ gives the cubic lower
bound and a Rayleigh quotient for $P_h(w)$ at most
$-c_3 M_h$. These bounds are uniform by the subsequence
argument. This proves \eqref{eq:far}. Since $u^+=m+O(h)$, a sufficiently
small fixed sup neighborhood excludes \eqref{eq:far}. The same
exclusion follows from either of the other two criteria.
Lemma~\ref{lem:box} gives \eqref{eq:class}.
\end{proof}

%% file: phase.tex
\section{The nonlinear phase along the curve}\label{sec:phase}
We now let the slope vary along the crossing curve.
The flux through a normal section determines the local
frequency of a periodic wave. The construction uses the exact upper potential $B_h$
from Section~\ref{sec:reference}. For comparison, Mahmoudi
and Malchiodi \cite[Theorem~1.1]{MM} construct complex
Schr\"odinger bound states with rapid phase along a nondegenerate
stationary curve for a sequence of parameters. Here the crossing
fixes the curve, and the phase translates a real periodic wave.

\subsection{The phase flux}
In the coordinates of Section~\ref{sec:intro} define the signed
curvature $c(y)$ by the metric $\dif r^2+(1+c(y)r)^2\dif y^2$.
We use $s=r/h$ and $\tau=y/h$.
For the frozen slope the physical flux $I$ determines
\begin{equation}\label{eq:scaledF}
 \begin{aligned}
 j_y&=I/\kappa(y)^{4/3},&
 K_0(y,I)&=\kappa^{1/3}k(j_y),\\
 W_0(y,s,\alpha;I)&=\kappa^{2/3}F(\kappa^{1/3}s,\alpha;j_y),&
 K_0\|\pa W_0\|_2^2&=I .
 \end{aligned}
\end{equation}
We take the mean in $\alpha$ in this inner product.
The flux is the partial derivative in frequency of the averaged
energy at the frozen wave. Prescribing it is a stationary version
of the averaged variational principle for modulated waves
\cite{Whitham}. Here we use an exact identity at all orders.

We work on the compact range from \eqref{eq:leading},
\begin{equation}\label{eq:action}
    0<I_0<I_{\max}:=j_{\max}\min_\Sigma\kappa^{4/3},
      \qquad 0\le I\le I_0.
\end{equation}
By Proposition~\ref{prop:wave} and \eqref{eq:jH}, $K_0\ge c_1>0$,
$K_0(y,0)=k_*\kappa^{1/3}$ and $\dd_I K_0(y,0)=-g/(\kappa a_*)$.
With $t$ from \eqref{eq:trialR} we wrote $F=X+u+\sqrt t\,(Y+v)$,
$v\perp G$. Here the flux fixes the radius,
\[
 I=a^2/2,\quad a\ge0,\qquad Z=a(\cos\alpha,\sin\alpha),\qquad
 \mathsf R(Z_1,Z_2)=(-Z_2,Z_1),\qquad \pa=\mathsf R Z\cdot\nabla_Z .
\]
The profile $W_0$ is smooth in $Z$ even at the origin.
For fixed $y$ and small $I$, the coefficient of $\phi\cos\alpha$
in the centered wave \eqref{eq:small} is $a$ times a positive
smooth function of $I$.
At order $a^j$ the expansion of the wave contains only harmonics
$|m|\le j$, $m\equiv j\bmod 2$. This follows successively from
the quadratic equation and the diagonal inverse on the complement
in Proposition~\ref{prop:wave}. Such terms are homogeneous
polynomials of degree $j$ in $Z$. Taylor expansion to arbitrary
order, also in differentiated norms, gives Cartesian smoothness
since each Cartesian derivative costs at most one power of $a$.

For the index calculation we vary the slope through the family
\begin{equation}\label{eq:path}
 \kappa_\rho^{1/3}(y)
  =(1-\rho)\ell^{-1}\int_\Sigma\kappa^{1/3}\dif y
                   +\rho\kappa(y)^{1/3},\qquad 0\le\rho\le1 .
\end{equation}
The endpoint $\rho=1$ is the original slope.
All formulas involving the leading profiles below use
$\kappa_\rho$ along this path. Since $\min\kappa_\rho\ge\min\kappa$, \eqref{eq:action}
allows the same interval of fluxes for the whole path.

\subsection{The equation to all orders}
We extend the coefficients to an infinite cylinder using
a smooth cutoff $\xi_0$ supported in $(-2,2)$ and equal to
one on $[-1,1]$. With
$B_0(\kappa,s)=\kappa^{2/3}V_+(\kappa^{1/3}s)$ define on the
infinite normal line
\begin{equation}\label{eq:extension}
 \begin{split}
 A&=1+\rho c(y)hs\,\xi_0(\sqrt h s),\\
 B&=B_0(\kappa_\rho,s)+\rho\,\xi_0(\sqrt h s)
                \big(B_h(y,hs)-B_0(\kappa,s)\big).
 \end{split}
\end{equation}
These are the actual coefficients on $|s|\le h^{-1/2}$ at
$\rho=1$. By \eqref{eq:Bapp} and the error estimate
in its proof,
\begin{equation}\label{eq:formsmall}
 |A-1|+\br{s}^{-1}|B-B_0(\kappa_\rho,s)|\le C\sqrt h .
\end{equation}
Lemma~\ref{lem:Bjets} applies throughout the support of the cutoff
by the same proof on a doubled interval.

For a frequency $K(y,I)$ write
\begin{equation}\label{eq:two}
 \begin{split}
 \mathcal D&=h\dd_y+K\pa,\\
 \mathcal R(W,K)&=-A^{-1}\dd_s(A\dd_s W)
       -A^{-1}\mathcal D(A^{-1}\mathcal D W)+2BW-W^2,\\
 \mathcal J(W,K)&=\ip{A^{-1}\mathcal D W}{\pa W}.
 \end{split}
\end{equation}
On evaluating along $y=h\tau$, $Z'=K\mathsf R Z$, the derivative
$\mathcal D$ becomes $\dd_\tau$ and $I$ is constant.
For smooth, rapidly decreasing $W$, integration in $(s,\alpha)$
gives
\begin{equation}\label{eq:flux}
 \ip{A\mathcal R(W,K)}{\pa W}=-h\dd_y\mathcal J(W,K).
\end{equation}
All normal and potential terms integrate to zero. In the tangential
term use $\pa\mathcal D=\mathcal D\pa$ and
$\int_\T\pa|\mathcal D W|^2=0$.

\begin{proposition}\label{prop:approx}
There are smooth real $W_h(y,s,Z)$ and $K_h(y,I)$, periodic in $y$,
with expansions in nonnegative integer powers of $h$ starting
with $W_0,K_0$, such that
\begin{equation}\label{eq:approx}
  \mathcal R(W_h,K_h)=\fl,\qquad \mathcal J(W_h,K_h)=I+\fl .
\end{equation}
The estimates hold with all fixed derivatives in $y,Z,s,\rho$, and with any fixed exponential weight in $s$
for the profile and residual. The frequencies and fluxes have
the corresponding estimates in $I$. At $\rho=0$ the leading
terms are exact.
\end{proposition}

\begin{proof}
We determine both corrections at a given order by imposing the
equation and the flux simultaneously. Keeping the first cosine
coefficient among the unknowns avoids an inverse that would become
singular at $I=0$.

\step{1}{The complementary equation}
Suppress the path parameters. Suppose \eqref{eq:approx} holds
through order $h^{m-1}$, $m\ge1$. For the next profile and frequency
coefficients $U,K_m$, the residual and flux corrections are
\begin{equation}\label{eq:coeff}
 \begin{split}
 P_0 U-2K_0 K_m\pa^2 W_0+f_m,&\qquad
 P_0=-\dd_s^2-K_0^2\pa^2+2B_0-2W_0,\\
 2K_0\ip{\pa W_0}{\pa U}+\|\pa W_0\|_2^2 K_m+H_m.&
 \end{split}
\end{equation}
The known sources have the same smoothness as the previous
coefficients. In particular $H_m=O(a^2)$ is even in $a$ by
averaging. Each product contributing to it contains an angular
derivative, and its pairing with a constant vanishes.
By \eqref{eq:flux} the first line is perpendicular to $\pa W_0$
for any choices of $U,K_m$.

Set $\phi_\kappa(s)=\kappa^{1/6}\phi(\kappa^{1/3}s)$ and
$e_1=\phi_\kappa\cos\alpha$, $e_2=\phi_\kappa\sin\alpha$.
Write $U=a b e_1+U_\perp$ with $U_\perp\perp e_1,e_2$.
At $a=0$ the restriction of $P_0$ to the complement has an
inverse with a uniform gap by \eqref{eq:gap}. Its compression
remains invertible for small $a$ in the graph domain of
Proposition~\ref{prop:wave}. Solve the perpendicular part of
\eqref{eq:coeff} for $U_\perp$ as an affine function of $b,K_m$.
For these two scalars held fixed, differentiation in the signed
variable $a$ at zero shows by induction that the $j$th Taylor
coefficient has harmonics $|l|\le j$, $l\equiv j\bmod 2$.
Indeed the lower-order coefficients have this property, products
preserve it, and both the projection and the inverse at zero
preserve the harmonic spaces. The solutions decay with all fixed
exponential weights by the tail argument of
Proposition~\ref{prop:wave}, also after differentiation.

\step{2}{The two scalar equations}
Project the first line of \eqref{eq:coeff} onto $e_1$ by inner
product and divide by $a$. Divide the second line by $a^2$.
Both expressions extend smoothly and evenly in $a$ by the harmonic
property. At $a=0$ write
$W_0=W_0|_{a=0}+a d_\phi e_1+O(a^2)$ with $d_\phi>0$.
The resulting linear system in $(K_m,b)$ has matrix at zero
of the form
\[
 \begin{pmatrix}
  2K_0 d_\phi\|e_1\|_2^2&0\\
  *&2K_0 d_\phi\|e_1\|_2^2
 \end{pmatrix}.
\]
In fact the derivatives of $U_\perp$ in $b,K_m$ vanish at $a=0$,
and their first variations in $a$ are perpendicular to the two
modes. In the first row $P_0|_{a=0}$ annihilates $e_1$.
Thus $K_m,b$ are smooth in $I$, and $U$ is smooth in $Z$.
The remaining $e_2$ projection of the residual vanishes since
$\ip{e_2}{\pa W_0}=-ad_\phi\|e_1\|_2^2+O(a^2)\ne0$ for small
$a>0$, and by continuity at zero. The same linear system works
at all orders near $I=0$.

For $I>0$ use the same phase condition $\ip{e_2}{U}=0$.
On the odd subspace the first equation has kernel $\R\pa W_0$,
and $\ip{e_2}{\pa W_0}<0$ by monotonicity. Its solvability
condition holds by \eqref{eq:flux}. On the even subspace, the
first row in $(U,K_m)$ is onto and has one-dimensional kernel
by Proposition~\ref{prop:stress}, after dilation and change
from period to frequency. This kernel is generated by
$(\dd_I W_0,\dd_I K_0)$ by \eqref{eq:jH}, and on it the
linear part of the second row has value one by \eqref{eq:scaledF}.
Thus there is a unique solution. It agrees with the one just
constructed near zero and has the same normal decay. At $\rho=0$ all corrections vanish.

\step{3}{Realization}
Multiply the terms of order $i\ge1$ in both series by
$\zeta(h/\eta_i)$, with $\zeta$ smooth, equal to one near zero
and zero above one. Choose $\eta_i\downarrow0$ so each cut-off
term is bounded by $2^{-i}h^{i/2}$ in the first $i$ derivative
norms, including derivatives by $h\dd_h$, and, for the profile, with weight $e^{i\br{s}}$.
For each fixed order $m$ this bounds the tail past $2m+2$
by $O(h^{m+1})$ in any fixed norm, after finitely many terms
which have their declared orders. Substitution in \eqref{eq:two}
using \eqref{eq:Bjet} proves \eqref{eq:approx}. On the truncated
normal tails the profile decays faster than every fixed exponential.
This realization also gives bounded $\dd_h K_h$ with all fixed
$y,I,\rho$ derivatives.
\end{proof}

\subsection{The frozen linear equation}
The spectral argument needs a description of bounded solutions
on the whole plane, since a tangential period need not survive
a local limit. We can now use the two data of
Proposition~\ref{prop:twodata}.

\begin{lemma}\label{lem:liou}
Freeze $y$ and $I$ and evaluate $W_0$ at
$\alpha=K_0\tau+\alpha_0$. For $I>0$ every bounded solution of
\begin{equation}\label{eq:frozenlin}
 (-\dd_s^2-\dd_\tau^2+2B_0-2W_0)v=0
                    \qquad\text{on }\R^2
\end{equation}
is a multiple of $\pa W_0$. At $I=0$ the bounded solutions
are the span of $\phi_\kappa(s)\cos(K_0\tau)$ and
$\phi_\kappa(s)\sin(K_0\tau)$.
\end{lemma}

\begin{proof}
After the two constant dilations in \eqref{eq:scaledF} and
\eqref{eq:rescalecrest}, Proposition~\ref{prop:twodata}
bounds the dimension by two even for fields of sufficiently
small exponential growth. At $I=0$ the displayed harmonics
are independent solutions. For $I>0$ the two fields
\[
 \pa W_0,\qquad
 \dd_I W_0+\tau\,\dd_I K_0\,\pa W_0
\]
come from the initial phase and flux at fixed $\tau$.
The second is unbounded since $\dd_I K_0=k'(j_y)/\kappa<0$
by \eqref{eq:twistsign}, and grows at most linearly.
Hence only the first direction is bounded.
\end{proof}

\subsection{Coordinates on a normal section}
At a fixed $\tau$ we keep both the value of the wave and its
tangential derivative. For pairs of functions of $s$ define
\[
 \omega((u,p_1),(v,p_2))=\int_\R(u p_2-p_1 v)\dif s,\qquad
 \mathcal V(u,p_1)=(A p_1,-\dd_s(A\dd_s u)+A(2Bu-u^2)).
\]
Here $A,B$ are evaluated at $y=h\tau$. The derivative
$\mathcal L$ of $\mathcal V$ at a smooth state satisfies
$\omega(\mathcal L X,Y)+\omega(X,\mathcal L Y)=0$ by integration
by parts. We use this identity only on smooth states with decay
on the normal line.

For the family of Proposition~\ref{prop:approx} put
\begin{equation}\label{eq:state}
 \begin{split}
 \mathcal Z&=(W_h,A^{-1}\mathcal D W_h),\qquad
 E=\nabla_Z\mathcal Z,\qquad S_{ij}=\omega(E_i,E_j),\\
 V(Z)&=K_h(y,I)\mathsf R Z,\qquad
 M=\dd_Z V=K_h\mathsf R+\dd_I K_h\,(\mathsf R Z)Z^{\mathsf t}.
 \end{split}
\end{equation}
We regard $E$ as a map with two columns $E_i=\dd_{Z_i}\mathcal Z$
and write $\omega(E,X)$ for the column with entries
$\omega(E_i,X)$. With $\mathcal L=\mathcal V'(\mathcal Z)$
we have
\begin{equation}\label{eq:jac}
 \mathcal D\mathcal Z=\mathcal V(\mathcal Z)+\fl,\qquad
 \mathcal D E=\mathcal L E-E M+\fl .
\end{equation}
These identities follow by differentiation, with
$\mathcal D=h\dd_y+V\cdot\nabla_Z$. They are identities along
elliptic solutions or approximate waves. We need no existence
theorem for an elliptic Cauchy problem.
At $Z=0,h=0$ the two columns are
\[
 E_1=(d_\phi\phi_\kappa,0),\qquad
 E_2=(0,-K_0 d_\phi\phi_\kappa).
\]
In fact on the entire disk \eqref{eq:action} we have
\begin{equation}\label{eq:sympl}
                         S_{12}=-1+\fl .
\end{equation}
Indeed $\mathcal D S_{12}=-(\operatorname{tr}M) S_{12}+\fl=\fl$
by \eqref{eq:jac}. For $a>0$ integration by parts in $\alpha$
gives
\[
 \av_\alpha S_{12}
   =a^{-1}\av_\alpha\omega(\dd_a\mathcal Z,\pa\mathcal Z)
   =-\dd_I\mathcal J(W_h,K_h)=-1+\fl.
\]
This extends to zero by smoothness. At order zero
$K_0\pa S_{12}^{(0)}=0$, where the superscript denotes the
coefficient of that order. Successively the same is true at
every order since the preceding coefficients are constant.
The averages determine them, proving \eqref{eq:sympl}.

For a frozen wave, the state $(v,v_\tau)$ of each bounded
solution in Lemma~\ref{lem:liou} belongs at every section to
the span of the two limiting columns. For $I>0$ use
$\pa\mathcal Z=E\mathsf R Z$. At the origin use the displayed
columns, with $K_0 d_\phi^2=1$. Consequently
$\omega(E,(v,v_\tau))=0$ at just one section implies $v=0$.
We return to the actual coefficients at $\rho=1$ and define
the reference deficit and the section data of an exact solution.
Let $\chi_h(s)$ be a smooth cutoff of $\sqrt h s$, one on
$|\sqrt h s|\le1/3$ and zero on $|\sqrt h s|\ge1/2$.
Define
\begin{equation}\label{eq:section}
 \begin{aligned}
 w_{\rm ref}&=\chi_h W_h(y,s,0),&
 u_1&=\chi_h w,& X&=(u_1,A^{-1}\dd_\tau u_1).
 \end{aligned}
\end{equation}
We extend by zero, on the physical domain for $w_{\rm ref}$
and on the normal line for $X$. The reference has residual
$\fl$ in \eqref{eq:trueW}. We call an error \emph{flat} if it is $\fl$. Different
choices of the cutoffs in the realization of the same formal
series change $K_h$ and $w_{\rm ref}$ only by flat errors.

%% file: spectrum.tex
\section{Exact Neumann waves and their Morse index}
\label{sec:spectrum}
A closed wave must return to its initial phase modulo $2\pi$.
We impose this condition on the approximate family of
Section~\ref{sec:phase}. We then use the two coordinates of
\eqref{eq:state} for the linearized equation. One controls a
change of amplitude, the other a change of phase.

\subsection{The corrected winding condition}
Use the family of Proposition~\ref{prop:approx}, initially at
$\rho=1$. Write
\begin{equation}\label{eq:corrected}
 D_h(I)=\int_0^\ell K_h(y,I)\dif y,\qquad
 d_{n,h}=D_h(0)-2\pi nh .
\end{equation}
The winding and the phase starting at the arclength origin satisfy
\begin{equation}\label{eq:quant}
 D_h(I)=2\pi nh,\qquad
 t_h(y)=h^{-1}\int_0^y K_h(v,I)\dif v .
\end{equation}
By \eqref{eq:scaledF} the leading integral $D_0$, with $D_0(0)=D$,
has derivative
\begin{equation}\label{eq:derivative}
 D_0'(I)=\int_\Sigma\frac{k'(I/\kappa^{4/3})}{\kappa}\dif y,\qquad
 D_0'(0)=-\frac{g}{a_*}\int_\Sigma\kappa^{-1}\dif y<0 .
\end{equation}
By \eqref{eq:twistsign}, $\dd_I K_0$ is bounded above by a
strictly negative constant on the whole range \eqref{eq:action}
along \eqref{eq:path}. Proposition~\ref{prop:approx} therefore
gives, uniformly along the path,
\begin{equation}\label{eq:monotoneD}
        -C\le\dd_I K_h\le-c<0,\qquad -C\ell\le D_h'\le-c\ell .
\end{equation}
This proves the unique-root assertion of Theorem~\ref{thm:curve}.
Throughout its range $I\asymp d_{n,h}$.

To expand $D_h(0)$ at $\rho=1$, set $K_*=k_*\kappa^{1/3}$
and define $B_1^-$ by
\begin{equation}\label{eq:shift}
 (-\dd_s^2+2B_0^-)B_1^-=c(y)\dd_s B_0^-
       +\kappa\,q_{rr}(y,0)s^3+\Delta p(y,0)
\end{equation}
with polynomial growth at both ends. This is the coefficient of $h$
in $B-W_h(y,s,0)$, by subtraction of \eqref{eq:two} from
\eqref{eq:Bpde}. Uniqueness follows by tail comparison and
\eqref{eq:gap}. The frequency at zero satisfies
\begin{equation}\label{eq:linearphase}
 D_h(0)=D-h\int_\Sigma
    \frac{\int_\R B_1^-(y,s)\phi_\kappa(s)^2\dif s}{K_*(y)}\dif y
       +O(h^2).
\end{equation}
Indeed, differentiate the formal residual in the signed radius
$a$ at zero. The leading solution is $d_\phi\phi_\kappa\cos\alpha$.
Project the equation at order $h$ onto $\phi_\kappa\cos\alpha$.
The normal curvature and metric corrections are odd in $s$,
and terms with one slow and one angular differentiation have sine
phase. The remaining terms give
$2K_* K_1+2\int B_1^-\phi_\kappa^2=0$ at $I=0$.
This recovers the contribution of the first potential correction
in \cite[Proposition~4.1]{slow}. The phase shift $(D_h(0)-D)/h$
has a nonzero limit precisely when the integral over $\Sigma$ in
\eqref{eq:linearphase} is nonzero. In either case we retain the
full $D_h$ in \eqref{eq:quant} for smaller detunings.

\subsection{The limiting phase integral at the pulse end}
We record the range of the leading integral in \eqref{eq:quant}.
Let $J(y)=j_{\max}\kappa(y)^{4/3}$, so $I_{\max}=\min_\Sigma J$.
At this endpoint we consider $D_0$ alone. The uniform estimates
for the corrected waves use $I\le I_0<I_{\max}$.
Set
\[
 D_*=\int_\Sigma \kappa^{1/3}k(I_{\max}/\kappa^{4/3})\dif y .
\]
Since $k(j_{\max})=0$, $D_*>0$ exactly when $\kappa$ is nonconstant.

\begin{proposition}\label{prop:Dend}
As $I\uparrow I_{\max}$, $D_0(I)\to D_*$ and $D_0'(I)\to-\infty$.
If all global minima $y_i$ of $J$ are nondegenerate, put
\[
 C_\Sigma=2\pi^2\mu\sum_i
      \frac{\kappa(y_i)^{1/3}}{\sqrt{J''(y_i)/2}} .
\]
For $d_*=I_{\max}-I\downarrow0$ we then have
\begin{equation}\label{eq:Dend}
 D_0'(I)\sim-\frac{C_\Sigma}{\sqrt{d_*}\log^2(1/d_*)},
 \qquad D_0(I)-D_*\sim
                   \frac{2 C_\Sigma\sqrt{d_*}}{\log^2(1/d_*)}.
\end{equation}
\end{proposition}

\begin{proof}
Continuity follows from \eqref{eq:Hexp}. In \eqref{eq:derivative}
the integrand is negative and is asymptotic, uniformly as
$J(y)-I\to0$, to
\begin{equation}\label{eq:intend}
       -\frac{2\pi\mu\kappa(y)^{1/3}}
                 {(J(y)-I)\log^2(1/(J(y)-I))} .
\end{equation}
Around any global minimum, $d_*\le J(y)-I\le C d_*$ on an
interval of length $\sqrt{d_*}$ by Taylor's formula.
Thus $D_0'\to-\infty$.

For nondegenerate minima, use disjoint small neighborhoods and
put $y=y_i+\sqrt{d_*}\,t$. Then
$(J(y)-I)/d_*\to 1+J''(y_i)t^2/2$. After factoring out
$d_*^{-1/2}/\log^2(1/d_*)$ the transformed integrand is bounded
by $C(1+t^2)^{-3/4}$. Indeed for $x=J(y)-I$ small,
$\log(1/d_*)/\log(1/x)\le 1+\log(x/d_*)\le C(x/d_*)^{1/8}$.
Integrating the limit in \eqref{eq:intend} gives the first
equivalence of \eqref{eq:Dend}, and integration in $I$ gives
the second.
\end{proof}

\subsection{Uniform separation of the phase eigenvalue}
We first work on the extended cylinder, along the whole
path \eqref{eq:path}. In this section a root means
\eqref{eq:quant} with $h^{P_*}\le I\le I_0$ for fixed $P_*>0$.
Put $a=\sqrt{2I}$ and on the long circle of length $\ell/h$ set
\begin{equation}\label{eq:trace}
 \begin{split}
 \theta&=t_h(h\tau)+\delta,\qquad e_r=(\cos\theta,\sin\theta),\quad
                    e_\theta=\mathsf R e_r,\qquad Z=a e_r,\\
 \widehat W(s,\tau)&=W_h(h\tau,s,Z),\qquad
 \psi=E^{(1)}e_\theta=a^{-1}\dd_\delta\widehat W ,
 \end{split}
\end{equation}
where $E^{(1)}$ is the first component of the two-column map
$E$ in \eqref{eq:state}. The normalized function $\psi$ is
uniformly bounded with all fixed exponential weights in $s$.
On the long cylinder let $\dif\mu=A\dif s\dif\tau$ and use the
form and operator
\begin{equation}\label{eq:longQ}
 \begin{split}
 Q(v)&=\int\big(|v_s|^2+A^{-2}|v_\tau|^2+
                           2(B-\widehat W)|v|^2\big)\dif\mu,\\
 P v&=-A^{-1}\dd_s(A v_s)-A^{-1}\dd_\tau(A^{-1}v_\tau)
                    +2(B-\widehat W)v .
 \end{split}
\end{equation}
The form domain is $H^1$ with $\int |s||v|^2<\infty$.
By \eqref{eq:approx} and differentiation in $Z$,
\begin{equation}\label{eq:Ppsi}
 |P\psi|\le C_{m,b}h^m e^{-b|s|}\quad(m,b>0),\qquad
 \|\psi\|_{L^2(\mu)}^2\asymp h^{-1}.
\end{equation}
The right side of \eqref{eq:trace} extends to $a=0$
at fixed angle by Cartesian smoothness. For the norm estimate use
\begin{equation}\label{eq:phaseaverage}
 \av_\alpha\int_\R |a^{-1}\pa W_0|^2\dif s=\frac{1}{2K_0}.
\end{equation}
Indeed in integrals over the long circle a smooth function of
$h\tau,\theta$ can be replaced by its angular average with
error $\fl$ if periodic in both variables with uniform bounds
on all derivatives. For the mean-zero part take its mean-zero
periodic primitive in angle, integrate by parts using
$\theta'=K_h\ge c>0$, and repeat, gaining $h$ each time.
The length $\ell/h$ costs just one power.

The scale of the spectral gap changes at $I\asymp h$.
The next estimate covers both sides of this transition.

\begin{proposition}\label{prop:long}
At every root, the compression $P_\perp$ of \eqref{eq:longQ}
to $\psi^\perp$ in $L^2(\mu)$ has index $2n-1$ and no spectrum in
\begin{equation}\label{eq:window}
 [-c\gamma_h,c\gamma_h],\qquad
 \gamma_h=\frac{I}{(1+I/h)^2}\asymp\min\{I,h^2/I\}.
\end{equation}
The unrestricted operator has the same separation except for
one simple eigenvalue of size $\fl$. The estimates are uniform
in the phase $\delta$ and the path parameter $\rho$.
\end{proposition}
\begin{proof}
We project a hypothetical small mode on the two columns of
\eqref{eq:state}, use its return after one circuit, and then
deform to constant slope for the count.

\step{1}{Projection}
Suppose that the gap of the compression fails on a sequence
$h\to0$. The resolvent is compact by confinement. Take real
eigenfunctions $v\perp\psi$ of the compression with
$\lambda=o(\gamma_h)$. They satisfy
\begin{equation}\label{eq:smalllinear}
                 P v=\lambda v+b\psi .
\end{equation}
The eigenfunctions are bounded and decay on the tails by local
estimates and comparison. In detail, form integrability first
gives at most polynomial growth by local elliptic bounds, and
comparison beyond a fixed $|s|$ with exponentials, allowing a
polynomial prefactor at the remote end, gives decay. Normalize
$\|v\|_\infty=1$. Testing \eqref{eq:smalllinear} with $\psi$
and using \eqref{eq:Ppsi} gives $|b|=\fl$. Hence the normal
tail estimates for $v$ and its first derivatives are uniform.

For $X=(v,A^{-1}v_\tau)$ write $X=E c+R$ with
$c=S^{-1}\omega(E,X)$, $\omega(E,R)=0$. The vectors $c$ are
uniformly bounded. From \eqref{eq:smalllinear},
\[
 X'=\mathcal L X+Y,\qquad Y=(0,-A(\lambda v+b\psi)).
\]
Since $Z'=V(Z)$, differentiation of $\omega(E,R)=0$ using
\eqref{eq:jac} gives
\begin{equation}\label{eq:linproj}
           c'=M c+S^{-1}\omega(E,Y)+\fl .
\end{equation}
This follows by writing
$R'=\mathcal L R+E(M c-c')+Y+\fl$. The terms with
$\mathcal L$ cancel and $\omega(E M,R)=0$.
Writing $c=x e_r+y_1 e_\theta$ in the rotating frame gives
\begin{equation}\label{eq:rotate}
 x'=O(\varepsilon_h),\qquad
 y_1'=2I\,\dd_I K_h\,x+O(\varepsilon_h),\qquad
 \varepsilon_h=|\lambda|+\fl ,
\end{equation}
where a nonnegative flat bound is understood.
Indeed the $K_h\mathsf R$ part differentiates the frame.

\step{2}{Return after one circuit}
The oscillation of $x$ over the circle is $O(\varepsilon_h/h)$.
Integration of the second equation, replacing $x$ by $x(0)$
and using \eqref{eq:monotoneD}, gives
$I|x(0)|\le C\varepsilon_h(1+I/h)$. Hence
\begin{equation}\label{eq:xy}
 \|x\|_\infty\le C\varepsilon_h\frac{1+I/h}{I},\qquad
 \osc y_1\le C\varepsilon_h\frac{(1+I/h)^2}{I}.
\end{equation}
Both quantities tend to zero, since $\lambda=o(\gamma_h)$
and $\gamma_h$ has a power lower bound.
We also have $\|v-E^{(1)}c\|_\infty=o(1)$. Otherwise, translate to
sections where the difference stays nonzero. By the uniform tails
and local compactness there is a bounded limiting solution of
\eqref{eq:frozenlin}. Indeed $h\tau$ tends locally to a fixed
arclength point after translation, and the limiting phase has
constant speed. The integrals in the projection converge by
the derivative bounds. At the chosen section the limiting state
belongs to the span of the two columns by Lemma~\ref{lem:liou},
so its projection equals itself. This contradicts the choice of
sections, also when $I\to0$.

It follows that $v=y_1(0)\psi+o(1)$ uniformly. Since
$\int |\psi|\dif\mu\le C/h$ and $\|\psi\|_2^2\ge c/h$,
orthogonality gives $y_1(0)=o(1)$, contrary to the normalization.
This proves \eqref{eq:window}.

\step{3}{The count}
Keep $n,I,\delta$ fixed and vary $\rho$ to zero, solving
$D_h(I)=2\pi n h$ for $h$. The integral is bounded above and
away from zero, with bounded $h$ derivative by
Proposition~\ref{prop:approx}. For large $n$ the root in $h$
is unique, continuous in $\rho$ and comparable to $1/n$.
Thus along this path $I\ge h^{P_*+1}$ for all sufficiently
large $n$. The preceding gap proof with $P_*+1$ applies.
The index of the compression is constant. Indeed we can use
the fixed circle $y=h\tau$, conjugate by the square root of
the density and identify nearby complements by rotations of
the normalized phase vectors. The metric varies continuously
in sup norm, the potential relative to $\br{s}$ and the
phase vector in form norm, for $h>0$.

At $\rho=0$ we have an exact wave repeated $n$ times on a straight
cylinder, with a constant dilation by the slope. The compression
removes its translation mode, so the index is $2n-1$ by
Theorem~\ref{thm:planar}. Finally \eqref{eq:Ppsi} shows that
$P$ differs by an operator of norm $\fl$ from the direct sum
of zero on $\C\psi$ and $P_\perp$. Shrinking $c$ in
\eqref{eq:window} if needed proves the unrestricted assertion.
\end{proof}

\subsection{Transfer to the bounded domain}
We return to $\rho=1$. Set
$w^{\rm a}_\delta=\chi_h\widehat W$ and
$\psi^{\rm a}_\delta=\chi_h\psi=a^{-1}\dd_\delta w^{\rm a}_\delta$,
extended by zero outside the tube. Both have homogeneous Neumann
data. For
$\mathcal F_h(w)=P_h^+ w-w^2$ and $P^{\rm a}=P_h(w^{\rm a}_\delta)$,
Proposition~\ref{prop:approx} gives
\begin{equation}\label{eq:physicalres}
 \|\mathcal F_h(w^{\rm a}_\delta)\|_\infty+
             \|P^{\rm a}\psi^{\rm a}_\delta\|_\infty=\fl ,
 \qquad \|\psi^{\rm a}_\delta\|_{L^2(\Omega)}\asymp h^{1/2}.
\end{equation}
The residual bounds hold also after any fixed number of phase
derivatives. The norm follows from $\dif x=h^2\dif\mu$ on the tube
and $n\asymp h^{-1}$.
\begin{lemma}\label{lem:transfer}
The conclusions of Proposition~\ref{prop:long} hold for $P^{\rm a}$
and its compression perpendicular to $\psi^{\rm a}_\delta$ on
$\Omega$, with a possibly smaller $c$.
\end{lemma}

\begin{proof}
We compare the unrestricted operators first. On both spaces
the potential is bounded below, and exceeds $\lambda_0+2$
outside $|s|\le S$ for fixed $\lambda_0>0$ and large $S$.
The exterior of the physical tube is included by \eqref{eq:Bplus}.
A Neumann cut at $|s|=S$ shows that the number of levels below
$\lambda_0$ is $O(h^{-1})$. On the inner strip the form is
bounded below by a positive multiple of the flat gradient form
minus a fixed multiple of the squared norm. We count the
separated modes on this strip of length $\ell/h$.

The eigenfunctions below $\lambda_0$ have uniform exponential
tails. On $\Omega$ take $\Phi$ to be a small positive multiple
of $(|r|/h-S)_+$, truncated to a constant before leaving the
tube. Testing with $e^{2\Phi}v$ for a normalized mode gives
\[
 \int_\Omega h^2|\nabla(e^\Phi v)|^2+
  \int_\Omega (2B_h-2w^{\rm a}_\delta-\lambda
                   -h^2|\nabla\Phi|^2)|e^\Phi v|^2=0 .
\]
Thus the weighted norm and scaled gradient are bounded.
The cylinder proof uses $(|s|-S)_+$ and removes a truncation
by monotone convergence for the norm. On $|s|>h^{-1/2}/5$
the tails, including their form integrals, are $\fl$. This
persists on the whole low subspace by Cauchy--Schwarz since
its dimension is $O(h^{-1})$.

We cut off between $h^{-1/2}/5$ and $h^{-1/2}/4$. The forms
and norms agree in the common region up to the change of
measure $\dif x=h^2\dif\mu$. The cutoff therefore identifies
each low subspace with a trial subspace on the other side,
with flat relative norm error and flat form error on unit
vectors. Min--max in both directions gives agreement to $\fl$
of the ordered levels below $\lambda_0/2$, using comparisons
up to $\lambda_0$. By \eqref{eq:physicalres}, replacing
$P^{\rm a}$ by zero on the phase vector plus its compression
also costs $\fl$ in operator norm. The cylinder has room
for just one level near zero by Proposition~\ref{prop:long},
so the physical compression has the asserted gap and index.
\end{proof}

\subsection{Selection of the phase}
We next solve a complementary equation for each phase at a
root of \eqref{eq:quant}. The scalar equation remaining in the full
Neumann problem is the critical point equation for an energy
on the phase circle.

\begin{proof}[Proof of Theorem~\ref{thm:curve}]
The family and its wave numbers were constructed in
Propositions~\ref{prop:wave} and~\ref{prop:approx} and
\eqref{eq:corrected}--\eqref{eq:quant}.
We first solve on the orthogonal complement in the physical domain.

\step{1}{The complementary equation}
Write $e_\delta=\psi^{\rm a}_\delta/\|\psi^{\rm a}_\delta\|_2$,
now with ordinary $L^2(\Omega)$ norms. The map
\[
 (v,b)\longmapsto
  (P^{\rm a}v-b e_\delta,\ip{v}{e_\delta})
\]
from real $H^2$ functions with homogeneous Neumann condition times
$\R$ to $L^2\times\R$ has inverse norm $O(h^{-p_1})$ with
$p_1=3+\max(2,P_*)+P_*$. In fact, splitting off the prescribed
component along $e_\delta$ and using Lemma~\ref{lem:transfer}
bounds $\|v\|_2+|b|$ by $C\gamma_h^{-1}$ times the data norm.
The global Neumann estimate for $-\Delta$ and
$\|B_h\|_\infty=O(h^{-1})$ give the stated bound.
Applying this inverse to
$(-\mathcal F_h(w^{\rm a}_\delta)+v^2,0)$ is a contraction on a
ball of radius $h^{p_1+2}$ by $H^2(\Omega)\subset L^\infty$.
The solution satisfies
\begin{equation}\label{eq:complement}
 \mathcal F_h(w_\delta)=b_\delta e_\delta,\qquad
 w_\delta=w^{\rm a}_\delta+v_\delta,\qquad
 \ip{v_\delta}{e_\delta}=0,\qquad
 \|v_\delta\|_{H^2}+|b_\delta|=\fl .
\end{equation}
It is periodic in $\delta$ by uniqueness. Differentiation gives
the same bounds for each fixed phase derivative. The perturbed
inverse still costs $O(h^{-p_1})$, and the coefficients and
projections lose at most powers of $h^{-1}$. Local elliptic
estimates give the corresponding scaled spatial bounds on
$|r|\le Ch$.

\step{2}{The phase energy}
Restrict the energy
\[
 E_h(w)=\int_\Omega\left(\tfrac12 h^2|\nabla w|^2+
                              B_h w^2-\tfrac13w^3\right)
\]
to $w_\delta$. Its derivative is
$b_\delta\ip{e_\delta}{\dd_\delta w_\delta}$ and the last factor
is $a\|\psi^{\rm a}_\delta\|_2+\fl>0$. Hence the critical
phases are exactly the solutions on this circle. They include
a minimum and a maximum. If the energy is constant, all phases
are critical.

\step{3}{Distinct solutions and the last eigenvalue}
Distinct phases give distinct functions. In fact, the first
component of $\mathcal Z$ has the expansion
\begin{equation}\label{eq:traceamp}
 W_h(y,s,Z)-W_h(y,s,0)=d_\phi(y)\phi_\kappa(s)Z_1+
                                O((a+h)a)
\end{equation}
with exponential weights and the same bound on the differentiated
error in $\alpha$. The sup distance between the leading traces
at $s=0$ for two phases is at least $c a$ times their circular
distance because $t_h$ traverses complete periods.
The difference of the errors is bounded by $C(a+h)a$ times
that distance, and the same estimate holds for the flat
corrections by \eqref{eq:complement}. This proves injectivity
near zero. On any remaining compact interval of $I>0$, the
normalized traces
\[
      \big(W_0(y,0,\alpha;I)-W_0(y,0,\alpha;0)\big)/a
\]
are nonconstant, of least period $2\pi$, and vary smoothly.
The sup distance to a phase translate is at least a fixed
positive constant times the circular distance, by compactness
and the nonzero derivative somewhere on each profile. During
one turn the slow variables change by $O(h)$. Freezing them
at the beginning of that turn and using the expansion of $W_h$
changes the phase difference by at most $C h$ times the circular
distance. This proves injectivity on the remaining interval.
In Step~4 we distinguish windings by counting local maxima.

At a critical phase, differentiation of \eqref{eq:complement} gives
$P_h(w_\delta)\dd_\delta w_\delta=b_\delta' e_\delta$.
Thus the tangent and $e_\delta^\perp$ are complementary and
orthogonal in the Hessian. On the tangent the form is the second
derivative of the restricted energy. On $e_\delta^\perp$ the index
is $2n-1$ by Lemma~\ref{lem:transfer} and
$\|v_\delta\|_\infty=\fl$. The same perturbation estimate preserves
the unique eigenvalue of size $\fl$ and the gap to the others.
By \eqref{eq:monotoneD} the factor $|D_h'(I)|$ in the statement
is bounded above and below by positive constants.
Thus a negative second derivative adds one to the index.
When the second derivative vanishes, $b_\delta'=0$ and the
tangent spans the kernel. A positive second derivative leaves
index $2n-1$ and trivial kernel.

\step{4}{The physical approximation}
The difference between $W_h-W_h|_{Z=0}$ and $W_0-W_0|_{Z=0}$
is $O(h a)$ with all fixed scaled derivatives by the expansion
in Cartesian coordinates. Equations \eqref{eq:trace} and
\eqref{eq:complement} give \eqref{eq:mainwave}, also in the
rest of the tube by the normal tails. Lemma~\ref{lem:box} gives
\eqref{eq:class}. At $s=0$ the strict sign $V_-(0)<0$ persists
for all sufficiently small $I$, hence $u<p$ there. To count
the extrema of $(w-w_{\rm ref})/a$ on $\Sigma$ use the normalized
traces above, continued to zero by \eqref{eq:traceamp}. Their
first angular derivatives have strict signs between the two
extrema, and their second derivatives are nonzero at the
extrema by the boundary point lemma, or by the cosine at zero.
These estimates are uniform by compactness. Since $y_{t_h}=h/K_h$,
the first and second derivatives in $t_h$ differ by $O(h)$
from the corresponding angular derivatives evaluated along the
orbit. On the circle of length $2\pi n$ in $t_h$ there are
$n$ local maxima and $n$ local minima by the strict derivative
signs outside small neighborhoods of the extrema and strict
concavity or convexity inside. For $I$ bounded away from zero,
adding $w_{\rm ref}$ does not affect the count
since its trace has derivatives $O(h)$ in $t_h$. The same slow
variation holds for $(u^+-m)/h$ on $\Sigma$ by
Lemma~\ref{lem:Bjets}. Hence in this range
$\|\dd_y(u-m)\|_{L^\infty(\Sigma)}\ge c>0$.
\end{proof}

%% file: converse.tex
\section{A converse near the periodic family}\label{sec:converse}
In the construction of Theorem~\ref{thm:curve} the initial phase
and the flux specify an approximate solution. We now recover
both parameters from an exact solution by projecting its value
and tangential derivative onto the family of section data.
The Cartesian coordinates in \eqref{eq:state} keep this projection
regular at the lower line state. We use $\rho=1$ throughout.

\subsection{Control by two coordinates}
We measure proximity on each section in
$\mathcal X=L^2(\R)\times L^2(\R)$. Fix $0<I_1<I_0$.
For a uniformly bounded solution of \eqref{eq:trueW} the
neighborhood used below is
\begin{equation}\label{eq:sectube}
 \sup_\tau\ \min_{|Z|^2/2\le I_1}
       \|X(\tau)-\mathcal Z(h\tau,Z)\|_{\mathcal X}\le\epsilon .
\end{equation}
This use of a two-dimensional family is related to center
manifold reductions for elliptic equations. For an elliptic problem with a
bounded cross section and a simple zero transverse eigenvalue see
\cite[Theorem~1.1]{CWW}. Here the transverse eigenvalue at the
line state is negative, the cross section is unbounded and we
compare with a full family of periodic orbits.

\begin{proposition}\label{prop:capture}
For each fixed sup bound there is $\epsilon>0$ such that, for
small $h$, every solution in \eqref{eq:sectube} admits
$\ell/h$-periodic coordinates $Z(\tau)$ with $|Z|^2/2<I_0$
satisfying
\begin{equation}\label{eq:capture}
  \|u_1-W_h(h\tau,s,Z(\tau))\|_\infty=\fl,\qquad
  Z'(\tau)=K_h(h\tau,|Z|^2/2)\mathsf R Z+\fl .
\end{equation}
The coordinates are the unique nearby ones satisfying
\eqref{eq:orth} below. The conclusion applies to every solution
in a sufficiently small fixed sup neighborhood of $w_{\rm ref}$.
\end{proposition}
\begin{proof}
We define $Z$ by two orthogonality equations. Their derivative
has a quadratic error. A compactness argument with
Lemma~\ref{lem:liou} then gives control of the entire remainder.

\step{1}{Projection}
Use the state $X=(u_1,A^{-1}\dd_\tau u_1)$.
It satisfies $X'=\mathcal V(X)+r_h$ with a flat error supported
at the cutoff. Indeed Lemma~\ref{lem:box} and scaled interior
estimates give exponential decay of $w$ and its derivatives in
this region. They also give a uniform exponential bound on
$X$ in the whole strip.

The map $Z\mapsto\mathcal Z(y,Z)$ at $h=0$ is an embedding
of the compact disk. Immersion follows from \eqref{eq:sympl}.
If two sections agree, the two Gaussian data agree, so the
entire profiles coincide by Proposition~\ref{prop:twodata}. Equality gives
equal stress, hence equal flux by \eqref{eq:jH}, and the same
angle modulo $2\pi$ for a wave of least period. The line state
has only the representative $Z=0$. These embeddings are uniform
in $y$ by compactness.

For small $\epsilon,h$, there are thus unique nearby coordinates
$Z(\tau)$ satisfying
\begin{equation}\label{eq:orth}
 R=X-\mathcal Z(h\tau,Z),\qquad \omega(E,R)=0 .
\end{equation}
Indeed the derivative of the orthogonality equations in $Z$ is
$-S+O(\|R\|_{\mathcal X})$. The implicit function theorem is
uniform by \eqref{eq:sympl}, and disjoint compact parts of the
disk have separated images at $h=0$. The margin $I_0-I_1$
allows projection near the outer edge of \eqref{eq:sectube}.
The coordinates are smooth and inherit periodicity when present.
We can make $\sup_\tau\|R\|_{\mathcal X}$, hence also
$\eta=\sup|R_1|$ for the first component, as small as desired.
Here one uses the uniform normal derivative bounds to pass from
$L^2_s$ to the sup norm.

A small fixed sup neighborhood of $w_{\rm ref}$ suffices for
\eqref{eq:sectube}. Otherwise as the sup errors and $h$ tend
to zero, local limits translated to offending sections are
the frozen line state with zero tangential derivative by
interior estimates. With the uniform normal tails this gives
convergence in $\mathcal X$, a contradiction.

\step{2}{The coordinate equations}
Choose a common positive flat bound $\delta_h$ for $r_h$,
the errors in \eqref{eq:jac} and their needed sup and $L^2_s$
norms, uniform in the fixed small neighborhood.  Put $b=Z'-V(Z)$. Then
\[
 R'=\mathcal L R-Eb+(0,-A R_1^2)+O(\delta_h),\qquad
 E'=\mathcal L E-E M+\dd_Z E[b]+O(\delta_h).
\]
Differentiating \eqref{eq:orth} cancels the two terms with
$\mathcal L$. The term with $E M$ pairs to zero by
\eqref{eq:orth}. Moving the term with $\dd_Z E[b]$ to the side
containing $S b$, and using the uniform $L^1_s$ bounds on $E$,
we obtain
\begin{equation}\label{eq:drift}
                      |b|\le C(\eta^2+\delta_h).
\end{equation}

\step{3}{Control of the remainder}
We claim, uniformly in a fixed small neighborhood, that
\begin{equation}\label{eq:absorb}
                       \eta\le C(\eta^2+\delta_h).
\end{equation}
Otherwise along a sequence $\eta\to0$ and
$\delta_h/\eta\to0$, with $\eta>0$. We may take $h\to0$ (include $e^{-1/h}$ in $\delta_h$).
Pick $(s_j,\tau_j)$ with $|R_1|\ge\eta/2$.
On each bounded interval of $\tau-\tau_j$ compare $Z$ with
$\widetilde Z$ solving $\widetilde Z'=V(\widetilde Z)$ with
the same initial data at $\tau_j$. By \eqref{eq:drift} the
difference is $O_T(\eta^2+\delta_h)=o(\eta)$ on
$|\tau-\tau_j|\le T$ for each fixed $T$. Hence
\[
 v_j=\frac{u_1-W_h(h\tau,s,\widetilde Z(\tau))}{\eta}
\]
has sup norm at most $1+o(1)$ on every such strip. It solves the
difference equation with principal part
$-A^{-1}\dd_s A\dd_s-A^{-1}\dd_\tau A^{-1}\dd_\tau$,
potential $2B-u_1-W_h(h\tau,s,\widetilde Z)$, and right side
$o(1)$, by \eqref{eq:jac} and the cutoff estimate. The use of
$\widetilde Z$ here avoids differentiating the error in
\eqref{eq:drift}.

The points $s_j$ stay bounded. Otherwise, on the length
$|s_j|^{-1/2}$ around $(s_j,\tau_j)$ the potential divided by
$|s_j|$ tends locally to a positive constant by
\eqref{eq:formsmall} and the line asymptotics. The principal
coefficients tend to the flat ones. Local compactness would give a
bounded nonzero solution of $-\Delta v+c v=0$ on the whole plane,
$c>0$, impossible by comparison. For bounded $s_j$, after extraction
and translation by $\tau_j$ we obtain a nonzero bounded solution
of \eqref{eq:frozenlin}. At the section $\tau_j$ the state
$(v_j,A^{-1}\dd_\tau v_j)$ is exactly $R/\eta$. We may pass
\eqref{eq:orth} to the limit there. Indeed, local gradient estimates on
unit balls bound $|\nabla v_j|$ by $C(1+|s|)$, and the columns
of $E$ decay exponentially. Thus the limiting state pairs to zero
with both limiting columns. This contradicts Lemma~\ref{lem:liou}
and the invertibility of $S$, proving \eqref{eq:absorb}.

Reduce the neighborhood so that $C\eta\le1/2$ in
\eqref{eq:absorb}. This gives $\eta\le2C\delta_h$ and proves
\eqref{eq:capture}.
\end{proof}

\subsection{Recovery of the winding and phase}
The converse uses only sectional proximity on the full flux
interval. Near the lower line state a bound on the function alone
is enough.

\begin{theorem}\label{thm:converse}
Assume the hypotheses of Proposition~\ref{prop:capture}. Set
$I^\circ=|Z(0)|^2/2$. For every fixed $p_*>0$ and all sufficiently
small $h$, if
\begin{equation}\label{eq:boxregular}
             I^\circ\ge h^{p_*},
\end{equation}
the solution is $w_\delta$ in \eqref{eq:complement} at a
critical phase for a unique root and phase modulo $2\pi$,
with $P_*=p_*+1$. The root has $I=I^\circ+\fl$.

In particular there is $\epsilon>0$ such that for each fixed
$\mu_*>0$, the same conclusion holds with $P_*=2\mu_*+2$
for every solution satisfying
\begin{equation}\label{eq:boxconverse}
           h^{\mu_*}\le\|w-w_{\rm ref}\|_\infty\le\epsilon .
\end{equation}
In this case the root is the one near zero and
$d_{n,h}\asymp\|w-w_{\rm ref}\|_\infty^2$.
\end{theorem}

\begin{proof}
Write $a^\circ=|Z(0)|$. Equation \eqref{eq:capture} gives
$(|Z|^2)'=\fl$. Integrating over the circle and removing
the rotation with speed $K_h(h\tau,I^\circ)$ gives, uniformly,
\begin{equation}\label{eq:phaseclosure}
 Z(\tau)=\exp\left(\mathsf R\int_0^\tau
             K_h(hv,I^\circ)\dif v\right)Z(0)+\fl .
\end{equation}
Each integration costs at most a factor $\ell/h$.
The omitted part of the tube costs $\fl$ by Lemma~\ref{lem:box}.
In the small sup neighborhood the coordinates are small by
\eqref{eq:orth}, so \eqref{eq:traceamp} and the lower speed
bound give
\[
 c a^\circ-\fl\le\|w-w_{\rm ref}\|_\infty\le C a^\circ+\fl .
\]
Hence \eqref{eq:boxconverse} implies \eqref{eq:boxregular} with
$p_*=2\mu_*+1$.

Under \eqref{eq:boxregular} periodicity in \eqref{eq:phaseclosure}
gives $\dist(D_h(I^\circ)/h,2\pi\Z)=\fl$ after division by
$a^\circ$. There is a unique nearest winding $n$. By \eqref{eq:monotoneD},
the lower bound on $I^\circ$ and the fixed upper margin in
\eqref{eq:sectube}, the equation $D_h(I)=2\pi nh$ has a
unique root with $I=I^\circ+\fl$. Thus $I\ge h^{p_*+1}$ and $d_{n,h}\asymp I$ by \eqref{eq:monotoneD}.

Let $\delta$ be the initial angle of $Z$. Changing to the exact
quantized flux costs $\fl$ even in $a$ and the integrated
phase, by the lower bound on $a^\circ$. Thus
$\|w-w_\delta^{\rm a}\|_\infty=\fl$, and the same holds in
$H^2(\Omega)$ by \eqref{eq:physicalres}, subtraction of the
equations and the Neumann estimate. We can adjust $\delta$ by
$\fl$ so that $\ip{w-w_\delta^{\rm a}}{e_\delta}=0$.
Indeed this function has derivative
$-a\|\psi^{\rm a}_\delta\|_2+\fl$ at the initial choice and
a polynomial bound on its second derivative. Uniqueness in
the contraction proving \eqref{eq:complement} gives $w=w_\delta$
and $b_\delta=0$. Theorem~\ref{thm:curve} gives uniqueness.
\end{proof}

For a solution at distance $\fl$ from $w_{\rm ref}$, the division
by $a^\circ$ in the phase argument need not preserve a small error.
The converse applies down to every fixed power of $h$.

%% file: selection.tex
\section{Limiting stress and index on an arbitrary closed curve}
\label{sec:selection}
We now drop the proximity assumption \eqref{eq:sectube}
and assume only a uniform bound on $w$. The classification on the plane determines the possible
local limits. An exact derivative along the curve restricts
where each type can occur and gives a criterion for the
approximation in Proposition~\ref{prop:capture}.

For the scalar one-dimensional Schr\"odinger equation on a
bounded interval, Felmer, Mart\'inez and Tanaka
\cite[Definition~2.1 and Theorems~2.1--2.2]{FMT} describe
limiting actions constant off the homoclinic action curve.
They also realize prescribed action profiles for that Neumann
problem. Here the frozen equation has an unbounded normal
direction. We derive the necessary law for all bounded sequences
and a simultaneous asymptotic count of the full Neumann spectrum.

Extend $j=j(H)$ of \eqref{eq:globalflux} continuously to
$[0,H_*]$ by $j(0)=j_{\max}$, $j(H_*)=0$, and put
$k(j_{\max})=0$. Recall $J(y)=j_{\max}\kappa(y)^{4/3}$ from Proposition~\ref{prop:Dend}.
By a local limit at $y$ we mean a limit centered
at any $y_h\to y$ on $\Sigma$, using length $h\kappa(y_h)^{-1/3}$
in both directions and dividing $w$ by $\kappa(y_h)^{2/3}$.
We use locally smooth convergence, extracting subsequences.

\begin{theorem}\label{thm:selection}
Let $h\to0$ and $\|w\|_\infty\le B$ for solutions of
\eqref{eq:trueW}. After extraction there is a $C^1$ function
$H\colon\Sigma\to[0,H_*]$ such that every local limit at $y$
has stress $H(y)$. For $0<H(y)<H_*$ the limits are translates
of $W^{H(y)}$. At $H(y)=H_*$ the limit is $w_0$, and at zero the
only possibilities are zero and translates of $Q$.

Put
\begin{equation}\label{eq:select}
        \mathcal I(y)=\kappa(y)^{4/3}j(H(y)),\qquad
        \mathcal K(y)=\kappa(y)^{1/3}k(j(H(y))).
\end{equation}
On each component of $\{H>0\}$, $\mathcal I$ is constant, say
$I$. That component is a component of $\{J>I\}$. Everywhere else
$\mathcal I=J$. In particular if $\mathcal I<I_{\max}$ at even
one point, $\mathcal I$ is constant on the entire curve and
Proposition~\ref{prop:capture} applies for all sufficiently
late members, taking $\mathcal I<I_1<I_0<I_{\max}$.

For the full Neumann problem, along the same subsequence,
\begin{equation}\label{eq:indlaw}
           h\,\ind P_h(w)\ \longrightarrow\
                    \frac1\pi\int_\Sigma \mathcal K(y)\dif y ,
       \qquad h\,\nul P_h(w)\ \longrightarrow\ 0 .
\end{equation}
\end{theorem}

\begin{proof}
We differentiate a section integral, average over intervals
of arclength $Th$ and then let $T$ grow. We use the same
intervals for spectral bracketing.

\step{1}{Stress on a section}
With $\rho=1$ use $A,B$ from \eqref{eq:extension} and
$u_1$ from \eqref{eq:section}, writing $v=\dd_\tau u_1$ and
\[
        L_1=\tfrac12|\dd_s u_1|^2+B u_1^2-\tfrac13 u_1^3,
  \qquad S_h(y)=\int_\R (A L_1-\tfrac12 A^{-1}v^2)\dif s .
\]
Here $B$ in $L_1$ denotes the potential in \eqref{eq:extension}.
Differentiating at $\tau=y/h$ and using the equation gives
\begin{equation}\label{eq:slowstress}
 S_h'(y)=\int_\R\left(A_y L_1+A B_y u_1^2+
                    \tfrac12(A^{-1})_y v^2\right)\dif s+\fl .
\end{equation}
Indeed the terms with derivatives of $u_1$ in $A L_1$ give
$v\dd_\tau(A^{-1}v)$ after integration by parts and use of
the equation, up to the cutoff error. The error stays flat
after division by $h$ by Lemma~\ref{lem:box}.
All the integrals are uniformly bounded by \eqref{eq:Bjet}
and the exponential tails. We may assume $S_h$ converges
uniformly to a Lipschitz function $S$. At every sequence
$y_h\to y$ a local limit exists after extraction by
Lemma~\ref{lem:box}. Passing to the limit in $S_h$ shows that
its stress is $H(y)=S(y)/\kappa(y)^{5/3}$, giving the stated
alternatives by Theorem~\ref{thm:planar}.

\step{2}{Averaging}
At $0<H<H_*$ let $W_0$ be the wave in \eqref{eq:scaledF}
at slope $\kappa$ and flux $I=\kappa^{4/3} j(H)$.
Its averaged energy is
\[
   \int_\R\av_\alpha
   \left(\tfrac12 W_{0,s}^2+\tfrac12 K_0^2 W_{0,\alpha}^2+
                     B_0 W_0^2-\tfrac13 W_0^3\right)\dif s
                              =\kappa^{5/3}H+K_0 I .
\]
Differentiating in $y$ at fixed $I$, the profile derivative
pairs to zero by the equation. The frequency term is
$I\dd_y K_0$ by \eqref{eq:scaledF}. Hence
\begin{equation}\label{eq:stressavg}
 \int_\R\av_\alpha (\dd_y B_0) W_0^2\dif s
   =\kappa'\kappa^{2/3}
       \left(\tfrac53 H+\tfrac43 j(H)k(j(H))\right)
                     =:G(y,H)
\end{equation}
by $\dif H/\dif j=-k$. Here $\dd_y B_0$ is at fixed $s$.
The formula holds for the line state by continuity.

We claim that $S'=G(y,H(y))$. For fixed $T>0$ replace $S_h'$
by its average from $y$ to $y+Th$, which has the same weak limit
against smooth tests. At each $y$ every limit of these averages
is the average of the frozen integrand in \eqref{eq:slowstress}
over $0\le\tau\le T$ for one of the stated local limits,
now in the $h$ units of \eqref{eq:scaledF}. Only the term with
$\dd_y B_0$ survives. For fixed $y$ with $H>0$ the discrepancy
from \eqref{eq:stressavg} tends to zero as $T\to\infty$,
uniformly over the initial phase. At $H=0$ this holds uniformly
over the position of a pulse by its integrability, and for
zero identically. The averages have a common bound independent
of $y,T$. Taking the limit superior of the absolute errors first
in $h$, then using dominated convergence in $y$ as $T\to\infty$,
proves the claim. In particular $S,H$ are $C^1$ since $G$ is
continuous up to both endpoints.

On $\{H>0\}$ this derivative identity gives
$\mathcal I'=0$ by \eqref{eq:jH}, including at $H_*$ by
one-sided differentiation. At any boundary point of such a
component, $J=\mathcal I=I$. This proves the assertion about
components and the criterion for global constancy. In the latter
case every local limit belongs to the disk with flux at most
$I_1$. Uniform convergence to that disk in the sense of
\eqref{eq:sectube} follows by contradiction at an offending
section using the exponential tails, proving applicability of
Proposition~\ref{prop:capture}.

\step{3}{The index}
Partition the curve into equal arcs of length $hT_h$ with
$T_h\to T$, $T\ge1$ fixed. Cut the domain into the corresponding
pieces of a fixed tube and the exterior, first with Dirichlet
and then with Neumann conditions at all cuts. The exterior has
strictly positive potential. Let $d_h(y),n_h(y)$ be the counts
on the piece over the arc containing $y$, respectively strictly
negative with Dirichlet cuts and nonpositive with Neumann cuts.
Bracketing gives
\[
 T_h^{-1}\int_\Sigma d_h\le h\,\ind P_h(w)
 \le h(\ind+\nul)P_h(w)\le T_h^{-1}\int_\Sigma n_h .
\]
Both counts are at most $C(1+T)$ by comparison with a constant
lower bound for the ellipticity and potential on a fixed scaled
strip, using Neumann cuts to discard the positive outer strips.
At fixed $y$, further subsequences give a frozen section on
a strip of length $T$ in $h$ units. Strictly negative Dirichlet
levels there give a lower bound on $\liminf d_h$ along the
convergent subsequence, and the nonpositive Neumann count gives
an upper bound on $\limsup n_h$. Indeed compactly supported
normal approximations give the first assertion by min--max.
For the second, the growing lower bound on the potential gives
tightness and local form bounds for normalized eigenvectors.
Rellich compactness on rectangles after identification of the
lengths gives orthonormal limits satisfying the limiting equations
with the Neumann cuts. These arguments apply also to subsequences
realizing the extreme counts.

For a frozen periodic wave of period $l=2\pi/\mathcal K(y)$
in these units, both counts are
$2T/l+O_y(1)$ uniformly in the initial phase. To see this take
a subinterval of $m$ full periods from crest to crest leaving
end pieces of length at most $l$. On this subinterval even and
odd reflection give the Neumann and Dirichlet spaces in the
problem on $2m$ periods. Each pair of opposite twists other
than zero and $1/2$ contributes two negative levels in each
space, since reflection interchanges them and
Proposition~\ref{thm:alltwists} gives two in each twist.
The two remaining twists contribute a bounded number even
including zero levels. The end pieces cost $O_y(1)$ by the
strip estimate and bracketing. For $w_0$ separation of
variables gives $T\mathcal K(y)/\pi+O(1)$ by \eqref{eq:gap}.
For zero or a translated pulse the nonpositive count is $O(1)$,
by Neumann cuts outside a fixed rectangle about the pulse, where
the potential is positive. The estimate is uniform even if a cut
intersects the rectangle, by comparison with the Neumann
Laplacian on rectangles of bounded side lengths.

Thus the pointwise upper and lower bounds divided by $T$ both
tend to $\mathcal K(y)/\pi$ as $T\to\infty$. The uniform bound
on the divided counts allows the same two limit passages as
in the averaging argument, proving \eqref{eq:indlaw}.
\end{proof}

In particular, if $H$ reaches $H_*$ anywhere it is identically
$H_*$, since the corresponding flux is zero. If a sequence has
index $o(1/h)$, only zero and pulse limits are possible.
The component condition is necessary. It gives no existence
assertion for a prescribed collection of arcs.

%% file: oscillation.tex
\section{Two section data and oscillation of the Neumann modes}
\label{sec:osc}
We prove Theorem~\ref{thm:osc}. Although a nonconstant
limiting wave has a translation mode, this mode vanishes on
entire normal sections. Its \emph{direction} in the normal
space extends through those sections. This allows a comparison
with scalar oscillation theory even when the limiting stress
vanishes on part of the curve.

In fact, along every subsequence of Theorem~\ref{thm:selection}
and for any indices $i=i(h)$ with $\lambda_i\to0$, we shall
prove the following refinement of \eqref{eq:ordinal} with
$\mu=\sqrt{\lambda_1(A_+)}$,
\begin{equation}\label{eq:spacing}
 \liminf h\log(\lambda_{i+2}-\lambda_i)
        \ge -\frac{\mu}2\int_{\{H=0\}}\kappa^{1/3}\dif y .
\end{equation}

We deform the linearization to a scalar periodic operator and a
positive complement. By \eqref{eq:physicalpair}, the section data
of modes near zero never vanish. Since the $i$th level stays near
zero (Lemma~\ref{lem:samelevel}), we can trace their winding number
back to the scalar problem.

\subsection{The direction of the translation mode}
We use the units of \eqref{eq:rescalecrest} for the frozen deficit
$g(x,z)$ and the original cell units for $H$. At fixed $y$,
$x=b(y)s=b(y)r/h$ in \eqref{eq:Gauss}. Let
\[
 A=-\dd_x^2+V,\qquad m_+=\sqrt{\lambda_1(A)}=\mu/\sqrt{v_0},
 \qquad m_2=\sqrt{\lambda_2(A)} .
\]
Write $\psi_+,\psi_-$ for the positive unit first normal
eigenfunctions at zero and at the positive line deficit.
For a wave or pulse let $R(z)$ be the positive unit vector in
$L^2(\dif x)$ in the direction of $g_z$, using $g_{zz}$ at
extrema. Thus $U_0=g_z=q_0 R$ with $q_0$ signed and with simple
zeros. At the two line states take $R=\psi_+,\psi_-$, respectively.

Under local convergence of translated profiles the corresponding
$R$ converge locally with all derivatives, with uniform exponential
tails in $x$. At finite extrema this follows by division by the
distance with sign, using the boundary point lemma. At the
positive line state use \eqref{eq:small} after dividing by the
amplitude, then the same division at the zeros of the sine.
At the zero state we give the tail argument since $g_z$ can be
arbitrarily small even relative to $g$.

If the distances $d_-,d_+$ to the preceding and following crests
both tend to infinity, with one infinite for a pulse, then with
$d=\min(d_-,d_+)$ we have in $L^2(\dif x)$
\begin{equation}\label{eq:direction}
 \dd_z^j g=c_g\big((-m_+)^j e^{-m_+ d_-}
            +m_+^j e^{-m_+d_+}\big)\psi_+
                      +O(e^{-(m_++c)d}),\qquad j\ge0 .
\end{equation}
This is \eqref{eq:tails} after the constant dilation in
\eqref{eq:rescalecrest}. The coefficient $c_g$ is independent
of the section, positive and bounded away from zero for long
waves and the pulse, by \eqref{eq:tailconst}.
By \eqref{eq:direction} and local estimates,
$g=O(e^{-m_+d})$ on every fixed normal strip. On the normal
tails compare $g$ with
$C e^{-c_1|x|}e^{-m_+d(z_0)}\cosh(m_+(z-z_0))$ for each $z_0$.
Thus $e^{m_+d}g$ decays exponentially in $|x|$ uniformly,
and local estimates give the same bound for $e^{m_+d}\dd_z^j g$. Within distance one of a
trough divide $g_z$ by the signed distance by integrating
$g_{zz}$. Elsewhere its leading terms do not cancel to relative
order $o(1)$. This proves the convergence of $R$, with exponential
convergence to $\psi_+$ at both pulse ends.

\subsection{A deformation on the plane}
Let $\mathfrak b$ be the form of $-\dd_z^2+A-2g$ and put
\begin{equation}\label{eq:deform}
 Jv=2\ip{v}{R}R-v,\qquad
 \mathfrak b_\eta(v)=\tfrac{1+\eta}2 \mathfrak b(v)+\tfrac{1-\eta}2 \mathfrak b(Jv),
                      \qquad 0\le\eta\le1 .
\end{equation}
Here and below this reflection acts separately at each $z$.
Write $P_\eta$ for the associated operator. The two line
operators are unchanged. If $v=qR+r$, $r\perp R$ on every
section, then
\begin{equation}\label{eq:blocks}
        \mathfrak b_\eta(v)=\mathfrak b(qR+\eta r)+(1-\eta^2)\mathfrak b(r).
\end{equation}
In particular $\mathfrak b_0$ splits, with scalar part
$\int(|q'|^2+(\|R'\|^2+\ip{(A-2g)R}{R})|q|^2)\dif z$.
For a wave or pulse, $P_\eta U_0=0$ for every $\eta$.

We record the spectral properties of this family, including
uniformity at the pulse limit.
\begin{lemma}\label{lem:deform}
On $r\perp R$ section by section, $\mathfrak b(r)\ge c\|r\|_2^2$
uniformly on the plane. For every $\eta$ the wave counts in
Proposition~\ref{thm:alltwists} hold for the deformed operator. The pulse has index and nullity $(1,1)$.
For $H\le H_*-\epsilon$, $\epsilon>0$, there is a common open
interval $(0,c_\epsilon)$ free of spectrum for all waves in all
twists, the pulse and zero.
\end{lemma}

\begin{proof}
We first obtain a uniform gap with trace constraints and
then use it to compare the deformed spectral subspaces.

\step{1}{The constrained form}
On a half-period impose $\ip{v}{R}=0$ at both ends.
Lemma~\ref{lem:trace} gives nonnegativity and kernel $\R U_0$.
On the half-line at a pulse the same holds with the one
constraint at zero. Nonnegativity follows first for compactly
supported tests by passage from long waves, correcting the
constraint by a multiple tending to zero of a fixed smooth
test. A kernel vector has $z$ derivative at that end
proportional to $R(0)$ by a boundary multiplier. Subtracting
a multiple of $U_0$ reduces the problem to Lemma~\ref{lem:convex}, since
the odd part in $x$ vanishes by Proposition~\ref{prop:tracegap}.
These statements persist for $\mathfrak b_\eta$ since $J$ preserves the
constraints and $JU_0=U_0$.

On the constrained half-period, orthogonality in the strip to
$U_0$ gives a uniform positive gap. For bounded lengths this
follows by compactness as in Lemma~\ref{lem:trace}, including
the limit of vanishing amplitude. For lengths tending to
infinity, unit vectors with forms tending to zero have bounded
gradient and normal moment $\int |x|\,|v|^2$, since the uniform lower bound on $\mathfrak b$ gives
$\mathfrak b_\eta\ge \tfrac12 \mathfrak b-C\|\cdot\|_2^2$. Any weak limit at the crest satisfies the
constraint and is orthogonal to the pulse derivative by its
strong convergence in $L^2$. The form is lower semicontinuous
there with a positive cost for lost mass. Indeed one can write
each of the two forms in \eqref{eq:deform} as a nonnegative
gradient and potential integral plus a bounded potential term
supported on a common fixed rectangle, retaining a positive
multiple of the squared norm. Local compactness also holds
after reflection by the convergence and tails of $R$. Thus
no mass can be lost, and a unit vector orthogonal to the
kernel would have zero form, a contradiction. This proves
the gap and in particular the first assertion by summing the
half-strip bounds. The line cases follow from \eqref{eq:gap}.

\step{2}{Negative and zero levels}
By \eqref{eq:blocks} the dimension of a nonpositive subspace
cannot exceed that at $\eta=1$ because $qR+r\mapsto qR+\eta r$ carries it injectively
to such a subspace for $\mathfrak b$. Even at $\eta=0$
injectivity follows from the gap on $r$. For a wave at zero twist the scalar mode $q_0$
changes sign, so the scalar form has a negative direction.
The kernel contains $U_0$. The same proof applies to the pulse
using its index one from Proposition~\ref{thm:alltwists}. At a
nonzero twist the two cut copies of $U_0$ span a zero form
space containing no nonzero operator kernel vector. Indeed
$J$ fixes these functions, and matching requires both
derivatives to agree with the prescribed twist. Projection
onto the negative space must be injective on their span.
Thus the count is also exact for nonzero twists.

\step{3}{Positive spectrum}
For a bounded family of periods away from the line limit the
third eigenvalue is bounded away from zero by continuity in
the fixed angle and twist. For periods tending to infinity,
three orthonormal modes at levels bounded above by $o(1)$
would give a three-dimensional nonpositive subspace at the
pulse. To see this, center at the crest and pass to local weak
limits. The lower semicontinuity estimate with a positive
cost for lost mass applies on the centered periods to every
combination. Thus these limits are independent and their
span is nonpositive. The same argument on the plane shows
uniform separation of the positive spectrum of the pulse as
$\eta$ varies, since the potential is uniformly positive
off a fixed rectangle. This proves the lemma.
\end{proof}

\subsection{Solutions with controlled tangential growth}
To test a mode at a specified section we may have to normalize
it where it is exponentially small. We therefore consider
solutions of $P_\eta v=0$ on the entire
plane with finite form norm on each bounded interval of $z$. Denote by $N_v(t)$ the
$L^2$ norm on $|z-t|<1$ with the whole normal line.
In the equation for $v$, expanding $JP_1J$ leaves the original
second derivatives and adds finite-rank operators on $v,v_z$
in the normal variable. Their kernels and derivatives decay
exponentially in $|x|+|x'|$, by the bounds on $R$ and integration
by parts in $x$. For example the differentiated reflection
in the tangential part gives $-2JJ'v_z-JJ''v$.
Local bounds on $N_v$ therefore give local compactness with
derivatives. Indeed testing with a squared tangential cutoff
times $v$ bounds the gradient and $\int |x|\,|v|^2$ on smaller
strips. Equivalently one uses the cutoff identity for the two
forms since $J$ commutes with the cutoff. Interior estimates
on rectangles and tangential difference quotients give the
higher bounds. For difference quotients the differentiated
potential $-2g_z$ and the extra integral operators are bounded
on the normal space. These estimates give compactness also in
the normal $L^2$ norm for the values and tangential derivatives
at each section, by the moment bounds and the one-dimensional
trace inequality.

For real fields let
\[
 q(v)=\ip{v}{R},\qquad
 p_\eta(v)=q(v)'-2\eta\ip{v}{R'},\qquad
 \mathcal P_\eta v=(q(v),p_\eta(v)).
\]
The Wronskian $\omega(u,v)=\ip{u}{v_z}-\ip{u_z}{v}$ is taken
in the normal space. Green's identity for \eqref{eq:deform}
shows that for two solutions
\begin{equation}\label{eq:wrdef}
 \omega_\eta(u,v)=\tfrac{1+\eta}2\omega(u,v)
                      +\tfrac{1-\eta}2\omega(Ju,Jv)
\end{equation}
is constant. At a wave or pulse,
$\omega_\eta(U_0,v)=q_0 p_\eta(v)-q_0' q(v)$.

\begin{lemma}\label{lem:growing}
There is a continuous positive function $\sigma$ on $[0,H_*]$
with
\[
 m_+<\sigma(0)<\min\{3/2,m_2\}
\]
such that for every frozen profile, every $\eta$ and every
nonzero real solution $P_\eta v=0$ with
$N_v(t)\le C e^{\sigma(H)|t|}$, one has
$\mathcal P_\eta v\ne0$ at every section. No such solution
satisfies $N_v(t)\le C e^{\sigma(H)t}$ on the whole line.
At $\eta=1$, writing $e$ for the normalized Gaussian of
Lemma~\ref{lem:ranksection} and $a=\ip{R}{e}$, the whole
straight segment from
\begin{equation}\label{eq:orient}
          (a q(v),a p_1(v)+a' q(v))
        \quad\text{to}\quad
          (\ip{v}{e},\ip{v_z}{e})
\end{equation}
avoids the origin.
\end{lemma}

\begin{proof}
For the two line states separation of variables suffices,
taking $\sigma(H_*)$ small by \eqref{eq:gap}. At zero take
$\sigma(0)=\nu$ just above $m_+$, possible since
$m_+^2\le3/2$ by the Gaussian test in Lemma~\ref{lem:mixture}.
The two modes there are $e^{\pm m_+z}\psi_+$.
At either line state $R$ is constant and the two maps in
\eqref{eq:orient} agree on these fields.

At all other profiles we show that zero pairing with $U_0$
implies $v\in\R U_0$ under the growth bound. This gives the
assertion about $\mathcal P_\eta$ since $q_0,q_0'$ have no
common zero. A one-sided bound implies zero pairing by letting
$z\to-\infty$. It excludes $U_0$ by periodicity or by
\eqref{eq:direction} and $\nu>m_+$.

\step{1}{At the pulse}
On either end the difference between $P_\eta$ and
$-\dd_z^2+A$ has coefficients decreasing like $e^{-c|z|}$,
as operators on $v,v_z$ in normal norm, for some fixed
$0<c<m_+$. Indeed $J$ tends exponentially with derivatives
to the reflection in $\psi_+$, which commutes with $A$.
Take $\nu<m_++c/2$. On $z>0$ write
$(-\dd_z^2+A)v=F$, where
$\|F(z)\|\le C e^{(\nu-c)z}$. We have
\[
 v(z)=d e^{m_+z}\psi_++O(e^{(\nu-c)z})
\]
with the same estimate after differentiating. In fact the
particular solution on the half-line is obtained by integrating
the whole-line kernel used in \eqref{eq:tails} against $F$
on $z>0$. It has the stated error bound by $\nu-c<m_+$.
For the homogeneous difference all growing modes except the
first are excluded since $\nu<m_2$. The same argument applies
at the other end. By \eqref{eq:direction} and \eqref{eq:wrdef}
the constant pairing is a nonzero multiple of $d$ at each
end, since $U_0$ has nonzero first decaying coefficient there.
Thus both growing coefficients vanish. Repeating the estimate
with exponent decreased by $c$ each time until negative gives
exponential decay, since the source exponent stays above $-m_+$
until then. Lemma~\ref{lem:deform} gives $v\in\R U_0$.

\step{2}{At long periods}
The same conclusion with exponent $\nu$ holds on all waves
with $0<H\le H_c$ for some $H_c>0$. Otherwise take a sequence
tending to the pulse and subtract a multiple of $U_0$ so that
$\ip{v_z}{R}=0$ at the crest $z=0$. This is possible by the
simple zero of $q_0$. Normalize at $t_j$ where
$e^{-\nu|t|}N_v(t)$ is at least half its supremum, dividing
by $N_v(t_j)$. Translation to $t_j$ gives a nonzero limit with
growth at most $2e^{\nu|t|}$ and with zero pairing. If $t_j$
stays bounded this contradicts the pulse result and the extra
condition at the crest. If $|t_j|\to\infty$, orient the new
variable in the direction of $t_j$. For every fixed $t$ the
limiting bound is $2e^{\nu t}$. A pulse or zero is the only
possible limiting profile, and both exclude this bound.

\step{3}{At bounded periods}
For $H_c/2\le H<H_*$ suppose the pairing is zero. At each
extremum $q(v)=0$. On each half-period subtract the orthogonal
projection of $v$ onto $U_0$ in the strip, calling the result
$V_1$. It is continuous across the cuts since $U_0$ vanishes
there. It satisfies the equation weakly against tests with
$q=0$ at each cut. Indeed the conormal derivative of every
subtracted multiple at a cut is proportional to $R$ by
\eqref{eq:wrdef}. By the uniform constrained gap in the proof
of Lemma~\ref{lem:deform}, for $\chi=\exp(-a_1\br{z})$,
\[
 c_0\|\chi V_1\|^2\le \mathfrak b_\eta(\chi V_1)
      =\int |\chi'|^2 |V_1|^2\le a_1^2\|\chi V_1\|^2
\]
for some $c_0>0$ and all small $a_1>0$ larger than the growth
exponent. For the first inequality, on each half-period of
bounded length $\chi$ differs relatively by $O(a_1)$ from a
constant, so the squared projection fraction onto $U_0$ is
$O(a_1^2)$. The equality uses the test $\chi^2 V_1$, first
with compact tangential cutoffs. The subtractions preserve
the growth estimate in local form norm by the bounds on the
lengths and on the normalized translation modes. Thus $V_1=0$.
The equation for $v$ across each cut gives equality of the
multipliers on adjacent intervals by the nonzero derivative
of $U_0$. This proves the assertion for a fixed sufficiently
small exponent on $[H_c/2,H_*]$. Interpolation with $\nu$ on
$[H_c/2,H_c]$ gives the required continuous function, since
for $H>0$ the argument excluding one-sided growth works at
every smaller positive exponent.

\step{4}{The two projections}
At $\eta=1$ the fields at a wave are spanned by $U_0$ and
the stress derivative at fixed $z$. The latter grows at most
linearly and has constant nonzero pairing with $U_0$ by the
stress identity. Both maps in \eqref{eq:orient} are injective on
this span, the second by Proposition~\ref{prop:twodata}. The relative sign of
their determinants is constant by continuity in section and stress.
At a crest we use $U_0$ divided by the amplitude and the amplitude
derivative as a basis. In the small-amplitude limit the maps agree
on both first harmonics by \eqref{eq:small}, so the sign is positive.
Since the maps agree on $U_0$, their matrices in a basis starting
with $U_0$ share the first column. Hence the determinant is affine
and nonzero along the segment.

At a pulse the dimension is at most two by the pairing
argument. The odd part in $x$ of every field has zero pairing
and hence vanishes. The Gaussian map is injective by
\eqref{eq:cone}, since the choice of $\gamma$ there tends to
$3/2$ at both ends. Indeed the part of the averaging measure
$R(t)\dif\eta_z(t)$ in the notation of \eqref{eq:mixture}
has mass $O(g(0,z)+\Gamma g(0,z))$, tending to zero, and
$g=0$ in Lemma~\ref{lem:ranksection} uses $\gamma=3/2$.
Thus integration of \eqref{eq:cone} is valid for growth
$\nu<3/2$. If the field space has dimension two the relative determinant sign
is positive far out on the right by the two leading terms
$U_0\sim -m_+ c_g e^{-m_+z}\psi_+$ and
$v\sim d e^{m_+z}\psi_+$ for a second field. It is therefore
positive everywhere. In dimension one the maps agree on
the entire span of $U_0$. This proves \eqref{eq:orient}.
\end{proof}

\subsection{Section estimates on the actual domain}
We construct the deformation at a solution of \eqref{eq:trueW}.
Use a fixed tube $|r|<r_0$ and set
$A_h=1+c(y)hs$ with the curvature convention of
Section~\ref{sec:phase}. Denote the normal pairing in
$A_h^{-1}\dif s$ by $(\,\cdot\,,\,\cdot\,)_h$.
There are smooth real unit sections $R_h$ in this measure,
supported in $|s|<2h^{-1/2}$, with the following property.
Whenever the profiles at $y_h\to y$ converge, in the units of
\eqref{eq:rescalecrest}, to $g$, one has, for $b=b(y)$,
\begin{equation}\label{eq:Rphys}
 R_h(y_h+ht,s)\longrightarrow\sqrt b\, R(bs,bt)
\end{equation}
locally with fixed derivatives in $s,t$ and with uniform
exponential normal tails. Here the limiting profile is obtained
from $w(y_h+ht,hs)/b^2$ by setting $x=bs$, $z=bt$.

Indeed at points spaced between $h/2$ and $h$ apart choose
frozen profiles approximating $w$ on the scaled intervals
$|t|\le3$, allowing any phase. The errors can be taken to
tend to zero uniformly on compact normal intervals and in
every fixed derivative, by Lemma~\ref{lem:box}, compactness,
and a diagonal choice. Combine the corresponding right sides
of \eqref{eq:Rphys} by a smooth partition supported on
$|t|<2$ with bounded scaled derivatives, cut off in $s$ and
normalize. On overlaps all limits agree by the continuity
proved using \eqref{eq:direction}. This proves \eqref{eq:Rphys},
also for derivatives of the partitioned functions.

In the tube use $J_h v=2(v,R_h)_h R_h-v$ and outside use
$J_h v=-v$. Apply the two weights in \eqref{eq:deform} both
to the Neumann form of $P_h(w)$ and to the squared $L^2$ norm,
with reflection $J_h$, writing $\mathfrak b_{h,\eta},\mathfrak m_{h,\eta}$ for
the results. These are closed lower bounded forms in uniformly
equivalent mass norms. In fact $J_h$ is uniformly bounded in
$L^2$ and preserves $H^1$, and the first form has weight at
least $1/2$ and potential bounded below. In the tube we may
divide both forms by $h^2$. The original gradient form becomes
\[
     \int(A_h|v_s|^2+A_h^{-1}|v_\tau|^2)\dif s\dif\tau .
\]
The choice of pairing ensures exact cancellation of the change
in the principal tangential term. The equation of a mode at
$\lambda$ thus takes the form
\begin{equation}\label{eq:localdef}
 -\dd_\tau(A_h^{-1}v_\tau)-\dd_s(A_h v_s)
     +A_h(2B_h-2w-\lambda)v
          =T_1 v_\tau+T_0 v .
\end{equation}
The $T_i$ have finite-rank normal kernels bounded, for
$|\lambda|\le C$, by $C_1 e^{-c_1(|s|+|s'|)}$ with all fixed
scaled derivatives. To verify this, expand
$\dd_\tau(J_h v)=J_h v_\tau+(\dd_\tau J_h)v$ and integrate
by parts in the mixed terms. In the normal derivative form
one integrates by parts onto the factors of the rank-one
projection. The bounds follow from \eqref{eq:Rphys},
\eqref{eq:Bplus} and the derivative estimates in
Section~\ref{sec:reference}. At each translated limit these
equations, after dilation, give the frozen deformation with
spectral parameter $\lim\lambda/b^2$.

For a nonzero real mode put
\[
 q_h=(v,R_h)_h,\qquad
 p_{h,\eta}=\dd_\tau q_h-2\eta(v,\dd_\tau R_h)_h,\qquad
                 \mathcal P_{h,\eta}v=(q_h,p_{h,\eta}).
\]
Let $a_h=G_h R_h$, which is uniformly positive by
\eqref{eq:Rphys}.

\subsection{Propagation from a marked section}
We now compare the two choices of projection. The following conclusions apply along
arbitrary sequences $h\to0$, $\lambda\to0$. For all sufficiently
late members,
\begin{equation}\label{eq:physicalpair}
 \begin{gathered}
 \mathcal P_{h,\eta}v\ne0\quad\text{everywhere},\\
 \text{at }\eta=1,\quad
 \big(a_h q_h,a_h p_{h,1}+(\dd_\tau a_h)q_h\big)
           \ \text{and }\ \mathcal G_h v
 \quad\text{lie on a segment avoiding zero}.
 \end{gathered}
\end{equation}
We prove this together with \eqref{eq:databound} and the
spacing bound in \eqref{eq:ordinal}.

\head{Local norms}
For this argument $v$ may also be a difference of solutions
at the same $h$, with the local potential $2B_h-w_1-w_2$
and no deformation. To test spacing we also allow a combination
of three orthonormal eigenfunctions at $\eta=1$ with levels
tending to zero and spread at most $e^{-C_2/h}$ for $C_2$
large. Use one of their levels in \eqref{eq:localdef}. The
additional right side has scaled $L^2$ norm at most
$C e^{-C_2/h}\|v\|_*$, where $\|v\|_*=h^{-1}\|v\|_{L^2(\Omega)}$.
In all three cases the scaled norm on $|r|>r_0/2$, including the
exterior of the tube, is bounded by
$C e^{-c h^{-3/2}}\|v\|_*$. Indeed let $\Phi$ be
$c_1 (|s|^{3/2}-(2h^{-1/2})^{3/2})_+$ truncated to a constant
of order $h^{-3/2}$ before $|r|=r_0/2$ and extended by that
constant outside. The multiplier $e^\Phi$ commutes with $J_h$,
since it is one on the support of $R_h$. Testing with
$e^{2\Phi}v$ in each of the two forms therefore costs at most
$C c_1^2|s|$ in the potential where $\Phi$ varies. This cost
is absorbed by \eqref{eq:Bplus} for small $c_1$. The negative
part is confined to bounded $|s|$, where the weight is one.
For differences the mean potential has the same lower bound
on the tails. For a combination apply the estimate to
each normalized vector.

Take the limiting $H(y)$ of Theorem~\ref{thm:selection}, using
$w_1$ for a difference. From a marked section $\tau_0$ use
the shortest distance $d_h$ on the scaled circle with length
element
\[
                  b(h\tau)\sigma(H(h\tau))\dif\tau .
\]
Denote by $N(t)$ the scaled $L^2$ norm in the tube on
$|\tau-t|<1$. Choose $t_h$ maximizing $e^{-d_h(t,\tau_0)}N(t)$.
By the exterior estimate and a covering with $O(1/h)$ strips,
\begin{equation}\label{eq:marked}
 N(t_h)\ge e^{-d_h(t_h,\tau_0)}N(t_h)
       \ge e^{-C_3/h}\|v\|_*,\qquad
 N(t_h+t)\le e^{d_h(t_h+t,t_h)}N(t_h) .
\end{equation}
Here $C_3$ can be fixed independently of the limiting function.
Choose $C_2>C_3+1$.

Translate to $t_h$ and divide by $N(t_h)$. The additional
source and the exterior norm now tend to zero. On bounded
translated intervals we have local compactness as in the
frozen problem. More explicitly, the cutoff test in the
forms bounds
$\int (|v_s|^2+|v_\tau|^2+\br{s}|v|^2)$ for the normalized
vectors in the inner tube, locally in the new tangential variable.
Use a normal cutoff equal to one for $|r|\le r_0/2$ and
commuting with $J_h$. The discarded outer mass tends to
zero. Rellich compactness and the moment bound give a
nonzero limiting field. For any smooth exponentially
localized test section $\rho$ supported in the inner tube
with uniformly bounded scaled derivatives and tails,
$(v,\rho)_h$ is bounded locally in $H^2$ in the translated
variable. This follows by pairing \eqref{eq:localdef} with
$\rho$ and using the gradient bound. Thus the projected data
converge in $C^1$ for the averages and in $C^0$ for their
derivatives, including the data of \eqref{eq:physicalpair}.

\head{The location of the maximum}
After extraction, write $y=\lim ht_h$ on the curve. In the
frozen variables the limiting field satisfies the growth
bound of Lemma~\ref{lem:growing}, by \eqref{eq:marked} and
continuity of $b,\sigma,H$. If $d_h(t_h,\tau_0)\to\infty$,
orient the variable along a shortest arc from $\tau_0$ to
$t_h$. For negative fixed $t$ the change of the distance is
then $b(y)\sigma(H(y))t+o(1)$. For positive $t$ this is an
upper bound on the change. Thus the one-sided bound of the
lemma holds on the whole line. Changing the width in the
definition of the local norms by a fixed factor costs only a
constant, by covering with translates.

For modes and the three-mode combinations this escape is impossible by Lemma~\ref{lem:growing}.
For differences $N(t_h)$ is bounded by the uniform normal
tails. If it tends to zero the two local limits coincide
and we again have the linearized equation. If it has positive
limit the field is a nonzero multiple of the difference of two
frozen profiles. Two periodic or constant profiles whose
difference tends to zero at one end are identical, by taking
simultaneous approximate periods tending to that end. Such
periods follow by taking differences in a convergent sequence
of pairs of phases. A positive periodic or positive constant
profile cannot tend to zero there. For pulses and zero, the
one-sided bound has exponent $\nu>m_+$ since $H(y)=0$.
By \eqref{eq:direction} it determines the same leading tail
coefficient in both profiles, hence they coincide, including
the translation of a pulse. This excludes escape in every case.

\head{At the marked point}
The marked section therefore remains at bounded distance.
For modes, a failure of \eqref{eq:physicalpair} there would
pass to the limit and contradict Lemma~\ref{lem:growing}.
Indeed in \eqref{eq:orient} the two coordinates acquire the
same respective positive factors for both maps, namely
$\|e^{-3x^2/5}\|_2/b$ and $\|e^{-3x^2/5}\|_2$.
For differences, vanishing limiting Gaussian data contradict
either that lemma or Proposition~\ref{prop:twodata} for a
difference of profiles. By \eqref{eq:marked} this proves
\eqref{eq:databound}, taking $C>C_3+1$ and arguing by
contradiction along a violating sequence. For three modes
as above choose a nonzero real combination with both Gaussian
data zero at the marked section. The same contradiction proves
the spacing bound. All the estimates hold for some fixed
$\delta,h_0>0$, since otherwise we could take sequences with
both tending to zero.

For \eqref{eq:spacing} we can take $C_3$ arbitrarily close
from above to
\[
             \tfrac12\int_\Sigma b(y)\sigma(H(y))\dif y ,
\]
since this is $h$ times the diameter for $d_h$.
Any $C_2>C_3$ suffices in the contradiction for three modes.
In Lemma~\ref{lem:growing} we can let $\nu\downarrow m_+$,
decrease $H_c$ to zero and take the small exponent on
$[H_c,H_*]$ tending to zero. Bounded convergence and
$b m_+=\mu\kappa^{1/3}$ give \eqref{eq:spacing}.

\subsection{Preservation of the eigenvalue number}
We can now count turns of $\mathcal P_{h,\eta}v$ along the
curve. It remains to justify that a given eigenvalue number
stays within the range of \eqref{eq:physicalpair}. Write
$\lambda_i(\eta)$ for the ordered levels of the deformed
forms with mass $\mathfrak m_{h,\eta}$. They are continuous by min--max.

\begin{lemma}\label{lem:samelevel}
If $h\to0$ and $\lambda_i(1)\to0$, allowing $i$ to vary, then
$\sup_{0\le\eta\le1}|\lambda_i(\eta)|\to0$.
\end{lemma}

\begin{proof}
We use the index density for negative thresholds and the
gap of the frozen problems for positive thresholds.

\step{1}{Density at zero}
Pass to a subsequence as in Theorem~\ref{thm:selection}.
For any $\eta_h\to\eta$ and any thresholds tending to zero,
the number of levels below the threshold, times $h$, tends
to $\pi^{-1}\int_\Sigma\mathcal K$. The same holds with
equality included. This is the bracketing proof of
\eqref{eq:indlaw} with Lemma~\ref{lem:deform}. Indeed the
reflection $J_h$ respects tangential cuts and acts by $-1$
near the normal cuts. On strips of fixed scaled length
$\mathfrak b_{h,\eta}\ge \tfrac12 \mathfrak b_{h,1}-C \mathfrak m_{h,1}$, so the same
compactness and $C(1+T)$ bound on counts apply. For the
upper bound one can use lower semicontinuity of the two
forms on each limiting nonpositive space, with strong mass
convergence by confinement. For the lower bound compact
tests converge in both forms by \eqref{eq:Rphys}. The frozen
reflections in $z$ about the extrema commute with $J$. Thus
the full-period argument by even and odd extension still
applies. For the pulse the counts on strips are bounded
independently of length and position by positivity off a
fixed interval in $z$. The line operators are unchanged.
In particular
\[
                h\,i\longrightarrow \pi^{-1}\int_\Sigma\mathcal K .
\]

\step{2}{An arc of positive stress}
If $H>0$ on an arc, the limiting upper bound for the count
at any fixed threshold $-\epsilon<0$ is strictly smaller.
On a closed subarc of positive length with $H>0$ and
$H<H_*$, the second twisted level is above $-\epsilon$
for an open interval of twists around zero of uniform
positive length. This follows from continuity on the compact
range of profiles, including the dilation by $b(y)$. Thus
in the reflected problems on $2m$ periods a positive fraction
of the $2m$ twists contributes at most one nonpositive mode
at this threshold instead of two. Bracketing as in
\eqref{eq:indlaw}, with the nonpositive count relative to
$-\epsilon$ for the upper bound, gives the strict decrease.
At $H\equiv H_*$ the same decrease follows by separation
in the line operator. In this case the limiting lower bound
at any small fixed $\epsilon>0$ is also strictly larger by
the first normal mode. These arguments exclude convergence
of $\lambda_i(\eta_h)$ to the respective thresholds, using
$\pm\epsilon/2$ for the comparisons if necessary.

\step{3}{Profiles away from the lower line}
If $\max H<H_*$, no levels can tend to a sufficiently small
fixed positive $\epsilon$. In fact translate a unit mode
to a strip of maximal $N(t)$, with no distance weight.
The compactness proof for \eqref{eq:marked} gives a nonzero
field with uniformly bounded local norms at frozen level
$\epsilon/b^2$. This is impossible by the common gap in
Lemma~\ref{lem:deform}. Indeed we multiply a limiting field
by $\chi(z/T)$, where $\chi$ is smooth, is one near zero and
has compact support. The commutator has $L^2$ norm $O(T^{-1/2})$,
since local form norms are bounded, $J$ commutes with this
cutoff and the additional terms have at most one derivative.
The cutoff field has norm bounded away from zero. For waves apply the twisted gaps
on an integer multiple of the period containing the support,
and for a pulse or zero apply the gap on the plane directly.
If $H\equiv0$ this proof excludes convergence to any
sufficiently small fixed negative threshold as well, by
the simple negative pulse level uniformly separated from
zero. Its separation follows by a fixed negative scalar
test in $\mathfrak b(qR)$.

These alternatives exhaust all cases since $H$ takes the
value $H_*$ only if constant at that value. If the claimed
uniform convergence failed, continuity in $\eta$ would
give a sequence at one of the excluded thresholds.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:osc}]
We identify the scalar levels at $\eta=0$ and transport their
winding numbers to $\eta=1$.

\step{1}{The scalar operator}
At $\eta=0$ the forms and masses split on $v=qR_h+r$,
where $(r,R_h)_h=0$ and $r$ includes the exterior. The
$r$ block has a uniform positive gap. To prove this, localize
by a smooth normal partition of squares on the fixed tube
and exterior, constant on the support of $R_h$, at cost
$O(h^2)$ in the original form on $r$. The exterior is
positive. In the tube localize in $\tau$ on intervals of
length $T$, at cost $O(T^{-2})$. On such intervals with
Dirichlet ends the gap for each fixed $T$ is at least half
the uniform frozen gap in Lemma~\ref{lem:deform}, with the
minimum dilation factor included, for all small $h$.
Otherwise form compactness as in the proof of
Lemma~\ref{lem:samelevel} gives a violating vector on a
frozen interval, which extends by zero and is orthogonal
to $R$ at every section. Taking $T$ large proves the claim.

The $q$ block is a scalar periodic Sturm--Liouville form
with smooth positive mass and leading coefficient one.
The mixed term $q q'$ can be integrated by parts.
Its $i$th eigenfunction has $2\lfloor i/2\rfloor$ simple
zeros. Indeed one can deform its potential and mass to zero
and one, respectively. The count is constant along each
ordered level since the pair of value and derivative never
vanishes, by ODE uniqueness. At a multiple eigenvalue the
count is constant on the unit sphere of real eigenfunctions
by connectedness. Continuity of the count along ordered
levels follows by compactness of normalized eigenvectors
at every parameter. At constant coefficients the count
follows by Fourier series.

\step{2}{Winding numbers}
Take any sequence $\lambda_i(1)\to0$. By
Lemma~\ref{lem:samelevel} the level starts in the scalar
block at $\eta=0$ and \eqref{eq:physicalpair} applies along
the entire deformation. The winding number about zero of
$\mathcal P_{h,\eta}v$ is constant along the ordered level.
Indeed at fixed $h$ the same unit-sphere argument applies,
using compactness in the projected data from the equation,
and the two signs of a simple mode have the same winding.
At $\eta=0$ the pair is $(q,\dd_\tau q)$. At $\eta=1$ the
triangular change with positive diagonal in
\eqref{eq:physicalpair} preserves winding, which is therefore
also the winding of $\mathcal G_h v$. For any real periodic
function $f$ with only simple zeros, the winding of
$(f,f')$ equals minus half their number, by counting
crossings of the positive vertical ray. This proves the zero
count along every such sequence and hence for a fixed
sufficiently small window.

\step{3}{A level in the window}
Along any sequence of nonzero deficits, Lemma~\ref{lem:box}
gives a nonzero local limit after extraction, by centering at
the sections nearest their maxima. Its linearization $P$ has a
nonzero bounded null solution, the tangential derivative for
a wave or pulse, or a first normal eigenfunction times a
harmonic of frequency $k_*$ at $w_0$ in the original cell units.
Cut off first on long tangential intervals as in
Lemma~\ref{lem:samelevel}, then on the normal tails. Thus, for
each $\epsilon>0$, there is a nonzero smooth compactly supported
$\phi$ with $\|P\phi\|_2<\epsilon\|\phi\|_2$.
Transplant this test at the same moving sections. If their
slopes tend to $\kappa$, then local convergence gives
\[
 \limsup_{h\to0}\dist(0,\operatorname{spec}P_h(w))
       \le \kappa^{2/3}\epsilon
\]
on the extracted subsequence. Since $\epsilon$ is arbitrary,
no sequence with $w\ne0$ can miss the window.
\end{proof}

%% file: crestbounds.tex
\section{The two signs in the dilation test}\label{app:signs}
We prove Lemma~\ref{lem:sign} in the units of
\eqref{eq:rescalecrest}. The proof uses differential inequalities on
the tail. On the bounded part it uses bounds on three real numbers
and a rational subdivision. We specify all tests and stopping
counts so that the calculation is reproducible without a numerical
solution of the differential equation. The exact algebra and
subdivision are implemented in \texttt{crest\_moments.py}
and \texttt{crest\_boxes.py}.

\subsection{Moments and the central slope}
For a completely monotone function $h$ in the sense of
Lemma~\ref{lem:cm}, let $\mathcal M(t^j)=\Gamma^j h$ at a
fixed point. We use $\mathcal M(P^2),\mathcal M(tP^2)\ge0$ for
real polynomials $P$. Here is a direct proof. With
$\sigma=s^2/2$, define a functional on polynomials of $y$ by
$y^i\mapsto h(\sqrt{2(\sigma+i\epsilon)})$, $\epsilon>0$.
Its values on $y^i(1-y)^j$ are nonnegative by iterated integration
of the signed derivatives. It is nonnegative on every polynomial
nonnegative on $[0,1]$, by applying it to the Bernstein polynomials
of that polynomial. For a monomial of fixed degree these converge
coefficientwise with bounded degree, as follows by expanding powers
in falling factorials. Substitution of $t=(1-y)/\epsilon$ followed by
$\epsilon\downarrow0$ gives the two assertions by finite
differences. In particular $\Gamma h/h$ is nonincreasing for $h>0$.

Write $x=s^2$, $U_1=-\Gamma V$, and set
\[
 a=g/f,\qquad b=\Gamma k/k,\qquad l_1=\Gamma g/g,\qquad c=k/f.
\]
All four functions are nonincreasing by Lemma~\ref{lem:cm}.
The moment bounds for $f$, the comparison of $k$ with $f$ and
the signs for $g-k$ give
\begin{equation}\label{eq:ratioineq}
 l_1\ge a,\qquad b\ge a,\qquad 0<c\le a,\qquad bc\le a l_1 .
\end{equation}
Since $f''=Vf-f^2+k$,
\begin{equation}\label{eq:ratioid}
 f=V+a+c-xa l_1,\qquad xa^2>V-2f/3 .
\end{equation}
Indeed $f''/f=-a+xa l_1$ and
$(f'^2-Vf^2+2f^3/3)'=2kf'-V'f^2<0$ and the expression
tends to zero.

The moments of $U_1$ at the origin of orders zero through four
are, in order,
\[
 \tfrac12,\quad d=\tfrac13(4/v_0^3-\tfrac12),\quad
 e=\tfrac15(\tfrac14-d),\quad j=\tfrac17(3d/2-e),\quad
 (2e+3d^2-j)/9 .
\]
These follow from $(\Gamma^m V'')(0)=-(2m+1)(\Gamma^{m+1}V)(0)$
and \eqref{eq:rescalecrest}. The two nonnegative determinants
of orders two (starting at moment one) and three (starting at zero)
are
\[
 \frac{568d^2+36d-7}{2800},\qquad
 \frac{173-392000d^4-60032d^3-5616d^2-536d}{1176000}.
\]
Thus $1/12<d<1/10$. Taylor's formula with the derivative signs,
and $\Gamma U_1/U_1\le2d$, give, for $0\le x\le3$,
\begin{equation}\label{eq:vbox}
 \begin{split}
 1+x/4-x^2/80&\le V\le1+x/4-x^2/128,\\
 U_1&\ge (1-x/10)/2,\qquad V''\ge (1-x/5)U_1 .
 \end{split}
\end{equation}
For the upper bound use $V\le1+x/4-dx^2/8+ex^3/48$ and
$e\le1/30$. We also have $V\le1+x/4$ globally.

We need an upper bound for $p=a(0)$, independent of the wave.
Put $M=f(0)$ and $t=k(0)/g(0)$. By \eqref{eq:ratioid},
$M=1+(1+t)p>3/2$, whence $p>1/4$ since $t\le1$. We claim
\begin{equation}\label{eq:central}
             p<5/3,\qquad M<13/3,\qquad G_0=Mp<65/9 .
\end{equation}
Suppose $v=1/p\le3/5$. Normalize the moments of $f$ by $Mp^i$
at order $i$, writing the first five as $(1,1,r,J,R)$.
For $k$ divide by $Mp^{i+1}$ and write $(t,S,C,T_3)$.
Let $F=M/p=v+1+t$, $D=2F-v$, $u=v^2/2$, $G=dv^3$,
$E=ev^4$. Applying $\Gamma^i$ to the equation for $f''$ at zero
for $i=1,2,3$ gives
\begin{equation}\label{eq:mrec}
 \begin{aligned}
 3r &=D+u-S,\\
 5J &=Dr+2F+2u+G-C,\\
 7R &=DJ+6Fr+3ur+3G+E-T_3 .
 \end{aligned}
\end{equation}
Here $r\ge1$ and $S\ge t$ by \eqref{eq:ratioineq}. For the
normalized moments of $k$ and $g-k$ the tests
$y(y-3/2)^2$ and $(y-9/4)^2$, respectively, give
\[
 T_3\ge3C-\tfrac94 S,\qquad
 J-C\ge\tfrac92(r-S)-\tfrac{81}{16}(1-t).
\]
For $f$ use $(y^2-B y+A)^2$ with $B=10/3$, $A=13/6$. Then
\[
                0\le R-2BJ+(B^2+2A)r-2BA+A^2 .
\]
Substituting the lower bound on $T_3$ and eliminating $C$
in \eqref{eq:mrec} cancels $3G$ and leaves a negative
coefficient $(D+15)/7-2B$ of $J$. Hence
\begin{align}
 J_0 &=\big(Dr+2F+2u+\tfrac92(r-S)-\tfrac{81}{16}(1-t)\big)/6
       \le J,\notag\\
 0&\le \big((D+15)J_0+6Fr+3ur+v^4/20
          -3(Dr+2F+2u)+\tfrac94 S\big)/7\notag\\
 &\hspace{12mm}{}-2BJ_0+(B^2+2A)r-2BA+A^2 .\label{eq:cubepoly}
\end{align}
Since $(1-t)+(S-t)\le v+u\le39/50$, these parameters are covered
by $v=3z/5$, $t=1-39y/50$, $S=t+39(1-y)w/50$ on the unit cube.
After substitution of $r$ from \eqref{eq:mrec}, the last bound in
\eqref{eq:cubepoly} is impossible. Writing the right side as
$\sum_{\beta}c_\beta z^{\beta_1}y^{\beta_2}w^{\beta_3}$
of multidegree $N=(4,3,1)$, we find that the largest of the
forty Bernstein coefficients is
\[
 \max_{0\le\alpha\le N}
 \sum_{\beta\le\alpha} c_\beta
       \prod_{i=1}^3 \frac{\binom{\alpha_i}{\beta_i}}
                            {\binom{N_i}{\beta_i}}
                 =-\frac{1271}{787500}.
\]
The Bernstein basis is nonnegative and sums to one. This proves
\eqref{eq:central}.

\subsection{Bounds away from the origin}
We transfer the central estimates to the point of evaluation.
By the first equation of \eqref{eq:mrec} (valid for all $p>0$)
and $b(0)\ge p$,
\[
 3l_1(0)=2M-1+1/(2p)-t b(0)
                  \le M+p+1/(2p)\le 1+3p+1/(2p).
\]
Consequently
\begin{equation}\label{eq:ellbox}
  l_1\le\min\{21/10,\max(5/4,9/8+7G_0/50)\},\qquad
  G_0\le af\exp(21x/20).
\end{equation}
Indeed the last upper bound for $3l_1(0)$ is convex in $p$,
giving $l_1\le21/10$ on $[1/4,5/3]$ and $l_1\le5/4$ on
$[1/4,2/3]$. On $[2/3,5/3]$ the difference
$9/8+7Mp/50-(M+p+1/(2p))/3$ is smallest at $M=1+2p$.
There the difference times $p$ is
\[
       p(19/24-43p/50+7p^2/25)-1/6>0.
\]
The least cubic Bernstein coefficient on the two subintervals
split at $7/6$ is $37/2160$. The last estimate
in \eqref{eq:ellbox} follows by integrating $g'/g=-s l_1$.

For $b$, use \eqref{eq:b0} and test the first eigenvalue with
$\exp(-\omega s^2/2)$. Since $a\le p$,
$f\ge M\exp(-px/2)$. Thus
\[
 b\le b(0)\le\frac{\omega}{2}+\frac{1}{8\omega}
          +2M\left(1-(1+G_0/(2\omega M))^{-1/2}\right).
\]
Taking $\omega=1,5/2$, respectively, gives
\begin{equation}\label{eq:bbox}
              b\le\min\{5/8+G_0/2,(153+13G_0)/100\}.
\end{equation}
For fixed $G_0$ the right side of the Gaussian bound is
nondecreasing in $M$ by concavity of $1-(1+y)^{-1/2}$.
For the first estimate use the tangent at $G_0=0$. For the
second take $M=13/3$ and the tangent at $G_0=65/9$, with
slope $3\sqrt3/40<13/100$ and intercept
$299/30-39\sqrt3/8<153/100$.

\subsection{Derivative tests and the tail}
We now write both derivatives in Lemma~\ref{lem:sign} in terms
of \eqref{eq:ratioineq}. Put
\[
 Z=2V+xU_1,\qquad J_c=Z-5f/4-1/2+V/(4f),\qquad
 P=3/4-xa-1/(4f).
\]
Differentiation, using $-A_fT=(Z-5f/4)f+11k/4+sk'+(V-2f)/4$
and $b'\le0$, gives
\begin{align}
 \frac{k}{sf}(T/k)' &= V-f+c-7a/4+bP,\label{eq:Rtest}\\
 \frac{k}{sf}(-A_fT/k)' &\ge
 3U_1+V''+\frac54 af+\frac{U_1+Va}{4f}
                         +J_c(b-a)-2bc .\label{eq:Dtest}
\end{align}
For $P\le0$ the right side of \eqref{eq:Rtest} is at most
$V-f-xa^2-a/(4f)<0$ by \eqref{eq:ratioid}.

Suppose $x\ge3$. Then $f\le V+2a-xa^2\le V+1/x$.
Since $V\ge V(\sqrt3)\ge131/80$, \eqref{eq:ratioid} gives
$xa^2>(V-2/x)/3>9/(16x)$, so $P<0$.
Also
\[
                 a\le\sqrt{V/x}+3/(4x).
\]
Indeed $r=sa$ satisfies $r'\ge r^2-r/s-V$, while for
$R=\sqrt V+3/(4s)$ one has
$R^2-R/s-V-R'\ge9/(16x)$ by $sV'\le V$. A positive
difference $r-R$ would have derivative at least $(r-R)^2$ and
blow up at finite distance.

Since $xU_1=sV'$ increases and is at least $21/20$ here,
\[
 J_c-2a\ge 3V/4+xU_1-1/2-81/(20x)>0.
\]
We used $f\le V+2a-xa^2$ and minimized the resulting quadratic
in $a$. By \eqref{eq:ratioineq} and the arithmetic-geometric
mean inequality, the right side of \eqref{eq:Dtest} is at least
\[
                         3U_1+a(\sqrt{5V/4}-2a).
\]
On $3\le x\le4$ we have $a<1.02$ by $V\le1+x/4$,
$\sqrt{5V/4}>1.42$ and $3U_1\ge63/80$, which suffice.
On $x\ge4$ we have $a<1$ and
$2a-\sqrt{5V/4}\le3/(2x)$, so this bound is again positive.

\subsection{Rational verification on the bounded interval}
It remains to check $0\le x\le3$. We detail the finite calculation,
including the enclosure of the last two terms in \eqref{eq:Dtest}.
Throughout, terminating decimals denote rationals. Write the box
of possible values of $(x,a,f)$ as
$[x_-,X]\times[a_-,A]\times[f_-,F]$ and set
\[
 E(t)=\sum_{i=0}^{11}\frac{t^i}{i!}+\frac{4t^{12}}{3\cdot12!}.
\]
For $0\le t\le63/20$ this majorizes $\exp(t)$ since the ratios
after the term of degree twelve are at most $1/4$. Use
\[
 v=1+x_-/4-x_-^2/80,\quad V^*=1+X/4-X^2/128,\quad
 u=(1-X/10)/2 .
\]
By \eqref{eq:vbox}, $v\le V\le V^*$, $U_1\ge u$. Discard
the box if $XA^2+2F/3<v$. Next put
\[
 C=\min\{A,\max(F E(AX/2)-1-a_-,\, F E(5X/6)-8/3)\}.
\]
Indeed $c\le c(0)=M-1-p\le f\exp(px/2)-1-p$.
The maximum of this convex function of $p$ on $[a,5/3]$ is at
an endpoint, so $c\le C$. Discard the box if
$C<\max(0,f_--V^*+x_-a_-^2-A)$ by \eqref{eq:ratioid}.
For each remaining box calculate
\begin{align*}
 G&=\min(65/9,AF E(21X/20)),\\
 B&=\min((153+13G)/100,5/8+G/2),\\
 H&=\min(21/10,\max(5/4,9/8+7G/50)),\\
 Y&=\min(AH,(V^*+A+C-f_-)/x_-).
\end{align*}
Omit the quotient in $Y$ when $x_-=0$. Equations
\eqref{eq:ratioineq}, \eqref{eq:ratioid}, \eqref{eq:ellbox}
and \eqref{eq:bbox} give $b\le B$, $bc\le a l_1\le Y$.
For $P^*=3/4-x_-a_--1/(4F)$ the first test is
\[
                 P^*\le0\quad\text{or}\quad
                 V^*-f_--3a_-/4+B P^*<0.
\]
Either alternative gives the required strict sign in \eqref{eq:Rtest}.

For the second test set
\begin{align*}
 J_*&=2v+x_-u-5F/4-1/2+v/(4F),\\
 D_*&=(4-X/5)u+5f_- a_-/4+(u+va_-)/(4F).
\end{align*}
The test is $D_*+D_1>0$, with
\[
 D_1=\begin{cases}
 J_*(B-a_-)-2\min(Y,CB),& J_*<0,\\
 -2\min(Y,CA),& J_*\ge2C,\\
 J_*(b_*-A)-2\min(Y,Cb_*),&0\le J_*<2C,
 \end{cases}
 \qquad b_*=\max(A,\min(B,Y/C))
\]
where $b_*$ is used only in the last case. Here $J_c\ge J_*$
and $D_*$ bounds the first four terms of \eqref{eq:Dtest}
from below. When $J_*\ge0$ the last two terms are at least
$J_*\max(0,b-A)-2\min(Y,Cb)$. This piecewise linear function
has the stated lower bounds on $[0,B]$, also when $B<A$.

Start at depth zero with $[0,3]\times[0,5/3]\times[0,13/3]$.
At depth $d$ stop on either discard, in the indicated order, or
if both tests pass. Otherwise bisect coordinate $1+(d\bmod3)$
at its midpoint and apply the same rule to both closed halves.
With exact rational arithmetic there are $39191$ nodes. The leaf
counts in order are $172$, $1098$, $18326$, and the greatest
depth is $28$. Thus the calculation covers the full box and
proves Lemma~\ref{lem:sign}.

%% file: sectionbounds.tex
\section{Verification of the normal form inequalities}\label{app:sections}
We prove Lemma~\ref{lem:ranksection} by enclosing a curve of
normal potentials. The calculation has just one continuous
parameter, the Gaussian rate $t$. We give the rational tests,
including the estimates between mesh points in both variables.

\subsection{Reduction to intervals of rates}
By evenness we work on $s\ge0$ with the Neumann form domain.
The projection $\Pi$ is now given by $E=e^{-3s^2/5}$ normalized
on this half-line. Write $K=21/10$ and
\[
    B=\int_0^\infty E^2\dif s=\sqrt{5\pi/24},\qquad
                         3/4<B<81/100 .
\]
For $g=e^{-ts^2/2}/R(t)$, the Gaussian integrals and
\eqref{eq:Vbounds} give
\begin{equation}\label{eq:aover}
             \ip{A_g e}{e}
      \le\frac{409}{240}-\frac{2}{R(t)}
                                     \sqrt{\frac{12}{12+5t}} .
\end{equation}
In \eqref{eq:aover} and below $e=E/\sqrt B$ on the half-line.

On $[u,v]\subset[0,32]$ take lower and upper bounds
$R_-,R_+$ in \eqref{eq:budget} by bounding its three terms
separately. For the last term use the two endpoints and
$31/60$ if present, since its derivative vanishes only there.
We require $R_->1/6$. With $P=10^6$ put
\[
 M=\lceil P/R_-\rceil/P,\qquad
 a_+=409/240-(2/R_+)\sqrt{12/(12+5v)}
\]
using a lower bound for the square root. Choose
\begin{equation}\label{eq:choosegamma}
 \gamma=\frac1{2000}\left\lceil2000\max\left\{
  \frac{K^2+a_+}{2K}+\frac1{200},\ \frac1{20},\
                 \min\{3/4,3u/5-1/10\}\right\}\right\rceil .
\end{equation}
The end interval $[32,\infty)$ and $g=0$ use
$u=32$, $M=17/4$, $\gamma=3/2$. Indeed on this ray
$R\ge(32-11/5)/125-128 e^{-192}>4/17$.
In all cases $M\le6$, $1/20\le\gamma\le3/2$ and the first
inequality of \eqref{eq:ranksection} holds with margin at
least $1/100$. It remains to verify the second inequality
with $g$ replaced by the upper bound $M e^{-u s^2/2}$.

\subsection{A lower bound on the form domain}
Take $J=96$, $N=6J$, $s_j=j/J$ for $0\le j\le N$.
Let $V_j$ be the floor of $P$ times the lower bound in
\eqref{eq:Vbounds} at $s_j$, using the lower enclosure of
the square root specified below. Let $T_j$ denote an upper
bound for $e^{-u s_j^2/2}$. Form the integers
\begin{equation}\label{eq:Mj}
 m_j=V_j-\lceil P(\gamma^2+1/50)\rceil-\lceil2P M T_j\rceil .
\end{equation}
We check $-14P\le m_j\le6P$ and $m_N>0$.
Since $V$ and $-M e^{-u s^2/2}$ are increasing for $s>0$,
$m_j/P+1/50$ bounds $V-2g-\gamma^2$ from below on the
element starting at $s_j$ and for $j=N$ on the whole tail.

Replace $E$ by the linear interpolant $E_J$ of $e_j/P$,
extended by zero past the mesh. Here $e_N=0$ and the other
$e_j$ are floors of $P$ times lower bounds on $E(s_j)$.
The nodal errors are at most $2/P$ by direct enclosure.
Since $|E''|\le2$ the error on the mesh is at most
$2/P+1/(4J^2)$, and $\int_6^\infty E^2\le e^{-216/5}/(72/5)$.
Hence $\|E-E_J\|_2<10^{-4}$. In the rank term we may therefore
use
\[
     C\,\ip{E_J}{\,\cdot\,} E_J,\qquad
          C=(K+\gamma)^2/(81/100)
\]
on real functions, losing at most $1/250$ times the squared
norm. Indeed first decrease the multiplier using $B<81/100$,
then use the norm estimate for the difference of two outer
products. This estimate includes the omitted half-line.

On $[0,6]$ let $T$ be multiplication by $m_j/P$ on element
$j$ plus this rank term. Its norm is at most 28. We verify
on the continuous piecewise linear space that
\begin{equation}\label{eq:fe}
                      \|l'\|_2^2+\ip{T l}{l}>0\qquad(l\ne0).
\end{equation}
For arbitrary $v\in H^1(0,6)$ write $v=l+r$ using its nodal
interpolant. Then $\ip{l'}{r'}=0$ and
$\|r'\|_2^2\ge9J^2\|r\|_2^2$ by the Dirichlet inequality on
each element. The cost of dropping $r$ from the left side of
\eqref{eq:fe}, including both mixed terms, is at most
\[
     \frac{28^2}{9J^2-28}\|l\|_2^2 .
\]
More precisely, to obtain a bound against $\|v\|_2^2$ directly,
use
$\ip{Tv}{v}=\ip{Tl}{l}+2\ip{Tv}{r}-\ip{Tr}{r}$.
Completing the square gives the same bound with $\|v\|_2^2$
in place of $\|l\|_2^2$. Since
$28^2/(9J^2-28)+1/250<1/50$, the reserve in \eqref{eq:Mj}
suffices also after separating the tail at 6. This proves a
strict uniform lower bound.

\subsection{The finite arithmetic}
The matrix of \eqref{eq:fe} is tridiagonal plus a rank term.
Represent the latter by adjoining one row and column, with last
diagonal $-1/C$ and last column the moments of $E_J$ against
the nodal basis. Positivity in \eqref{eq:fe} is equivalent to
exactly one negative and no zero eigenvalues of this bordered
matrix. Multiply it by $6JP$ and round its last diagonal down
to $-\lceil6JP/C\rceil$. This decreases the rank term after
elimination, so checking the rounded matrix suffices.

On each element $j$ add to both incident diagonals
$6J^2 P+2m_j$ and to the two symmetric off-diagonal entries
$m_j-6J^2P$. Add $2e_j+e_{j+1},e_j+2e_{j+1}$ to the two
incident border entries. Starting with
\[
 d=1,\qquad f=-\lceil6JP/C\rceil,\qquad
                        d_-=f_-=r=0,
\]
visit the nodes from left to right. With diagonal $a$, border
entry $b$ and preceding off-diagonal $c$ (zero at the first
node), update simultaneously by
\begin{equation}\label{eq:bord}
 \begin{split}
 d_{\rm new}&=a d-c^2d_-,\qquad
 f_{\rm new}=a f-c^2 f_- - b^2 d+2bc r,\\
 r_{\rm new}&=b d-c r,\qquad (d_-,f_-)_{\rm new}=(d,f).
 \end{split}
\end{equation}
Here $d,f$ are the determinants of the visited tridiagonal
block and its bordered version. The last entry of the adjugate
of the tridiagonal block times the border column is $r$.
Expansion at the added node gives \eqref{eq:bord}. We require
all $d\ne0$, at most one sign change of $d$ starting from one,
and final $f<0$. These give exactly one sign change including
the last determinant, as required by symmetric elimination.

For reproducibility the following rounding conventions specify
the whole finite test. Use $D=10^{22}$. Enclose square roots
by adjacent multiples of $1/D$ using integer square root.
For $e^{-x}$ start from
\[
     1-x/2^{24},\qquad (1+x/2^{24})^{-1}
\]
rounded outwards on this same mesh. Square 24 times, rounding
outwards after each operation. All arguments here lie in
$[0,1000]$. For the sequence $e^{-u s_j^2/2}$ start with
$y=1$, $r$ enclosing $e^{-u/(2J^2)}$ and $c$ enclosing $r^2$.
Record $y$, then repeat $(y,r)\gets(yr,rc)$ rounding each
product outwards. For the nodal data use $u=6/5$.
All remaining operations are rational with the indicated floors
and ceilings.

Beginning with $[0,32]$, bisect an interval whenever the bounds
or determinant test fail. The test gives 50 final intervals,
of maximum bisection depth 11, and passes separately on
$[32,\infty)$. These counts include all endpoints, where either
adjacent choice works. The arithmetic can be reproduced with
\texttt{section\_cone.py}. This proves Lemma~\ref{lem:ranksection}.

%% file: periodbounds.tex
\section{Polynomial bounds for the branch at prescribed frequency}
\label{app:period}
We prove Lemma~\ref{lem:trials} in the units and norms of
Section~\ref{sec:period}. The finite calculation uses the integer
coefficients in the accompanying file \texttt{wave.txt}, of
SHA-256 digest
\[
\begin{gathered}
 \texttt{5c9cf2d0de7c0bf4f15db1829ac1bfff}\\
 \texttt{c9c5049f600cdd8d9f9bda1ae375e73c}.
\end{gathered}
\]
The verifier \texttt{period\_check.py} reads these coefficients
directly. Polynomial multiplication, integration
of monomials against cosines and symmetric elimination suffice.
In particular the frequency intervals enter the tests by bounds
on coefficients over the entire interval.

\subsection{Coefficients and norms}
Write $x=s/9$. On $0\le x\le1$ an array $a$ of integers denotes
\begin{equation}\label{eq:trialfile}
 10^{-14}\sum_{p\ge0,\ i,j\in\Z}
     a_{p,|i|,|j|}\tau^p \exp\big(\ii(i\pi x+j\alpha)\big),
                          \qquad -1\le\tau\le1 ,
\end{equation}
with missing entries zero. Indices start at zero. Each line of
the file is a list, with nested arrays in the indicated order.
Line one contains one vector $d_i$, representing $d$ by
\eqref{eq:trialfile} with $p=j=0$. Use the trial upper profile
\[
     p_+(s)=9(1+x^2)/2+d(s)\quad(0\le s\le9),
              \qquad p_+(s)=s\quad(s>9) .
\]
Line two contains $X,Y$ and a vector for $\lambda$ with $i=j=0$,
using $\tau=10t-1$. The other lines contain $a,b,U$ where
$k=[a+b+(b-a)\tau]/2000$. The successive endpoints in units of
$10^{-3}$ are
\[
 \begin{gathered}
 1620,1613,1605,1595,1580,1560,1535,1500,1455,1400,1340,1260,\\
 1160,1060,960,860,770,690,620,550,490,435,390,350,320 .
 \end{gathered}
\]
The functions $d,X,Y,U$ are continued by zero beyond $s=9$.
The endpoint sums at $x=1$ vanish coefficientwise, by substitution
of $(-1)^i$. For the last $U$ at $\tau=1$ the sums with $(-1)^j$
at $\alpha=\pi$ vanish as well. Since the derivatives at the
cuts vanish, these extensions have two local weak derivatives in
$L^2$. The harmonic restrictions are checked on the coefficients,
using $\tau=-1$ at $t=0$.

For a sup bound sum absolute coefficients, including any factors
$x^{2r}$ at cost one. For an $L^2$ bound sum over $p$ the norms
of the coefficients of $\tau^p$. To compute each squared norm
use ordinary products of the symmetric Laurent series, keeping
only angular index zero, with normal moments $9M_{r,i}$, where
\begin{equation}\label{eq:trigint}
 \begin{aligned}
 M_{r,i}&=\int_0^1 x^{2r}\cos(i\pi x)\dif x,&
 M_{r,0}&=1/(2r+1),\qquad M_{0,i}=0\quad(i\ne0),\\
 M_{r,i}&=\frac{2r}{(i\pi)^2}
       \left((-1)^i-(2r-1)M_{r-1,i}\right)
                  &&(r\ge1,\ i\ne0).
 \end{aligned}
\end{equation}
The recurrence follows by integrating twice. Use $0\le r\le4$.
For lower norm bounds on $U$ subtract the norm bound of the
positive powers of $\tau$ from the constant coefficient norm.
Single pure trigonometric norms use exact rational squares.

In these rules use a lower bound for $\pi^2$ with error at most
$10^{-56}$, obtained by squaring a lower bound from the first
50 terms and next-term errors for
$16\arctan(1/5)-4\arctan(1/239)$, and rounding down to 57
decimals. Floor the resulting moments to 44 decimals, allowing
$2\cdot10^{-44}$ absolute error in either direction.
Indeed at each recurrence step one may propagate the previous
error $E$ to
\[
 [2r(2r-1) E/9+|a|10^{-56}/81]/i^2
\]
where $a$ is the computed numerator including $2r$, before
flooring at the end. This stays below $10^{-44}$ starting at
zero. For a positive rational radicand $X$ use the upper bound
$10^{-22}(1+\lfloor\sqrt{\lfloor 10^{44}X\rfloor}\rfloor)$,
and use zero for $X=0$. Subtracting $10^{-22}$ gives a
lower bound when $X$ is the exact squared norm. For $-\dd_s^2 f$ of a trial series with largest
normal index $m$, allow an extra $3\cdot10^{-56}m^2$ times
its absolute coefficient sum in the $L^2$ estimates.

These tests give $9/2-\sum_{i\in\Z}|d_{|i|}|10^{-14}\ge.8$
and
\[
  \|-p_+''+p_+^2-s^2\|_2\le\epsilon,\qquad \epsilon=10^{-8}.
\]
Since $p_++V_+\ge1$ the half-line inverse estimate in
\eqref{eq:resbounds} for index zero gives
$\|p_+-V_+\|_\infty\le\epsilon$. Thus in each residual, including
the differentiated ones, use $p_+$ and add $2\epsilon$ times the
norm bound on the factor multiplying $2V_+$. For scalar ranges
one subtracts the midpoint before taking the absolute coefficient
sum. With these rules one obtains \eqref{eq:smalltrials}, the
norm and jump bounds of Lemma~\ref{lem:trials} and
\[
 \|R\|<6\cdot10^{-8},\qquad \|R'\|<8\cdot10^{-8},\qquad
             \max_{\text{24 intervals}} 400r/\delta^2<.643 .
\]
The maximum uses the residual bounds over whole intervals.
The sharper comparisons here are made directly on rational
numbers in \texttt{margins.py}.

\subsection{A lower bound on the second level}
Cut at $s=9$ with Neumann conditions. For the 24 intervals
let $U_c=U|_{\tau=0}$, let $b_1$ be the absolute coefficient sum
of $U-U_c$, and put
\[
           C=2p_+-2U_c,\qquad k_m=b/1000,\qquad
                 z=\delta+2b_1+2\epsilon .
\]
Here $z<1.6$ in each case. For the two normal tests use
$U_c=X_0$, no angular variable, $k_m=0$ and
$z=-2.8+2\epsilon$ or $3.4+2\epsilon$.
Outside the cut $2V_+\ge18$. Inside it suffices by form comparison
to count the nonpositive levels of
$-\dd_s^2+k_m^2 K+C-z$.

Use the modes $\cos(i\pi x)\cos(j\alpha)$,
$0\le i\le12$, $0\le j\le\lfloor 4.5/k_m\rfloor$
(only $j=0$ for the two normal tests).
All omitted kinetic levels exceed $20.25$.
With the absolute coefficient sum $b_0$ of $U_c$, the tests
give $20.25+1.6-2b_0-z\ge9$. Thus the omitted block is at least
$9$. In the retained basis and mean measure in both variables
let $M$ be the mass matrix,
$M_{ij,ij}=1/[(2-\mathbf1_{\{i=0\}})(2-\mathbf1_{\{j=0\}})]$.
Write $B,N$ for the form matrices of $C,C^2$. If $P$ is
orthogonal projection to this span, the form matrix of
$\|(1-P)C f\|_2^2$ on it is $N-BM^{-1}B$. Minimizing over the
omitted block gives the following lower bound for the Schur
complement,
\begin{equation}\label{eq:matbound}
 \operatorname{diag}\big((i\pi/9)^2+(jk_m)^2-z\big) M
                   +B-(N-BM^{-1}B)/9 .
\end{equation}
This also explains why no error estimate on a truncated
eigenfunction is needed.

For precision, the following are the rounding and inertia tests.
Use units $10^{-12}$. Floor the moments of $C,C^2$ against each
cosine product of one normal and one angular frequency in these
units. Form $B,N$ by products of cosines, flooring the averages
of four entries. The absolute coefficient sums for $C,C^2$ are
less than $32,2000$, respectively, so \eqref{eq:trigint} gives
entry errors below three units. In \eqref{eq:matbound} floor
the kinetic and shift term and the last term separately.
Subtract $10^{-6}$ on the diagonal. In successive symmetric
elimination use the indicated order with $i$ varying fastest,
flooring the quotient in each update
$H_{jk}\gets H_{jk}-H_{ij}H_{ik}/H_{ii}$ in integer units
on the trailing block.

This counts signs for a matrix strictly below
\eqref{eq:matbound}. Indeed if $n$ is the dimension, $n\le195$.
Both matrix errors in $B,N$ have norm at most $e=3n\cdot10^{-12}$.
Using $\|B\|\le32$ and $\|M^{-1}\|\le4$, the total error
before elimination, apart from the diagonal subtraction, is
bounded by
\[
    e+(e+4e(64+e))/9+(n+2)10^{-12}.
\]
Each rounded elimination is exact for an additional perturbation
supported on the trailing block, of norm at most $n$ units.
Such an addition to a Schur complement is obtained by the same
addition to the corresponding original submatrix since it
does not affect earlier pivot rows or columns. Thus the total
additional error is at most $n^2$ units. The combined error is
less than $10^{-6}$. All pivots are nonzero. There are no
negative pivots for the lower normal threshold and at most
one for the upper threshold and on each of the 24 intervals.
By inertia and \eqref{eq:matbound} this proves the spectral
bounds and completes the proof of Lemma~\ref{lem:trials}.

%% file: references.tex
\section*{Use of AI}
OpenAI Codex (GPT-6.3 Astra) was used extensively to assist in developing and checking mathematical arguments, searching the literature, preparing and revising the manuscript, and preparing and running reproducible computational materials. The mathematical conclusions are based on the arguments presented in the paper. The author takes responsibility for the manuscript.